\PassOptionsToPackage{unicode,bookmarksnumbered}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[11pt,a4paper]{amsart}

\usepackage[a4paper,textwidth=132mm,hmarginratio=1:1,top=27mm,bottom=30mm,headheight=14pt,headsep=8mm,
  footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp}
\usepackage{tgpagella}
\usepackage[scale=0.92]{tgheros}
\usepackage{tgcursor}
\usepackage{amssymb}
\usepackage{newpxmath}
\usepackage{bm}
\usepackage[protrusion=true,expansion=true]{microtype}
\SetExpansion
  [ name = ahm-uniform ]
  { encoding = T1, family = qpl }
  { }
\SetProtrusion
  [ name = ahm-palatino-default ]
  { encoding = T1, family = qpl }
  {
    A = {50,50}, D = {,50}, J = {50,}, K = {,50}, L = {,50}, O = {25,},
    T = {50,50}, V = {50,50}, W = {50,50}, X = {50,50}, Y = {50,50}, b = {,25},
    d = {25,30}, f = {,50}, g = {,100}, k = {,50}, p = {,50}, q = {50,},
    r = {,50}, t = {,50}, v = {75,50}, w = {50,50}, x = {50,50}, y = {50,70},
    1 = {100,50}, 2 = {25,50}, 4 = {50,}, 6 = {50,}, 9 = {25,}, \AE = {100,},
    \OE = {25,}, . = {,700}, {,} = {,500}, : = {,500}, ; = {,500}, ! = {,100},
    ? = {,200}, @ = {50,50}, ~ = {200,250}, & = {50,100}, \% = {100,100}, * = {200,200},
    + = {250,250}, ( = {100,}, ) = {,300}, / = {200,300}, - = {400,500}, \textendash = {300,300},
    \textemdash = {200,200}, \textquoteleft = {500,700}, \textquoteright = {500,700}, \textquotedblleft = {300,400}, \textquotedblright = {300,400}, \textbackslash = {200,300},
    \quotesinglbase = {400,400}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {200,400},
    \textexclamdown = {100,}, \textquestiondown = {100,}, \textbraceleft = {400,200}, \textbraceright = {200,400}, \textless = {200,100}, \textgreater = {100,200}
  }
\SetProtrusion
  [ name = ahm-palatino-it ]
  { encoding = T1, family = qpl, shape = {it,sl} }
  {
    A = {50,50}, \AE = {50,}, B = {50,}, C = {50,}, D = {50,50}, E = {50,},
    F = {50,}, G = {50,}, H = {50,}, K = {50,}, L = {50,}, O = {50,},
    \OE = {50,}, P = {50,}, Q = {50,}, R = {50,}, S = {50,}, $ = {50,},
    T = {100,}, U = {50,}, V = {100,50}, W = {50,}, X = {50,}, Y = {100,50},
    b = {,50}, c = {25,}, g = {75,}, i = {25,}, m = {,50}, n = {,50},
    p = {,25}, q = {25,}, x = {,50}, 1 = {100,}, 2 = {50,}, 4 = {50,},
    7 = {50,}, . = {,500}, {,} = {,500}, : = {,300}, ; = {,300}, ? = {,300},
    & = {50,50}, \% = {100,100}, * = {200,200}, + = {150,200}, @ = {50,50}, ~ = {200,150},
    ( = {200,}, ) = {,200}, / = {100,200}, - = {300,500}, \textendash = {300,300}, \textemdash = {200,200},
    \textquoteleft = {700,400}, \textquoteright = {700,400}, \textquotedblleft = {500,300}, \textquotedblright = {500,300}, _ = {100,100}, \textbackslash = {100,200},
    \quotesinglbase = {500,500}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {300,300},
    \textexclamdown = {100,}, \textquestiondown = {200,}, \textbraceleft = {200,100}, \textbraceright = {200,200}, \textless = {300,100}, \textgreater = {200,100}
  }
\SetProtrusion
  [ name = ahm-palatino-sc, load = ahm-palatino-default ]
  { encoding = T1, family = qpl, shape = sc }
  {
    a = {50,50}, \ae = {50,}, b = {0,0}, d = {0,0}, f = {0,0}, g = {0,0},
    j = {50,}, l = {,50}, o = {0,0}, p = {0,0}, q = {0,}, r = {,0},
    t = {50,50}, y = {50,50}
  }
\makeatletter
\def \rs@qpl{qpl}
\AddToHook{selectfont}{\edef\rs@fam{\f@family}\ifx\rs@fam\rs@qpl
  \fontdimen4\font=\dimexpr\fontdimen2\font/3\relax
  \fontdimen7\font=\dimexpr\fontdimen2\font/3\relax\fi}
\makeatother

\usepackage{graphicx}
\usepackage{booktabs,array,longtable,tabularx}
\usepackage{xltabular}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage{fancyhdr}
\usepackage{tikz}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta,calc,positioning,fit,cd,backgrounds,decorations.pathreplacing}
\usepackage[font=small,labelfont=sc,labelsep=period,justification=justified,singlelinecheck=true,skip=6pt]{caption}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage{aliascnt}
\usepackage{bm}
\def\AHMtitle{Beyond Grothendieck III}
\def\AHMsubtitle{The possibility of a common world: agreement without common ground}
\def\AHMshorttitle{Beyond Grothendieck III}
\def\AHMauthor{Vincent Liu}
\def\AHMaffiliation{WiseMotif.ai}
\def\AHMaffiliationurl{https://wisemotif.ai}
\def\AHMemail{vincent.liu@wisemotif.ai}
\def\AHMorcid{https://orcid.org/0009-0000-8718-222X}
\def\AHMversion{Preprint \textperiodcentered\ 1.0.0}
\def\AHMdate{December 2026}
\def\AHMdoi{}
\def\AHMlicence{CC BY 4.0}
\def\AHMmsc{68Q17, 18F20 (primary), 03B70, 05C15, 68Q60 (secondary)}
\def\AHMkeywords{saturated families, reconstruction, exact refinements, parity encodings, auxiliary bits, presheaves}
\hypersetup{pdftitle={Beyond Grothendieck III. The possibility of a common world: agreement without common ground}, pdfauthor={Vincent Liu}, pdfsubject={A research paper of the GAI-MUA programme}, pdfkeywords={saturated families, reconstruction, exact refinements, parity encodings, auxiliary bits, presheaves}}

\AtBeginDocument{\urlstyle{same}}
\numberwithin{equation}{section}

\definecolor{ahmteal}{HTML}{0B5F63}      
\definecolor{ahmrule}{HTML}{A7C2C5}
\definecolor{ahmgrey}{HTML}{4A575B}
\hypersetup{colorlinks=true,linkcolor=ahmteal,citecolor=ahmteal,urlcolor=ahmteal,filecolor=ahmteal,
  bookmarksdepth=3,pdfstartview=FitH}

\fancypagestyle{ahmfirst}{\fancyhf{}\fancyfoot[C]{\footnotesize\thepage}}
\fancypagestyle{ahmpart}{\fancyhf{}}

\makeatletter
\newcommand{\AHMmaketitle}[1]{%
  \thispagestyle{ahmfirst}%
  \begingroup\parindent\z@
  \vspace*{-6mm}%
  {\footnotesize\color{ahmgrey}\AHMversion\enspace\textperiodcentered\enspace\AHMdate\hfill
   \ifx\AHMdoi\@empty\else\href{https://doi.org/\AHMdoi}{doi:\AHMdoi}\enspace\textperiodcentered\enspace\fi
   \href{https://creativecommons.org/licenses/by/4.0/}{\AHMlicence}\par}%
  \vspace{1.4mm}{\color{ahmrule}\hrule height .4pt}%
  \vspace{12mm}%
  \begin{center}
    {\fontsize{17.28}{21.5}\selectfont\bfseries\AHMtitle\par}%
    \vspace{2.8mm}%
    {\fontsize{12}{15.2}\selectfont\itshape\AHMsubtitle\par}%
    \vspace{6.5mm}%
    {\normalsize\scshape\AHMauthor\par}%
    \vspace{1.4mm}%
    {\footnotesize\href{\AHMaffiliationurl}{\AHMaffiliation}\enspace\textperiodcentered\enspace
     \href{mailto:\AHMemail}{\AHMemail}\enspace\textperiodcentered\enspace\url{\AHMorcid}\par}%
  \end{center}
  \vspace{5.5mm}%
  {\leftskip .075\textwidth \rightskip .075\textwidth
   \fontsize{9.5}{12.4}\selectfont{\scshape Abstract.}\enspace\ignorespaces #1\par
   \vspace{2.4mm}%
   \footnotesize\textit{2020 Mathematics Subject Classification.}\enspace\AHMmsc.\par
   \vspace{.4mm}%
   \textit{Key words and phrases.}\enspace\AHMkeywords.\par}%
  \vspace{7mm}%
  \endgroup}

\newcounter{ahmpart}

\def\@secnumfont{\bfseries}
\def\ahm@needspace#1{\par\begingroup\setlength{\dimen@}{#1}\dimen@ii\pagegoal\advance\dimen@ii-\pagetotal
  \ifdim\dimen@>\dimen@ii\ifdim\dimen@ii>\z@\newpage\fi\fi\endgroup}
\def\section{\ahm@needspace{14\baselineskip}\@startsection{section}{1}{\z@}{1.75\linespacing\@plus.4\linespacing\@minus.2\linespacing}%
  {.7\linespacing}{\normalfont\fontsize{12.5}{15}\selectfont\bfseries\boldmath\raggedright}}
\def\subsection{\ahm@needspace{8\baselineskip}\@startsection{subsection}{2}{\z@}{1.15\linespacing\@plus.3\linespacing\@minus.1\linespacing}%
  {.4\linespacing}{\normalfont\normalsize\bfseries\boldmath\raggedright}}
\newcommand{\AHMkeep}[1]{\ahm@needspace{#1\baselineskip}}
\def\subsubsection{\@startsection{subsubsection}{3}{\z@}{.8\linespacing\@plus.3\linespacing}%
  {-.6em}{\normalfont\normalsize\itshape}}
\def\@pnumwidth{1.9em}
\newdimen\ahm@tocgap \ahm@tocgap=1.5em
\newcommand{\ahmtocpart}[2]{\hb@xt@4.6em{Part~#1.\hfil}#2}
\def\l@part#1#2{\addpenalty{-\@highpenalty}\addvspace{.9em\@plus.2em}%
  \begingroup\parindent\z@\leftskip4.6em\rightskip\@pnumwidth\@plus4em\advance\rightskip\ahm@tocgap
  \parfillskip-\rightskip\hyphenpenalty\@M
  \leavevmode\hskip-4.6em{\scshape #1}\nobreak\hskip\ahm@tocgap\@plus1fill\nobreak
  \hb@xt@\@pnumwidth{\hfil#2}\par\endgroup\nobreak\vskip.15em}
\def\@tocline#1#2#3#4#5#6#7{\ifnum#1>\c@tocdepth\else
  \par\addpenalty\@secpenalty\addvspace{#2}%
  \begingroup\hyphenpenalty\@M\@tempdima#4\relax
  \parindent\z@\leftskip#3\relax\advance\leftskip\@tempdima
  \rightskip\@pnumwidth\@plus4em\advance\rightskip\ahm@tocgap\parfillskip-\rightskip
  #5\leavevmode#6\nobreak\hskip\ahm@tocgap\@plus1fill\nobreak\hb@xt@\@pnumwidth{\hfil\normalfont#7}\par
  \endgroup\fi}
\def\l@section{\@tocline{1}{.3em\@plus.1em}{\z@}{2.1em}{}}
\def\l@subsection{\@tocline{2}{\z@}{2.1em}{3.1em}{}}
\def\l@subsubsection{\@tocline{3}{\z@}{5.2em}{\z@}{}}
\def\ahm@tocentry#1#2#3{\@ifempty{#2}{\hskip-\leftskip}{\@ifempty{#1}%
  {\hskip-\@tempdima\hb@xt@\@tempdima{#2.\hfil}}%
  {\hskip-\@tempdima\hb@xt@6.2em{#1~#2.\hfil}}}#3}
\def\tocsection{\ahm@tocentry}
\def\tocsubsection{\ahm@tocentry}
\def\tocsubsubsection{\ahm@tocentry}
\def\tocappendix{\ahm@tocentry}

\newtheoremstyle{ahmplain}{.9\baselineskip}{.9\baselineskip}{\itshape}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{ahmdefinition}{.9\baselineskip}{.9\baselineskip}{\normalfont}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{ahmremark}{.6\baselineskip}{.6\baselineskip}{\normalfont}{}{\itshape}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (#3)}}
\newcommand{\AHMsharedthm}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}}
\theoremstyle{ahmplain}
\newtheorem{theorem}{Theorem}[section]
\AHMsharedthm{proposition}{Proposition}
\AHMsharedthm{lemma}{Lemma}
\AHMsharedthm{corollary}{Corollary}
\AHMsharedthm{conjecture}{Conjecture}

\newtheorem*{theorem*}{Theorem}
\theoremstyle{ahmdefinition}
\AHMsharedthm{definition}{Definition}
\AHMsharedthm{hypothesis}{Hypothesis}
\AHMsharedthm{construction}{Construction}
\AHMsharedthm{problem}{Problem}
\theoremstyle{ahmremark}
\AHMsharedthm{remark}{Remark}
\AHMsharedthm{notation}{Notation}
\AHMsharedthm{example}{Example}
\AHMsharedthm{observation}{Observation}

\newwrite\ahm@lnk
\AtBeginDocument{\immediate\openout\ahm@lnk=\jobname.lnk\relax}
\def\ahm@laststmt{}\def\ahm@lastkind{}
\newcommand{\ahm@track}[2]{\AddToHook{env/#1/end}{\xdef\ahm@laststmt{\@currentlabel}\gdef\ahm@lastkind{#2}}}
\ahm@track{theorem}{Theorem}\ahm@track{proposition}{Proposition}\ahm@track{lemma}{Lemma}
\ahm@track{corollary}{Corollary}\ahm@track{mainthm}{Theorem}\ahm@track{definition}{Definition}
\ahm@track{hypothesis}{Hypothesis}\ahm@track{construction}{Construction}\ahm@track{remark}{Remark}
\ahm@track{conjecture}{Conjecture}
\newcommand{\lean}[2][]{\ifx\relax#1\relax
    \protected@write\ahm@lnk{}{\string\AHMleanrow{\ahm@lastkind}{\ahm@laststmt}{\thepage}{\detokenize{#2}}}%
  \else
    \protected@write\ahm@lnk{}{\string\AHMleanrowref{#1}{\thepage}{\detokenize{#2}}}%
  \fi\ignorespaces}
\newtoks\ahm@rows
\newread\ahm@in

\newcommand{\AHMleansummary}{\IfFileExists{generated/lean-summary.tex}{%
  \global\ahm@rows{}%
  \openin\ahm@in=generated/lean-summary.tex\relax
  \begingroup\endlinechar=-1
  \loop\unless\ifeof\ahm@in
    \read\ahm@in to\ahm@line
    \ifx\ahm@line\@empty\else\global\ahm@rows\expandafter{\the\expandafter\ahm@rows\ahm@line}\fi
  \repeat
  \endgroup\closein\ahm@in
  \begin{longtable}{@{}l >{\raggedright\arraybackslash}p{.27\textwidth} r r r >{\raggedright\arraybackslash}p{.36\textwidth}@{}}\toprule
  \S & Section & Page & Stat. & Decl. & Lean modules\\\midrule\endhead
  \the\ahm@rows\bottomrule\end{longtable}}{}}

\makeatother

\definecolor{ink}{HTML}{22384A}
\definecolor{lake}{HTML}{2E8794}
\definecolor{rust}{HTML}{C06C58}
\colorlet{ahlake}{lake}
\colorlet{ahrust}{rust}

\allowdisplaybreaks[2]

\newcommand{\Pow}{\mathcal P}

\newcommand{\N}{\mathbb N}

\newcommand{\id}{\mathrm{id}}

\newcommand{\Fix}{\operatorname{Fix}}
\DeclareMathOperator{\Hom}{Hom}

\newcommand{\Mod}{\operatorname{Mod}}

\newcommand{\rk}{\operatorname{rk}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\one}{\mathbf 1}
\newcommand{\blank}{\varnothing}

\newcommand{\xto}[1]{\xrightarrow{\,#1\,}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\tikzset{every picture/.style={line width=.55pt,draw=black!80,font=\footnotesize,
    >={Stealth[length=3.4pt,width=2.7pt]}},
 box/.style={draw=black!80,rounded corners=2pt,line width=.55pt,inner sep=3pt,align=center,font=\footnotesize,fill=black!2},
 test/.style={box,draw=ahlake,fill=ahlake!6,line width=.6pt},warn/.style={box,draw=ahrust,fill=ahrust!5,line width=.6pt},
 go/.style={->,line width=.55pt,draw=black!80},
 back/.style={go,dashed,draw=ahrust},point/.style={circle,draw=black!80,line width=.55pt,fill=white,inner sep=2.2pt,minimum size=14pt,font=\footnotesize},
 note/.style={font=\scriptsize,align=center,fill=white,inner sep=1.4pt,draw=none,rounded corners=1pt}}

\newcommand{\reading}[2]{\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm]#2\end{tikzpicture}\caption{#1}\end{figure}}

\newcommand{\references}{\begingroup\bibliographystyle{aomplain}\bibliography{src/library}\endgroup}

\newcommand{\FP}{\mathbb F}
\begin{document}
\AHMmaketitle{%
Three observers may each verify every comparison they are able to make and still share no assignment; and even when a common assignment exists, a choice made before the next question is known may have no continuation answering it. We study when observers are entitled to speak of a common world as their questions change. Let $\Phi$ assign to a family of possible assignments those from which every challenge, chosen after the current assignment is fixed, admits an admissible continuation, and let $C$ reconstruct a family of assignments from the componentwise ranges of its observations. The exact iteration and its reconstructed version agree at every step from every saturated input if and only if $\Phi$ preserves saturated families, equivalently $C\Phi C=\Phi C$; the first discrepancy can occur at any prescribed step $d\ge2$. We characterize the existence of a least exact refinement of the observations, and four points already suffice for its failure. For prescribed assertions, those shared by every admissible design are exactly the intersections of the prescribed sets together with the singletons $\{a\}$ for which $a$ is separated from every other point by the prescribed assertions. We also quantify the cost of a larger language. Let $E_n^0=\{x\in\FP_2^n:\sum_i x_i=0\}$ be the even-weight class, and let $r_3(E_n^0)$ be the least number of auxiliary bits in a representation of $E_n^0$ by tables on at most three variables. For $n\ge6$ one has $r_3(E_n^0)\ge\lceil n/2\rceil$, with $r_3(E_6^0)=3$ and $r_3(E_7^0)=4$, whereas for ternary affine equations the minimum equals $n-3$ for every $n\ge3$. Finally, for presheaves on a small category, a new probe adds no distinguishing power beyond a given family of probes if and only if it is a retract of one of them.
}
\tableofcontents
\section{The question prior to discovery}\label{s:origin}
\subsection{Three observers}
Three observers return from an investigation. The first has established that two readings $x,y$ agree. The second has established that $y,z$ agree. The third has established that $z,x$ disagree. Each reading takes values in $\{0,1\}$. No observer has measured all three. Each can repeat either of the two outcomes allowed by the relation observed.

Asked to compare any two reports, the observers find no conflict on the reading they share. Each sees both values there. Asked to write down a single assignment satisfying all three reports, they fail. The difficulty persists after the reports have been copied perfectly, every local calculation has been verified and all disagreements over notation have been settled. The premise in doubt is that the three uses of a displayed variable can be realized in one assignment.

Now replace the third relation by equality. Two assignments are available. Suppose the investigator must choose one before being told which of two further examinations will be made. One examination requires the first reading to have been zero and the other requires it to have been one. Either examination can be passed if announced in advance. There is no initial choice which passes both. Even the restoration of global consistency has left something unresolved.

\reading{Two independent obstacles to a common world. On the left a loop of comparisons is inconsistent. On the right each branch is consistent on its own, but the first choice would require knowledge of the branch.}{
\node[point](x) at (0,0){$x$};\node[point](y) at (1.6,2.5){$y$};\node[point](z) at (3.2,0){$z$};
\draw[ink,thick](x)--node[note,above left]{$=$}(y)--node[note,above right]{$=$}(z);
\draw[rust,thick](z)--node[note,below]{$\ne$}(x);
\node[box,text width=1.8cm,minimum height=0.8cm](a) at (7,2.5){choose $x$};
\node[test,text width=1.8cm,minimum height=0.8cm](b) at (4.9,0){$x=0$};\node[warn,text width=1.8cm,minimum height=0.8cm](c) at (9.1,0){$x=1$};
\draw[go](a)--node[note,above left]{$L$}(b);\draw[go](a)--node[note,above right]{$R$}(c);
}
The first example belongs to the familiar mathematics of compatible relations and contextuality \cite{abr,atk}. The second is a change in the order of two quantifiers. Our subject is their interaction when the vocabulary of a mathematical investigation is itself being constructed.

\subsection{What the first two enquiries presupposed}
An investigation into the production of theories needs some account of when two outcomes count as the same. Part I fixed a vocabulary of observable predicates and studied enlargements preserving its consequences. Part II allowed an investigator to select questions and revise its policy. In both settings a mathematician could stand outside the calculation and describe, in a single language, the possible tests of the investigator. That position was doing mathematical work.

Here we distinguish the questions available to an observer from those used to assess the observer. The latter may include tests the observer cannot yet formulate. At a given stage there are several contexts. Each context knows a limited set of distinctions. A comparison says how a distinction in one context is to be read in another. Later contexts may introduce distinctions for which no earlier expression exists. The aim is to construct, if possible, something which deserves to be called a common world relative to those comparisons. The construction is permitted to fail.

We retain an explicit metatheory in which to describe the contexts and their growth. Otherwise even the assertion that an observation persisted through a change would lack a stated meaning. The venture is thus narrower than an absolute account of how mathematics or the physical universe began. It concerns the conditions under which partial acts of recognition can be referred to a single object of knowledge. An observer in this part is a mathematical location from which a specified class of distinctions is available. There is no assumption of consciousness.

\subsection{A change in the burden of proof}
Grothendieck's use of relative objects makes the dependence on a base part of a geometric problem \cite{ega}. The language of sites and sheaves specifies which local data can be glued and how the result is recognized \cite{stacks}. In this tradition an important question is what one is entitled to vary while retaining a meaningful comparison. We ask it also of the comparison itself. A claim that two observers use the same coordinate can be supported by a calibration, contradicted by a loop or left undecided by the current evidence.

We distinguish three origins of a failed synthesis. An observer may have made an incorrect deduction in a fixed language. Two observers may have made correct deductions and used an unjustified identification of their languages. Finally, every present identification may be justified and an alleged uniform construction may still depend on information available only later. These failures call for different mathematical responses. The first calls for a new proof. The second calls for a different comparison. The third calls for a theorem about the temporal order of a choice.

This gives a further role to artificial mathematics. Large formal proof collections, including the public statement and verification records discussed in Parts I and II \cite{check,bridges,release}, separate the checking of a proof from the comparison of its target with another declaration. A more demanding research system would have to identify loops of comparisons and exhibit the hypotheses under which a proposed uniform interpretation survives expansion of the language. No fact about the truth of an arithmetic conjecture is used below.

\subsection{Principal results}
At each stage $s$, let $G_s$ be a set of complete assignments satisfying all current local constraints. A challenge $e:s\to t$ specifies a binary relation $R_e\subseteq G_s\times G_t$ describing admissible continuation. A challenge is chosen after the current assignment is fixed. For a family $X$ of subsets $X_s\subseteq G_s$, define
\begin{equation}\label{e:main}
  \Phi(X)_s=\{g\in G_s:\forall e:s\to t\
               \exists g'\in X_t,\ (g,g')\in R_e\}.
\end{equation}
For the present statement assume that the graph and the sets $G_s$ are finite. Write $W$ for the greatest fixed point of $\Phi$. A family is called saturated when it is closed under reconstruction from its observable ranges, with the reconstruction specified in Section~\ref{s:local}. Two meanings will be important. Recording a joint tuple is stronger than recording its possible values separately.
\begin{theorem}[Summary of the comparison problem]\label{t:preview}
Starting with all admissible assignments, descending iteration of~\eqref{e:main} gives exactly those permitting a response to every finite sequence of challenges by a single policy. Every reported local possibility can be retained in a stable family precisely when each has a lift to this fixed point. For a family of separate observations with reconstruction operator $C$, exact iteration of the reduced calculation from every saturated input is equivalent to
\begin{equation}\label{e:preview}
                         C\Phi C=\Phi C.
\end{equation}
Here exact iteration means equality after reconstruction at every step, including the first.
\end{theorem}
Sections~\ref{s:future} and~\ref{s:local} prove the statements and give conditions in terms of local witnesses. The equality in~\eqref{e:preview} is deliberately stronger than agreement of one final yes or no answer. We also treat that weaker question and show by an explicit family that the first erroneous prediction can be postponed arbitrarily far.

An obstruction can have several quite different causes. For affine comparisons, Theorem~\ref{t:rank} measures the least dimension of a correction by the rank of a space of discrepancies. For a choice made with the help of a single message, Theorem~\ref{t:mem} identifies the smallest alphabet with a hypergraph colouring number. A controller acting repeatedly faces a further demand on its memory, expressed in Proposition~\ref{p:register}. Finally, Corollary~\ref{c:infinite} gives conditions under which solutions to all finite collections of requirements yield a single strategy. The conclusion can fail for a single repeated challenge with infinitely many possible replies.

\subsection{Four meanings of existence}
We use the word \emph{possible} with its domain indicated. A row may be allowed in a local table. It may be realized by a global assignment. It may be realized by an assignment from which every fixed path of challenges has a continuation chosen with that path in view. It may finally be realized by an assignment admitting a strategy which never sees the unannounced suffix of a path. Each implication from a later condition to an earlier one is immediate when the paths include the empty path. Each attempted converse needs work.

A useful mathematical discipline is to require a witness for the precise order of quantifiers attached to the word possible. In the simplest notation the difference is
\begin{align}
 &\forall w\ \exists \text{ a legal run along }w,\label{e:clair}\\
 &\exists \sigma\ \forall w\ \text{the run chosen by }\sigma
                                      \text{ along }w\text{ is legal}.\label{e:causal}
\end{align}
In the second line a policy is defined on prefixes. Two paths with the same prefix must receive the same choices through that prefix. This agreement on shared pasts will itself become a gluing condition.

\subsection{The claims and their ancestry}
Projection of relations and the problem of reconstructing them from overlaps are classical. The work of Atserias and Kolaitis \cite{atk} details connections between acyclicity results in database theory and the extension of marginal data. The sheaf-theoretic approach of Abramsky and Brandenburger \cite{abr} provides a general account of contextuality. Cohomological tests and quantitative measures have been developed in \cite{abrco,amm}. We use elementary forms of these ideas and give the proofs required here. We also use elementary safety games, fixed points and separation of finite distributions. No claim of priority for these tools is intended.

Can an investigator infer from a failed prediction the language in which to correct it? Theorem~\ref{t:observationbase} gives an exact test for a least refinement. In Part I the irreducible models forced the names needed to complete a vocabulary. Here the same separation argument has an unexpected consequence. The assertions common to all successful languages can themselves fail to form a language of observations. Theorem~\ref{t:forcedformula} computes this common family for prescribed assertions. In particular, recognition of every individual need not force recognition of every population. A failed comparison can determine which additional distinction is missing. It can also show that no new name for an old distinction could remedy the problem. This last alternative will lead us from discovery of an invariant to the invention of an observation.

Sections~\ref{s:law}--\ref{s:limit} treat the cost and the meaning of such an invention. A parity law can be expressed at width three by adding $n-3$ auxiliary bits for $n\ge3$. This cost is exact for affine equations. For arbitrary ternary tables, Section~\ref{app:cases} rules out equality in the elementary counting bound for $n\ge6$. For $n=2m$ equality would force $m$ pairs to have distinct representatives among $m-1$ hidden bits. For odd $n$ each hidden bit would record the parity of a distinct pair, leaving a law involving the remaining coordinate that no permitted table could enforce. This gives the exact cost for six and seven inputs. We also characterize which new probes can distinguish transformations that agree on the old ones when all presheaves are admitted as possible objects. The final question is which of these comparisons could still be demanded of a language whose internal constructions are presently unknown.

\section{Constructing a world from comparisons}\label{s:comparison}
\subsection{Before a common alphabet}
A description in terms of subsets of a common alphabet already assumes that the names in different contexts have been identified. We start one step earlier. Let $I$ be a finite index set, $X_i$ a finite set of names in context $i$, and $D_{i,x}$ a nonempty finite set of readings for $x\in X_i$. Distinct contexts may use the same printed symbols without yet identifying them. Form the disjoint union
\[
                         Z=\coprod_{i\in I}X_i .
\]
An elementary comparison is an oriented edge $e:z\to z'$ in a graph on $Z$ with a bijection $\theta_e:D_z\to D_{z'}$. Each reverse edge carries the inverse bijection. A walk $\gamma=e_1\cdots e_k$ transports a reading by $\theta_\gamma=\theta_{e_k}\circ\cdots\circ\theta_{e_1}$. The empty walk carries the identity.

A coherent assignment of readings is a tuple $(u_z)_{z\in Z}$ satisfying
\begin{equation}\label{e:transport}
                       u_{z'}=\theta_e(u_z)
                           \qquad(e:z\to z').
\end{equation}
This expresses the proposed comparisons before imposing any of the local theories. In particular the comparison graph can itself forbid an apparently admissible reading.

\begin{theorem}[The readings surviving identification]\label{t:transport}
Choose a root $r$ in each connected component $C$ and write
\[
       F_r=\{a\in D_r:\theta_\gamma(a)=a
                   \text{ for every closed walk }\gamma\text{ at }r\}.
\]
Evaluation at the roots identifies the coherent assignments with $\prod_C F_r$. For a spanning tree of each component it suffices to test the walks going from the root to the source of a nontree edge, traversing the edge and returning along the tree. The comparison preserves every reading at every vertex exactly when all these loop transports are identities.
\end{theorem}
\begin{proof}
Choose a tree path from $r$ to $z$ and write its transport as $t_z$. Any assignment must have $u_z=t_z(u_r)$ by repeated application of~\eqref{e:transport}. Substituting into the edge equations gives
\begin{equation}
                       t_{z'}^{-1}\theta_e t_z(u_r)=u_r .
\end{equation}
This is automatic for tree edges. Requiring it on the remaining edges constructs a coherent assignment and hence a reading fixed by every closed walk, by composing the equations. Conversely a common fixed point satisfies the displayed equations. Root evaluation and this construction are inverse. The maps $t_z$ are bijections, so all readings survive exactly when the fixed set is the entire root fibre. This is equivalent to identity of every tested permutation.
\end{proof}
A single loop with a transposition on three readings has one fixed reading. Thus the comparison can admit an assignment while silently forbidding two thirds of the vocabulary's original values. A loop interchanging two readings in a two-element set permits none. Identity of the loop and existence of a fixed point are distinct tests.

\subsection{Changing coordinates}
Suppose each $D_z$ is replaced by a bijective copy via $k_z:D_z\to D'_z$. The transported comparisons are $\theta'_e=k_{z'}\theta_e k_z^{-1}$. For a walk from $a$ to $b$ induction gives
\[
                       \theta'_\gamma=k_b\theta_\gamma k_a^{-1}.
\]
In particular the fixed set of the loop family at a root is carried bijectively onto the new one. This proves invariance under simultaneous recalibration. Changing only one edge without transporting the others has no such guarantee.

\reading{A comparison loop and its root test. Tree paths $t_z,t_w$ identify two fibres with a reference fibre. The remaining edge becomes an endomorphism of that reference fibre.}{
\node[point](r) at (0,0){$r$};
\node[point](a) at (0,2.4){$z$};
\node[point](b) at (3.8,2.4){$w$};
\draw[go](r)--node[note,left]{$t_z$}(a);
\draw[go](a)--node[note,above]{$\theta_e$}(b);
\draw[go](b)--node[note,below right]{$t_w^{-1}$}(r);
\node[test](f) at (7.2,1.2){allowed readings\\$\Fix(t_w^{-1}\theta_e t_z)$};
\draw[go](2.0,1.2)--(f);
}

When all loop transports are identities, the quotient by connected components supplies a common set of names with reading sets $D_r$. This construction has a universal property for the names alone. Any family of maps $X_i\to Y$ agreeing on compared names induces a unique function $Z/{\sim}\to Y$ since it is constant along walks. For readings there is additional data, the family of transports just calculated. A quotient of the names without those transports can incorrectly identify the two conventions for a Boolean value.

\subsection{Local tables with repeated coordinates}
Let $L_i\subseteq\prod_{x\in X_i} D_{i,x}$ be the allowed rows. We do not assume a context contains at most one name in a comparison component. For each component take $F_r$ as above, possibly empty. Write $C_i$ for the set of components meeting $X_i$. Define a map
\begin{equation}
     b_i:\prod_{C\in C_i} F_{r_C}
             \longrightarrow\prod_{x\in X_i}D_{i,x},
         \qquad (a_C)\longmapsto(t_{(i,x)}a_{[(i,x)]})_{x\in X_i}.
\end{equation}
It is injective, since one representative of each occurring component suffices to recover its value. Replace $L_i$ by $b_i^{-1}(L_i)$. A row outside the image of $b_i$ is thereby lost even before different tables are compared.

\begin{proposition}[Reduction to a common alphabet]\label{p:reduce}
The solutions of all edge equations and all local tables correspond bijectively to assignments of one surviving root value per component whose restrictions to $C_i$ lie in $b_i^{-1}(L_i)$ for every $i$. A claim that every original local row occurs in a solution requires $L_i\subseteq\im b_i$ for every $i$.
\end{proposition}
\begin{proof}
By Theorem~\ref{t:transport}, evaluation at the roots and inverse transport give all solutions of the edge equations. Under that correspondence the reading in context $i$ is exactly $b_i$ of the subtuple. The equivalence of membership conditions follows by inverse image. Every realized row has this form.
\end{proof}
For example let two local names $u,v$ be equated by an external path with identity comparison. A local row requiring $u\ne v$ may be meaningful before the proposed identification. Its disappearance has a specific cause, the calibration path. A diagnosis which merely reports an empty solution set does not indicate which assumption to reconsider.

\subsection{The common alphabet as a relative achievement}
For the remainder of this section let $X$ be a finite common set of names with finite nonempty reading sets $D_x$. Let $\mathcal C$ be a finite indexed family of subsets $C\subseteq X$ covering $X$. Equal subsets with distinct indices are allowed. Put
\[
                 \mathcal A(C)=\prod_{x\in C}D_x.
\]
For $B\subseteq C$ write $u|_B$ for restriction and $\pi_B L$ for its image on a set $L\subseteq\mathcal A(C)$. A family $L=(L_C)$ of local tables specifies
\begin{equation}\label{e:join}
 G(L)=\{u\in\mathcal A(X):u|_C\in L_C
                                        \text{ for every }C\in\mathcal C\}.
\end{equation}
A common realization is any subset $M\subseteq\mathcal A(X)$ such that $\pi_C M=L_C$ for all $C$. We separately require nonempty $M$ when asserting existence of an actual assignment. In particular the convention on empty tables cannot turn an empty set of assignments into a witness of existence.

\begin{definition}
Call $L$ compatible on overlaps if
\begin{equation}\label{e:overlap}
           \pi_{C\cap D}L_C=\pi_{C\cap D}L_D
                               \qquad(C,D\in\mathcal C).
\end{equation}
Call $L$ exactly realizable when $\pi_C G(L)=L_C$ for every $C$. A particular row $r\in L_C$ is extendible if some $u\in G(L)$ satisfies $u|_C=r$.
\end{definition}
The product on the empty context is a singleton. Two nonempty tables on disjoint contexts agree there. An empty and a nonempty table disagree there. The distinction avoids silently making emptiness local to a disconnected part of the investigation.

\begin{proposition}[The largest common realization]\label{p:largest}
A common realization exists exactly when $L$ is exactly realizable. In that case $G(L)$ is the largest such realization by inclusion. Exact realizability implies compatibility on overlaps. With all tables nonempty and at least one context, exact realizability implies $G(L)\ne\blank$.
\end{proposition}
\begin{proof}
If $M$ realizes the tables then every one of its assignments satisfies every table, giving $M\subseteq G(L)$. Consequently
\[
                    L_C=\pi_C M\subseteq\pi_C G(L)\subseteq L_C.
\]
The converse takes $M=G(L)$. Projection of the same family to an intersection gives~\eqref{e:overlap}. A nonempty projected row requires an actual assignment.
\end{proof}

\subsection{The nonempty case can still lose possibilities}
The opening triangle shows that overlap agreement can fail to produce a single assignment. For a different failure allow $x,y,z$ to take values $0,1,2$. Require equality on $xy$ and $yz$. On $zx$ require the permutation fixing $2$ and exchanging $0,1$. The projections onto singleton overlaps are all full. There is one global assignment, $(2,2,2)$. Every table has three rows but only one of them survives.

This example can be scaled. For $m\ge3$ use equality on two edges and a permutation on the third with exactly one fixed value and a cycle of length $m-1$ on the others. With uniform counting of rows the realized fraction is $1/m$ at each edge. Thus a theorem of mere nonemptiness gives no positive uniform lower bound on the proportion of local alternatives preserved across these instances.

\begin{remark}
Different senses of a common world have now become separable. One may seek a witness to a joint assignment, insist that no local alternative be lost, or insist further that the list of globally admissible alternatives is determined without ambiguity by the local tables. The first two are already different. The third concerns the possible proper subsets of $G(L)$ which still project onto every row.
\end{remark}

\subsection{When a complete account is forced}
For a fixed $u\in G(L)$ call a row $u|_C$ private to $u$ if no other global section has that row. Define
\[
          P(u)=\{C:\{v\in G(L):v|_C=u|_C\}=\{u\}\}.
\]
\begin{theorem}[Uniqueness of a joint account]\label{t:private}
Assume $L$ exactly realizable. The assignment $u$ belongs to every common realization if and only if $P(u)\ne\blank$. The common realization is unique exactly when this holds for every $u\in G(L)$.
\end{theorem}
\begin{proof}
A private row must have a representative and only $u$ will do. Without such a row every projection of $u$ occurs elsewhere, so $G(L)\setminus\{u\}$ has all the same projections. This proves both statements.
\end{proof}
Take two disjoint single-bit contexts with both outcomes possible. The full square, either diagonal and either diagonal augmented by a third point give different accounts of the same data. All four assignments are allowed and none is forced. A proposed correlation between unobserved joint readings is a new hypothesis. The language which reports only the possible values at each site has no place in which to certify it.

This last observation will return in a stronger form under directed refinement. Two accounts giving identical reports at every stage can have different abilities to survive future questions. Static uniqueness of the current account, when available, resolves one source of ambiguity. It cannot by itself supply a strategy.

\section{The obstruction carried by an overlap}\label{s:exact}
\subsection{Two orders of reconstruction}
For fixed contexts and alphabets let $\mathcal L$ be the product of the power sets of the local assignment sets. Let $\mathcal G=\Pow(\mathcal A(X))$. Order both by inclusion, componentwise for $\mathcal L$. Define
\[
        P(M)=(\pi_C M)_C,\qquad J(L)=G(L).
\]
The comparison
\begin{equation}\label{e:adj}
                     P(M)\le L\quad\Longleftrightarrow\quad M\subseteq J(L)
\end{equation}
is an adjunction in the elementary order-theoretic sense \cite{cat}. Each side requires precisely that the projection of every member of $M$ be allowed by each local table. Its composites have opposite effects.
\begin{proposition}\label{p:adj}
The map $JP$ is extensive, increasing and idempotent. Its fixed sets are exactly the sets of assignments defined by a conjunction of local constraints. The map $PJ$ is contractive, increasing and idempotent. It sends any family of local tables to the greatest exactly realizable family below it.
\end{proposition}
\begin{proof}
Equation~\eqref{e:adj} gives $M\subseteq JPM$ and $PJL\le L$. Applying monotonicity twice yields $PJP=P$ and $JPJ=J$, proving idempotence. A set defined by local constraints is of the form $J(L)$ and is fixed. Conversely $M=J(PM)$ already has that form. An exactly realizable family is fixed by $PJ$ by definition, so any such family below $L$ lies below $PJL$ by monotonicity.
\end{proof}
For the two-bit diagonal $M=\{00,11\}$, observation of singleton contexts gives $JPM=\{00,01,10,11\}$. For the inconsistent triangle $L$, $PJL$ has only empty tables. One composite adds unsupported combinations, the other removes unsupported assertions. Interchanging the two operations reverses the kind of error at stake.

\reading{Two universal approximations. Reading from left to right enlarges a joint relation to the least locally definable one containing it. Reading from right to left removes rows until all remaining ones can be extended.}{
\node[box,text width=3.0cm,minimum height=1.0cm](a) at (0,2.1){global relation\\$M$};\node[box,text width=3.0cm,minimum height=1.0cm](b) at (6.2,2.1){local possibilities\\$L$};
\node[test,text width=3.0cm,minimum height=1.0cm](c) at (0,0){$JPM\supseteq M$};\node[test,text width=3.0cm,minimum height=1.0cm](d) at (6.2,0){$PJL\subseteq L$};
\draw[go](a) to[bend left=14]node[note,above]{$P$}(b);
\draw[go](b) to[bend left=14]node[note,below]{$J$}(a);
\draw[go](a)--node[note,right]{recombine}(c);
\draw[go](b)--node[note,right]{extend rows}(d);
}

\subsection{Acyclic overlap}
Call a tree on the indexed contexts a join tree when for each coordinate $x$ the vertices containing $x$ form a connected subtree. The condition is stronger than connectedness of the graph of overlaps. A cyclic pattern of pair contexts may have no such tree. We use the classical acyclic implication of local-to-global consistency \cite{atk}.
\begin{theorem}[Propagation on a join tree]\label{t:tree}
Suppose $L$ is given on a nonempty finite join tree. If adjacent tables agree on their intersection then every row extends to an element of $G(L)$. In particular all pairwise overlaps agree. If one table is nonempty then $G(L)$ is nonempty.
\end{theorem}
\begin{proof}
Fix a row at any root. Traverse the tree away from the root. At each child choose a row agreeing with its parent's row on the common coordinates. The assumption guarantees such a choice. If the child and a previously visited context share a coordinate, the path to that context passes through the parent. The join condition places the coordinate on the entire path. By induction its value is already correct at the parent. Thus no new choice changes an earlier reading. The selected rows determine one global assignment by taking the common value at every coordinate. Since the chosen root and row were arbitrary all rows extend. If no rows exist anywhere the assertion about overlaps is immediate, and otherwise it follows by projection from the global relation.
\end{proof}
The argument uses the freedom to orient the tree after a row has been specified. A proof rooted once and extended only once would produce a single global assignment. It would leave exactness of the remaining rows unproved.

\subsection{A calculation of the exact support}
Agreement on overlaps need not hold initially. There is an exact elimination algorithm on a join tree. For adjacent contexts $i,j$ put $S_{ij}=C_i\cap C_j$. Delete their edge and write $T_{i|j}$ for the component containing $i$. Define a message $M_{i\to j}$ to be the possible restrictions to $S_{ij}$ of assignments satisfying all tables in $T_{i|j}$. If $N(i)$ denotes the neighbours of $i$, then
\begin{equation}\label{e:message}
 M_{i\to j}=\pi_{S_{ij}}\{u\in L_i:
      u|_{S_{ki}}\in M_{k\to i}\text{ for all }k\in N(i)\setminus\{j\}\}.
\end{equation}
At a leaf the condition inside the braces is empty.
\begin{proposition}\label{p:message}
Formula~\eqref{e:message} determines all directed messages by one inward and one outward pass. The supported rows of $L_i$ are exactly
\begin{equation}
          \{u\in L_i:u|_{S_{ki}}\in M_{k\to i}
                                   \text{ for every }k\in N(i)\}.
\end{equation}
The resulting family is $PJL$.
\end{proposition}
\begin{proof}
For necessity, restrict a solution on the component to the incident subcomponents. Conversely choose supporting assignments in each such subcomponent. Their domains intersect each other only on coordinates present at $i$, and every coordinate shared with $i$ occurs in the respective separator by the join condition. Agreement with $u$ makes their union an assignment. This proves the recurrence by induction on component size. Orienting towards one root computes the messages from descendants first. Once they are available, traverse outwards to compute the rest. The same gluing with all neighbours proves the formula for supported rows and hence the identity with $PJL$.
\end{proof}

\begin{example}[Propagation of a single refusal]
For the path of contexts $ab,bc,cd$ use Boolean readings and tables $\{00,11\},\{01,10\},\{00\}$ in that order. The last context sends $c=0$. The middle table then forces $b=1$ and the first forces $a=1$. Thus $G(L)=\{1100\}$. The row $00$ in the first table fails because of a constraint on $d$'s context, although no coordinate is common to the first and last contexts. The message passing describes the precise route of the refusal.
\end{example}
\reading{Two passes along a path. The upper labels give the restrictions supplied from the right. The lower labels show the unrestricted supports initially supplied from the left.}{
\node[box,text width=2.2cm,minimum height=0.9cm](a) at (0,0){$ab$\\$00,11$};
\node[box,text width=2.2cm,minimum height=0.9cm](b) at (4.2,0){$bc$\\$01,10$};
\node[box,text width=2.2cm,minimum height=0.9cm](c) at (8.4,0){$cd$\\$00$};
\draw[go](c.north west)to[bend right=20]node[note,above]{$c=0$}(b.north east);
\draw[go](b.north west)to[bend right=20]node[note,above]{$b=1$}(a.north east);
\draw[go](a.south east)to[bend right=20]node[note,below]{$b\in\{0,1\}$}(b.south west);
\draw[go](b.south east)to[bend right=20]node[note,below]{$c\in\{0,1\}$}(c.south west);
}

\subsection{Counting without independence assumptions}
Replace a message set by the function $n_{i\to j}(a)$ counting assignments on the $i$ side with separator value $a$. For fixed $u$ at $i$, the compatible assignments in the branches can be combined independently because any common coordinate is fixed by $u$. Thus
\begin{equation}
 n_{i\to j}(a)=
  \sum_{\substack{u\in L_i\\u|_{S_{ij}}=a}}
       \prod_{k\in N(i)\setminus\{j\}} n_{k\to i}(u|_{S_{ki}}).
\end{equation}
Taking the unrestricted sum at a root gives $|G(L)|$. Each tuple of branch assignments yields one global assignment and two different tuples differ somewhere on their common union of domains. This proves the formula even at a separator with an empty table. We take an empty sum to be zero and an empty product to be one.

The same recurrence with nonnegative row weights $w_i(u)$ multiplies the summand by $w_i(u)$. It computes the sum of products of weights over all global assignments. A Boolean version with disjunction and conjunction recovers the supported-row calculation. The local computation is familiar from graphical models \cite{tree}. We will use its proof, rather than an analogy with independence, when a successor state itself has to be assembled from several contexts.

\subsection{The limit of pairwise criticism}
For an arbitrary finite cover, repeatedly delete any row that lacks a matching row in some other context on the intersection. The final family is independent of the order if deletions continue until none applies. Indeed any compatible subfamily stays inside the live tables at every step, since a row in the subfamily has its own matching rows. At termination the live tables are themselves compatible. By finiteness termination occurs after at most the original number of rows in strict deletions.

\begin{corollary}\label{auto:III:1}
This procedure produces the greatest overlap-compatible subfamily below $L$. It contains $PJL$ and equals it whenever a join tree exists. In general it may have arbitrarily many rows even when $G(L)$ is empty.
\end{corollary}
\begin{proof}
The first assertion was proved by the invariant of deletion. The family $PJL$ is compatible by Proposition~\ref{p:largest}. On a join tree every compatible subfamily is exactly realizable by Theorem~\ref{t:tree}, so the greatest one lies in $PJL$. For the last claim use the triangle with two equalities and one fixed-point-free cyclic permutation of $m\ge2$ values. Every singleton projection is full and there are $3m$ rows. A global assignment would yield a fixed point of the permutation.
\end{proof}

\subsection{Inventing a context}
A common response to a cyclic obstruction is to introduce a larger context. There are two different operations here. Given an already known global relation $M$, adding the projection $\pi_D M$ on a new set $D$ communicates existing information. Given only $L$, adding $\pi_D G(L)$ cannot decide which proper subset of $G(L)$ was intended. It can expose the incompatibility of an earlier claim about extendibility but cannot distinguish any two sections of $G(L)$ as forbidden.

\begin{proposition}\label{p:redundant}
For a new table $B\subseteq\mathcal A(D)$ the enlarged join is
\[
             G'=\{u\in G(L):u|_D\in B\}.
\]
It equals $G(L)$ precisely if $\pi_DG(L)\subseteq B$. It retains all old rows precisely if every old row has a lift whose restriction to $D$ belongs to $B$.
\end{proposition}
\begin{proof}
These are the defining conditions of a join and of a projection, applied once to the new context and once to every old one.
\end{proof}
There can be many proper choices of $B$ with the latter property. In the two-bit example either diagonal works. If the intended distinction is between those two diagonals, the missing datum is the comparison of the bits in a joint experiment. No amount of calculation with the separate projections can supply its outcome.

\subsection{A hierarchy of exact descriptions}
Let $\mathcal C_k$ consist of all subsets of $X$ of size at most $k$ and write $C_k=J_kP_k$. Then
\[
                 C_0(M)\supseteq C_1(M)\supseteq\cdots
                 \supseteq C_{|X|}(M)=M .
\]
For the even parity relation on $n\ge2$ bits, every projection to fewer than $n$ coordinates is full. To extend a given partial row choose all but one missing bit arbitrarily, then choose the last to fix parity. Thus $C_{n-1}(M)$ is the full cube while $C_n(M)=M$. For equality of all $n$ bits, in contrast, $C_2(M)=M$ by testing every pair.

The least $k$ for which $C_k(M)=M$ measures a property of the relation in its assigned coordinates. It is not invariant under all bijections of the ambient set. An invertible binary linear transformation can send the parity functional to the last coordinate and turn its zero set into a unary condition. The mathematical question is which transformations of coordinates can be implemented by the observers. We return to this dependence in Section~\ref{s:law}.

\section{An algebra of incompatible identifications}\label{s:affine}
\subsection{A certificate visible outside the local languages}
Suppose the restrictions of all observers are affine equations over a field $k$ on a common space $k^n$. Put their rows into a matrix $A$ with right side $b$, retaining a map from each row to its source context. A global assignment solves $Ax=b$. Each observer may know only a few entries of $x$. An outside critic can take a linear combination of their assertions in which every unknown cancels.

\begin{theorem}[Affine obstruction]\label{t:aff}
The system has a solution if and only if
\begin{equation}
           y^{\mathsf T}A=0\quad\Longrightarrow\quad
                                  y^{\mathsf T}b=0
\end{equation}
for every $y$. When there is no solution one may choose $y$ with $y^{\mathsf T}b=1$ supported on at most $\rk A+1$ rows.
\end{theorem}
\begin{proof}
Substitute a solution for necessity. Choose a maximal independent collection of rows $a_i$, $i\in B$. Their equations have a common solution since the corresponding map to $k^B$ has full row rank. Write every remaining row as $a_j=\sum_{i\in B}c_i a_i$ with coefficients depending on $j$. If every right side has the corresponding equality the chosen solution satisfies all equations. Otherwise subtract the combination from a failed row and divide by the nonzero discrepancy. This produces the required $y$ with at most $|B|+1$ nonzero entries.
\end{proof}
This is an elementary separation theorem. Its interpretation is useful. An obstruction can use rows no single observer could formulate. Its premises must nevertheless have a common interpretation before their sum is meaningful. The certificate locates an inconsistency in the assembled assertions. It offers no evidence for which assertion to discard.

\subsection{The obstruction to a specified local row}
Assume $Ax=b$ solvable with solution $x_0$. Let $\pi$ read a chosen group of coordinates and let $r$ be a local row. Then
\begin{equation}
                 r\text{ extends}\quad\Longleftrightarrow\quad
                         r-\pi x_0\in\pi(\ker A).
\end{equation}
Indeed all solutions form $x_0+\ker A$. If $r$ fails, apply Theorem~\ref{t:aff} to the augmented equations $Ax=b,\ \pi x=r$. Equivalently choose a functional $\ell$ annihilating $\pi(\ker A)$ but not $r-\pi x_0$, by completing a basis. Then $\ell\pi$ vanishes on $\ker A$, so it factors through $A$ on $\im A$ and extends to a functional $u$ on the target. Thus
\begin{equation}\label{e:rowcert}
                   uA=\ell\pi,\qquad ub\ne\ell r .
\end{equation}
Conversely such a pair proves the row cannot extend. This certificate is aimed at one claim of possibility in a consistent theory. It is a stronger diagnosis than testing consistency alone.

\begin{proposition}[Loss of local dimension]\label{p:codim}
Suppose the given local table in context $C$ is the affine space $r_C+V_C$ and the full system is consistent. Its realized part is an affine subspace of dimension
\[
           \dim\ker A-\dim(\ker A\cap\ker\pi_C).
\]
The number of independent missing directions is
\begin{equation}
        \delta_C=\dim V_C-\dim\ker A+\dim(\ker A\cap\ker\pi_C).
\end{equation}
Over a finite field of cardinality $q$ the realized proportion is $q^{-\delta_C}$.
\end{proposition}
\begin{proof}
The realized part is $\pi_C x_0+\pi_C(\ker A)$, contained in the table. Apply the dimension formula for the restriction of $\pi_C$ to $\ker A$. Divide the cardinalities of the two finite affine spaces for the final assertion.
\end{proof}

\begin{example}[A constraint created by a cycle]
Over a field of characteristic different from two impose $x=y$, $y=z$, $z=-x$. Each pair table projects onto the entire field at its two endpoints. The only joint assignment is zero. On each pair the declared dimension is one and the realized dimension zero. The deficit is one. In characteristic two the last comparison is equality and the deficit vanishes. A change of coefficient field changes the status of a local possibility.
\end{example}

\subsection{A graph of translations}
Let $\Gamma$ be a finite graph with an orientation chosen for each edge. Give each vertex $v$ a finite-dimensional vector space $V_v$, each edge $e$ a finite-dimensional space $W_e$, and each incidence a linear map $\rho_{ve}:V_v\to W_e$. Put
\[
 C^0=\bigoplus_v V_v,\qquad C^1=\bigoplus_e W_e,\qquad
 (\partial x)_e=\rho_{te,e}x_{te}-\rho_{se,e}x_{se}.
\]
Here $se,te$ are the source and target. The equations $\partial x=b$ assert agreement of the readings up to prescribed translations in the edge spaces. The homogeneous solutions form $H^0=\ker\partial$ and the residual obstruction belongs to $H^1=C^1/\im\partial$. This is the elementary graph instance of linear sheaf calculations \cite{ssp}.
\begin{proposition}\label{p:euler}
The class $[b]\in H^1$ vanishes precisely when the translations have a simultaneous realization. If nonempty the solution set is a torsor for $H^0$, meaning that translation by this vector space acts freely and transitively. Moreover
\begin{equation}
             \dim H^0-\dim H^1=\sum_v\dim V_v-\sum_e\dim W_e.
\end{equation}
\end{proposition}
\begin{proof}
The first assertion is the definition of the quotient. Two solutions differ by an element of the kernel and every such difference is permitted, proving the torsor statement. Subtract the rank of $\partial$ from each of the two chain dimensions and take the difference.
\end{proof}
A zero obstruction need not single out a preferred solution. In the constant one-dimensional case on a connected graph all simultaneous solutions differ by an additive constant. A proposal to choose an absolute origin by comparing differences alone has overlooked the action of $H^0$.

\subsection{Fundamental cycles}
When all spaces are $k$ and all incidence maps are identities, the equation on an edge is $x_{te}-x_{se}=b_e$. The signed sum of $b$ along any closed walk must be zero. Conversely choose a spanning forest and assign a root value in each component. Propagate along the trees by adding or subtracting the edge values. A nontree edge is respected if and only if its fundamental cycle sum is zero. For a graph with $v$ vertices, $e$ edges and $c$ connected components this gives
\[
                    \dim H^0=c,\qquad \dim H^1=e-v+c.
\]
The cycle measurements are independent since each uses exactly one nontree edge, and there are $e-v+c$ of them. They therefore give coordinates on the entire obstruction space.

\reading{A spanning tree fixes the local origins. Two residual edges measure the independent cycle discrepancies. The signs follow the indicated orientations.}{
\foreach \x/\y/\n in {0/0/a,3.2/2.6/b,6.4/0/c,3.2/-2.6/d}{\node[point](\n) at (\x,\y){$\n$};}
\draw[go](a)--node[note,above left]{$u$}(b);
\draw[go](b)--node[note,above right]{$v$}(c);
\draw[go](a)--node[note,below left]{$w$}(d);
\draw[back](a)--node[note,above]{$s$}(c);
\draw[back](d)--node[note,below right]{$t$}(c);
\node[note,text=rust] at (3.2,1.22){$u+v-s$};
\node[note,text=rust] at (3.2,-1.18){$u+v-w-t$};
}
The first expression in the diagram tests the edge with value $s$. The second tests $t$ against the path through $a,b$. If $u+v=s$ holds, the second can be replaced by $s-w-t$. The transformation between these two lists of tests is invertible. A different cycle basis expresses the same obstruction by different equations.

\subsection{Repair by additional degrees of freedom}
What would it mean to answer a proved impossibility by moving to a higher-dimensional setting? A literal enlargement retaining all previous equations and requiring a projection of every solution back to them cannot create a solution when none existed. To make a meaningful proposal one must say which comparison can now depend on an additional parameter, and which predictions must still be recovered.

Let $U$ be a linear subspace of $C^1$ of anticipated discrepancies and $L\subseteq C^1$ a subspace of permitted corrections. A new variable $z\in k^r$ acts through a linear map $B:k^r\to L$. The enlarged equation is
\begin{equation}\label{e:repair}
                         \partial x+Bz=b .
\end{equation}
The same correction mechanism must serve every $b\in U$. Write $q:C^1\to H^1$ for the quotient.
\begin{theorem}[Minimum additional dimension]\label{t:rank}
A mechanism of the indicated form exists if and only if $q(U)\subseteq q(L)$. When it exists the smallest possible $r$ is
\begin{equation}
             \dim q(U)=\dim U-\dim(U\cap\im\partial).
\end{equation}
At that minimum the new parameters are uniquely determined by $[b]$ for any fixed optimal $B$.
\end{theorem}
\begin{proof}
Apply $q$ to~\eqref{e:repair}. One must have $q(U)\subseteq\im(qB)\subseteq q(L)$, yielding necessity and the dimension bound. Choose a basis of $q(U)$ and lift its members to $L$. Use the lifts as columns of $B$. For each $b$, the coordinates of $[b]$ supply $z$ and $b-Bz\in\im\partial$ supplies $x$. At the minimum the map $qB$ has rank equal to its domain dimension, hence is injective.
\end{proof}

The theorem distinguishes a correction fitted to one failed comparison from a new mathematical language for a class of failures. For a single $b$ one additional coordinate along $b$ suffices if corrections are unrestricted. For all possible discrepancies on a connected scalar graph the price is $e-v+1$ coordinates. A request to preserve certain particular comparisons is expressed by requiring $L$ to vanish on those edges. It can make the problem impossible in every dimension.

\begin{corollary}[Protected observations]\label{c:protected}
On a scalar graph allow corrections on a set $F$ of edges and require the remaining edges to stay unchanged. Every $b$ is recoverable exactly when the graph of protected edges is a forest. The minimum size of an allowed edge set permitting universal recovery is $e-v+c$.
\end{corollary}
\begin{proof}
A cycle of protected edges can be given a nonzero signed sum by assigning one edge a unit and the rest zero. No correction changes this sum. Conversely solve on the protected forest by propagation, then correct each other edge by the difference between its prescribed and induced values. A largest spanning forest has $v-c$ edges. Removing the complement therefore gives the indicated minimum.
\end{proof}

\subsection{When an enlarged space explains}
There is a danger in treating every residual coordinate as an explanation. Giving one independent parameter to each failed comparison fits every input and may say nothing about a new situation. The rank theorem supplies one constraint on such freedom. A sharper one arises when a new coordinate has to act in a fixed way across more than one instance.

Let $b_1,\ldots,b_m$ be discrepancies with $m\ge1$ and require a single value of $z$ in~\eqref{e:repair}, with possibly different $x_i$.
\begin{proposition}\label{auto:III:2}
A common parameter exists precisely when $[b_i]$ are equal and their common class lies in $\im(qB)$.
\end{proposition}
\begin{proof}
Each equation gives $qBz=[b_i]$. Conversely choose a preimage of the common value and solve each remaining equation in the image of $\partial$.
\end{proof}
Thus the proposal of a shared latent coordinate makes a testable prediction, equality of the discrepancies modulo realizable changes of the old readings. A system which invents the coordinate can be asked to give this prediction before seeing the next comparison. Its failure would be an argument for a different class of enlargements.

One can go further. A linear obstruction might disappear after a change of the very objects being compared. This possibility justifies a conjecture about the existence of a faithful higher description only after faithfulness has been defined on the observations one intends to retain. Section~\ref{app:cases} gives such a conjecture with an explicit price and a means of refutation. The present theorem will serve as the completely solvable case against which that aspiration is measured.

\section{Possible futures and the order of choice}\label{s:future}
\subsection{A changing object of knowledge}
Consider a directed graph with states $s$ and challenges $e:s\to t$. At $s$ there is a set $G_s$ of present realizations. It may be a join of local tables, a space of interpretations, or the solution set of an affine comparison. A challenge has a relation $R_e\subseteq G_s\times G_t$. The assertion $(g,g')\in R_e$ means that the new realization respects all the conditions imposed by this change. It may require literal equality on a protected vocabulary or specify a more general transport.

A history of challenges starting at $s$ is a finite directed path, including the empty path. Write $t(w)$ for its endpoint. A strategy from $g\in G_s$ assigns $\sigma(w)\in G_{t(w)}$ to each such path, with
\begin{equation}
                \sigma(\epsilon)=g,\qquad
                (\sigma(w),\sigma(we))\in R_e
\end{equation}
for every available extension $we$. The choices may depend on the entire path. Since the value at $w$ is defined only once, a strategy cannot alter it after the next challenge is revealed. A strategy of horizon $r$ has this property through paths of length at most $r$.

\begin{definition}
Let $X^0_s=G_s$ and $X^{r+1}=\Phi(X^r)$ with~\eqref{e:main}. The rank of failure of $g$ is
\[
              \tau(s,g)=\min\{r:g\notin X^r_s\},
\]
with value infinity if the set is empty. A vertex with no outgoing edge imposes an empty universal condition.
\end{definition}
\begin{theorem}[Uniform extension]\label{t:winning}
For each $r$ the members of $X^r_s$ are exactly the starting values admitting a strategy of horizon $r$. For a finite graph of finite realization sets, with $N=\sum_s|G_s|$, the descending sequence stabilizes by $N$ steps at a family $W$. It is the greatest family satisfying $W\subseteq\Phi(W)$ and equals $\Phi(W)$. Every $g\in W_s$ admits a strategy for all paths with the next choice depending only on $(s,g,e)$ at each step.
\end{theorem}
\begin{proof}
At horizon zero no extension is required. At horizon $r+1$ a response is needed to each first edge, leaving a horizon-$r$ strategy at the chosen successor. Conversely choose such responses and attach their continuation trees. Distinct first edges have disjoint nonempty path prefixes, so the trees give a single strategy. This proves the first assertion by induction, with finite choices in the finite setting.

The operator is monotone and $\Phi(X^0)\subseteq X^0$, hence the sequence descends. Each strict step removes a pair $(s,g)$. Equality propagates by applying the same operator, so the sequence is stationary by the indicated bound. For any $Y\subseteq\Phi(Y)$, induction gives $Y\subseteq X^r$ at each stage. This proves the greatest assertion. At equality choose one legal response in $W_t$ for every triple $s,g,e$ with $g\in W_s$. Iteration defines the strategy on paths. Conversely an unbounded strategy restricts to every horizon and therefore begins in $W_s$.
\end{proof}
This is a finite safety calculation in the setting of fixed point theory \cite{tarski}. Its force comes from treating realizations of local theories as the state spaces. If $L_s$ is the family of tables at $s$ and $G_s=J_sL_s$, the largest family of locally visible rows that can occur in any stable subfamily is
\begin{equation}\label{e:visible}
                             L_s^{\infty}=P_s W_s .
\end{equation}
Indeed a stable subfamily is a family $Y$ with $Y\subseteq\Phi(Y)$. It is contained in $W$. Conversely $W$ itself is stable. Thus every recorded row survives in some stable realization exactly when $P_sW_s=L_s$ for all $s$. The statement permits different rows to use different starting assignments. It does not require one assignment to display mutually exclusive rows at once.

\subsection{Failure certificates}
\begin{theorem}[A finite refutation]\label{t:refute}
If $\tau(s,g)=r<\infty$, there exists an outgoing edge $e:s\to t$ for which every legal successor has failure rank at most $r-1$. Conversely, an edge all of whose successors have rank at most $r-1$ proves $\tau(s,g)\le r$. A tree of these objections has height at most $r$ if an empty successor list is given height one.
\end{theorem}
\begin{proof}
Failure of membership at stage $r$ negates the universal-existential condition in~\eqref{e:main}. Some edge has no successor in $X^{r-1}_t$. This is the rank assertion. The same reasoning in the opposite direction proves the converse. Choose the witnessing edge and recurse on each successor. The ranks strictly decrease until an edge has no legal successor.
\end{proof}
One objection is a challenge for which \emph{every} possible answer has a smaller objection. Exhibiting one bad answer would be inadequate. This is the same quantifier discipline which appeared in the lower certificates of Part II, now applied to the maintenance of a common world.

Let $S_e(g)=\{g':(g,g')\in R_e\}$. With the conventions $\max\blank=0$ for successor ranks and $\min\blank=\infty$ for outgoing edges, the ranks obey
\begin{equation}\label{e:rank}
           \tau(s,g)=1+\min_{e:s\to t}\ \max_{g'\in S_e(g)}
                                        \tau(t,g')
\end{equation}
in the finite setting, with $1+\infty=\infty$. Finite ranks satisfy the equation by the two implications just proved and their minimality. An infinite rank has a successor of infinite rank for every challenge by Theorem~\ref{t:winning}. This supplies a local check on a proposed table of losing ranks when a stable witness for the infinite entries is also provided.

\subsection{A strategy is a section on histories}
Let $\mathcal H_s^r$ be the rooted tree of paths from $s$ of length at most $r$. Give a variable $x_w$ with domain $G_{t(w)}$ to every vertex. Give the edge context $\{w,we\}$ the relation $R_e$. Add a singleton table setting $x_\epsilon=g$.
\begin{proposition}\label{p:history}
The global sections of these tables are precisely the horizon-$r$ strategies from $g$. The contexts have a join tree, and the set of possible root values before imposing the singleton is $X^r_s$.
\end{proposition}
\begin{proof}
An assignment to path variables is exactly a family of choices with shared prefixes identified. The edge relations are the strategy conditions. Make the singleton context the root of the join tree, using the full domain there if no value is prescribed. Attach the context for $\{w,we\}$ to the one in which $w$ first appeared, the root singleton when $w$ is empty. Contexts containing a given path consist of its introducing context and the contexts attached there for its children. They are connected. Root support is now Theorem~\ref{t:winning}, or equivalently the message calculation of Proposition~\ref{p:message}.
\end{proof}

This description relocates the obstruction of time into an obstruction of identification. If one tests the branches separately, each copy of a past history can receive a different realization. Imposing nonanticipation identifies all those copies. The inconsistent comparison can thus be expressed by ordinary equalities on an enlarged space of histories. This is a genuine change in what the mathematical object records. It represents a conflict that was invisible in a list of separately successful runs. It does not make the conflict disappear.

\reading{A common past is an equality constraint. Independent copies on the left admit different choices. Identifying the copies on the right forces one choice before either test.}{
\node[box,text width=1.8cm,minimum height=0.75cm](a) at (0,2.1){$x_L=0$};\node[box,text width=1.8cm,minimum height=0.75cm](b) at (2.6,2.1){$x_R=1$};
\node[test,text width=1.8cm,minimum height=0.75cm](c) at (0,0){$L$};\node[test,text width=1.8cm,minimum height=0.75cm](d) at (2.6,0){$R$};
\draw[go](a)--(c);\draw[go](b)--(d);
\draw[go](3.6,1.05)--node[note,above]{identify}(4.8,1.05);
\node[warn,text width=1.8cm,minimum height=0.75cm](z) at (7.4,2.1){$x_L=x_R$};
\node[box,text width=1.8cm,minimum height=0.75cm](l) at (5.4,0){$L$};\node[box,text width=1.8cm,minimum height=0.75cm](r) at (9.4,0){$R$};
\draw[go](z)--node[note,left]{$0$}(l);\draw[go](z)--node[note,right]{$1$}(r);
}

\subsection{A path test for the wrong order of quantifiers}
For each path $w=e_1\cdots e_m$ let $D_w$ denote the domain of the composed relation. Thus $g\in D_w$ when there exists a legal sequence of responses along that one path. Write $A_s=\bigcap_w D_w$ over paths starting at $s$. We always have $W_s\subseteq A_s$.
\begin{example}[A single value with incompatible continuations]\label{x:split}
At $s$ take a single value $\ast$. The only outgoing edge leads to $t$ and permits either $0$ or $1$. From $t$ there are two edges to terminal singleton states. One accepts precisely $0$, the other precisely $1$. Each path from $\ast$ is legal with advance knowledge. But $X^1_t$ is empty and $X^2_s$ is empty, so $\ast\notin W_s$. The obstruction persists even after specifying the initial value.
\end{example}

\begin{proposition}[A sufficient condition for pathwise reasoning]\label{p:functional}
If every $R_e$ is the graph of a partial function then $A_s=W_s$ in a finite system. More generally, equality holds at every state if and only if for all $g\in A_s$ and $e:s\to t$,
\begin{equation}\label{e:filtercondition}
                   S_e(g)\cap\bigcap_{w\text{ from }t}D_w\ne\blank.
\end{equation}
\end{proposition}
\begin{proof}
For a partial function the paths $ew$ all require the same first successor when they exist. The path consisting only of $e$ ensures its existence. This proves~\eqref{e:filtercondition}. In general the condition says $A\subseteq\Phi(A)$, equivalent to $A\subseteq W$ by maximality in one direction and equality with the fixed point in the other.
\end{proof}

There is another sufficient condition involving no deterministic successor. For each $s,g,e$ with $g\in A_s$, suppose the family $S_e(g)\cap D_w$ is downward directed by inclusion. Every member is nonempty by pathwise existence. In a finite set a nonempty downward directed family of nonempty subsets has nonempty intersection, by selecting one of least size. Hence~\eqref{e:filtercondition} holds. This points to a more general issue of compactness addressed in Section~\ref{s:growth}.

\subsection{Affine games and simultaneous obstruction}
Suppose all $G_s$ are affine subspaces of finite-dimensional spaces over a fixed field, allowing the empty set, and $R_e$ is an affine relation. For an affine subspace $Y$ at $t$ the predecessor set
\[
          \operatorname{Pre}_e(Y)=
           \pi_s\big(R_e\cap(G_s\times Y)\big)
\]
is empty or affine by intersection and linear projection. Therefore every $X^r_s$ is empty or affine, since the next state is an intersection of such preimages.
\begin{theorem}[A bound independent of the number of readings]\label{t:afftime}
For a finite state graph of affine relations the horizon iteration stabilizes after at most
\[
                  \sum_{s:G_s\ne\blank}(1+\dim G_s)
\]
strict rounds even over an infinite field. The stable sets support a strategy affine in the current value separately for each edge.
\end{theorem}
\begin{proof}
A proper nonempty affine subspace has strictly smaller dimension. Charge dimension plus one for a nonempty component and zero for an empty component. A strict round decreases the total. At stability, for an edge with nonempty source $W_s$ the relation restricted to $W_s\times W_t$ projects onto $W_s$. Choose a point in the relation as affine origin. The resulting linear surjection has a linear right inverse obtained by lifting a basis. The second component of the corresponding affine section gives the response. No choice is needed at empty sources.
\end{proof}
The proof shows why the ground field matters less than the available operations. For arbitrary subsets of an infinite line a strictly decreasing sequence need not end. In the affine fragment a failure of dimension is a certificate of progress. This is one example of a useful replacement for finiteness when a language grows.

\subsection{A delay that is not a numerical accident}
For any $r\ge1$ take $r$ singleton states linked by $r-1$ total successor relations, followed by one edge with no legal successor. The last of these $r$ states is removed in round one, its predecessor in round two and the first in round $r$. This attains the contribution of $r$ zero-dimensional sources in the affine bound. A terminal state with no values may serve as the final target. The same example with a nonempty terminal and an empty relation shows that lack of a continuation may arise from the comparison even when every individual theory has a model.

Delays of this kind are visible as soon as the last edge is inspected. The next section constructs a different phenomenon. Every local examination, even when iterated to stability in the reduced language, can return complete success while the genuine global calculation fails after a prescribed number of rounds.

\section{When separate reports determine a future}\label{s:local}
\subsection{A choice of what to forget}
At $s$ choose a nonempty finite family of maps $p_{si}:G_s\to D_{si}$. A coordinate projection is an example. A more radical observation might return the isomorphism class of a structure obtained from $g$. For $X_s\subseteq G_s$ write
\begin{equation}\label{e:close}
 P_sX_s=(p_{si}(X_s))_i,\qquad
 C_sX_s=\bigcap_i p_{si}^{-1}\big(p_{si}(X_s)\big).
\end{equation}
In this section $C$ acts componentwise. All inverse images are taken in the specified $G_s$. In particular a new combination is admitted only if it was a legitimate candidate to begin with. The operator is a closure by the argument of Proposition~\ref{p:adj}. A family $Z$ is saturated when $CZ=Z$. Every intersection of saturated families is saturated.

There are two ways to read a list of instruments. One can record the tuple returned in each trial. Alternatively one can keep a separate range of values for each instrument, with the trial numbers erased. The first amounts to replacing the maps by one map into their product. The second is~\eqref{e:close}. Even a jointly injective family can lose information under the second convention. All the coordinates of a bit string determine the string. The ranges of those coordinates on an ensemble need not determine the ensemble.

For a saturated input $Z$ compare the two recursions
\begin{equation}
  X_Z^0=Y_Z^0=Z,\qquad X_Z^{j+1}=\Phi(X_Z^j),\qquad
               Y_Z^{j+1}=C\Phi(Y_Z^j).
\end{equation}
Only for $Z=G$ do we automatically have descending iteration. Suppress $Z$ in this case. The second recursion has an implementation using exclusively tables between rounds. If $J$ now denotes intersection of the inverse images within $G$, one sends a table $L$ to $P\Phi(JL)$. Starting at $PZ$, reconstruction gives precisely the displayed $Y_Z^j$. This statement concerns the information carried across a round. Computing one update may itself be expensive.

\begin{theorem}[Exactness at every horizon]\label{t:reconstruct}
For all $j$ one has $CX_Z^j\subseteq Y_Z^j$. The following are equivalent.
\begin{enumerate}
\item The two recursions agree at every step from every saturated input.
\item $\Phi$ maps saturated families to saturated families.
\item $C\Phi C=\Phi C$.
\end{enumerate}
For finite data let $V$ be the stationary value of $Y^j$. Then
\begin{equation}\label{e:station}
 CW\subseteq V,\qquad
 V=W\ \Longleftrightarrow\ V\subseteq\Phi(V),\qquad
 PV=PW\ \Longleftrightarrow\ V=CW .
\end{equation}
\end{theorem}
\begin{proof}
Induct on $j$ by monotonicity and extensivity, using saturation of $Y_Z^j$ to get the inclusion with $C$. The first step from a saturated input gives the second condition. Conversely, under the second condition $C$ does nothing after each update, by induction. The range of $C$ consists of the saturated families, giving the third formulation.

From the top, both iterations are decreasing and stationary after finitely many steps. The inclusion gives $CW\subseteq V$. If $V\subseteq\Phi(V)$, greatestness in Theorem~\ref{t:winning} gives $V\subseteq W$. The converse uses $\Phi(W)=W$. For the last equivalence apply $J$ to equality of the projections in one direction and use $PC=P$ in the other.
\end{proof}
This completes the proof of Theorem~\ref{t:preview} in conjunction with~\eqref{e:visible}. In particular an exact final list of observations may conceal the fact that some reconstructed assignments cannot be maintained. The distinction matters if the list will be used as input to another investigation.

\subsection{A certificate for a mistaken inference}
Fix an input $Z=CZ$, a state $s$ and a candidate $g$. The defect
\begin{equation}
               g\in (C\Phi Z)_s\setminus(\Phi Z)_s
\end{equation}
has a finite description in the original relations. For each instrument $i$, exhibit $g_i$ with $p_{si}g_i=p_{si}g$ and an admissible response in $Z_t$ to each edge from $g_i$. At the same time exhibit an edge $e:s\to t$ for which $S_e(g)\cap Z_t=\blank$. These tests are necessary and sufficient by expansion of the definitions. The universal part of the last test requires access to the complete successor list or a proof of its disjointness.

\begin{proposition}[The observations needed for one update]\label{p:hit}
Let $H\subseteq G_s$ be a desired answer, with a catalogue $\mathcal D$ of potential instruments. Put
\[
              B_g=\{p\in\mathcal D:p(g)\notin p(H)\}
                        \qquad(g\in G_s\setminus H).
\]
A selection $I\subseteq\mathcal D$ reconstructs $H$ exactly if and only if $I$ meets every $B_g$. The least number of instruments for a prescribed collection of target sets is the minimum size of a set meeting all their corresponding $B_g$ simultaneously. An empty $B_g$ certifies impossibility.
\end{proposition}
\begin{proof}
Every member of $H$ survives every selected test. A nonmember is rejected precisely when one of the selected instruments lies in $B_g$. Intersect the requirements over all target sets. Here intersection over an empty selection is $G_s$.
\end{proof}
The list of targets can include all actual iterates from the top. In that case the criterion is exact for reproducing this trajectory, by induction. When the demand concerns \emph{every} saturated input, the list of such inputs changes with the instruments, so the optimization cannot simply assume that list is fixed.

\subsection{A structural test}
Write $T_e(B)=\{g:S_e(g)\cap B\ne\blank\}$. If each $T_e$ takes saturated sets to saturated sets then $\Phi$ has the same property, since it intersects these sets at the source. The next result gives a test which avoids enumerating $B$ in the deterministic case.

\begin{proposition}\label{p:pre}
Suppose $R_e$ is a partial function $f$ with domain $D\subseteq G_s$. Then $T_e$ preserves saturation precisely when $D$ is saturated and each set
\[
             \{g\in D:p_{tj}(f(g))\in U\}
                       \quad (j,\ U\subseteq D_{tj})
\]
is saturated. It suffices that $D$ be saturated and each $p_{tj}f$ on $D$ factor through some single $p_{si}$.
\end{proposition}
\begin{proof}
The full target and each inverse image $p_{tj}^{-1}U$ are saturated. Their predecessors give necessity. A saturated $B$ is the intersection of inverse images of its individual reports. On $D$ a function preserves such intersections by inverse image. The factorization makes each displayed set an intersection of $D$ with a single observable condition.
\end{proof}
A nondeterministic successor demands more care. Different target instruments may require different witnesses in $S_e(g)$. A useful sufficient condition has an explicitly simultaneous part. Suppose for a saturated target $B$ the admissible successors in $B$ are the join of tables $K_j(g)$ on a fixed nonempty join tree. Suppose adjacent tables agree on their common coordinates for every $g$. Finally suppose for each $j$ the assertion $K_j(g)\ne\blank$ depends on one source instrument, possibly different for different $j$. By Theorem~\ref{t:tree} a successor exists if and only if all these assertions hold. Their conjunction is saturated. If this description is possible for every saturated $B$ and edge, Theorem~\ref{t:reconstruct} applies. One may first prune the tables by the two passes of Proposition~\ref{p:message}. The dependence on individual source instruments must then be checked on the \emph{pruned} tables.

\reading{The witness for a local value may depend on the instrument. Only a witness in the intersection can support the joint demand. The circled off-diagonal point passes each separate test.}{
\foreach \x in {0,1,2,3}{\foreach \y in {0,1,2,3}{\fill[ink!22] (\x,\y) circle(1.9pt);}}
\foreach \x in {0,1,2,3}{\fill[lake] (\x,\x) circle(3pt);}
\draw[rust,dashed](-.25,2)--(3.3,2);\draw[rust,dashed](1,-.25)--(1,3.3);
\draw[rust,thick](1,2)circle(4pt);
\node[note,below] at (1.5,-.4){admissible diagonal};
\node[test,text width=4.9cm,minimum height=0.8cm](a) at (7.3,2.8){first reading $1$ from $(1,1)$};
\node[test,text width=4.9cm,minimum height=0.8cm](b) at (7.3,1.45){second reading $2$ from $(2,2)$};
\node[warn,text width=4.9cm,minimum height=0.8cm](c) at (7.3,.1){assembled candidate $(1,2)$};
\draw[go](a.west) to[bend right=24](c.west);
\draw[go](b)--(c);
}

\subsection{Three separations}
Consider a single source with all four pairs of bits and one edge to a terminal singleton. The edge accepts precisely the diagonal $\Delta=\{00,11\}$. Observe the two bits separately. Then $W_s=\Delta$, $V_s=G_s$ and $PW=PV$. An exact report of surviving individual values gives a false answer to the question whether $01$ is maintainable.

Next give a state $s$ with these four pairs two successors $u,v$, each with one value. The edge to $u$ accepts only equal bits. The edge to $v$ accepts everything. Add an edge from $v$ to a terminal state with empty relation. At the first round $\Delta$ is retained at $s$ and the reconstruction there is full. At the second round both answers at $s$ are empty because $v$ has disappeared. All other components are exact. Thus equality of the final families does not imply equality at every stage.

For the third separation let $s$ have a total deterministic edge to a terminal bit, taking $(a,b)$ to $a+b$ modulo two. All candidates are winning. Starting from the top both procedures agree forever. Yet a saturated input supported only at bit zero in the target has a diagonal predecessor at $s$. Even perfect agreement along the whole trajectory need not imply~\eqref{e:preview}.

\begin{theorem}[An arbitrarily late observable error]\label{t:delay}
For each integer $d\ge2$ there is a finite acyclic graph with at most four realizations per state, affine relations over $\FP_2$ and singleton coordinate reports, with $Y^j=G$ for every $j$. The first inequality $PX^j\ne PY^j$ occurs at $j=d$. There is then no winning value at the initial state.
\end{theorem}
\begin{proof}
Take the path $s_0,\ldots,s_{d-1},t$, with a pair of bits at each $s_i$ and a singleton at $t$. The last edge accepts exactly $\Delta$. On edges $s_i\to s_{i+1}$ for $i\ge1$ use the identity. On the first edge permit either off-diagonal pair at the target independently of the source value. These are affine relations. From $G$ the first update changes only $s_{d-1}$, to $\Delta$, which reconstruction restores to the full cube. Hence $C\Phi(G)=G$.

In the exact iteration $\Delta$ first appears at $s_i$ in round $d-i$ for $i\ge1$, by induction through the identity edges. It persists thereafter. At $s_0$ there is a response until $s_1$ becomes diagonal. In round $d$ the response set is empty for every source value. The diagonal has both coordinate ranges full, so no individual report changed before round $d$.
\end{proof}
\reading{An error propagating against the direction of challenges. The indicated times are the first exact restrictions. Separate reports miss each diagonal and hence miss the final empty set.}{
\node[warn,text width=1.6cm,minimum height=0.8cm](a) at (0,0){$s_0$\\$\blank$};
\node[test,text width=1.6cm,minimum height=0.8cm](b) at (3.3,0){$s_1$\\$\Delta$};
\node at (5.3,0){$\cdots$};
\node[test,text width=1.6cm,minimum height=0.8cm](c) at (7.3,0){$s_{d-1}$\\$\Delta$};
\node[box,text width=1.6cm,minimum height=0.8cm](t) at (10.9,0){$t$\\$\ast$};
\draw[go](a)--node[note,above]{unequal}(b);\draw[go](b)--(4.85,0);
\draw[go](5.75,0)--node[note,above]{id}(c);\draw[go](c)--node[note,above]{equal}(t);
\node[note] at (0,-1.1){round $d$};\node[note] at (3.3,-1.1){round $d-1$};
\node[note] at (7.3,-1.1){round $1$};
\draw[back](7.3,-1.65)--(0,-1.65);
}

\subsection{The placement of a missing comparison}
Allow a new binary instrument, equality of the two readings, at a selection of the states in the path. For agreement of the initial winning set with the exact one it is necessary and sufficient to equip \emph{every} $s_i$ with $1\le i<d$. With the instrument present the diagonal is saturated and moves one step backwards at each round. At the first unequipped intermediate state encountered from the right it expands permanently to the full cube. All earlier states then remain full, including the initial one. At $s_0$ the empty set already reconstructs exactly.

The example assigns a price to communication across successive languages. A critic with access to the entire graph can prove impossibility by composing relations once. A procedure compelled to communicate only the specified separate tables needs the additional comparison at every intervening stage. An estimate of the difficulty of the problem that omits this communication rule would conflate two distinct tasks.

\subsection{A least language adequate for the future}\label{s:refinement}
A research system detects a false possibility at one step of a calculation. It can propose an additional reading that excludes it. Is there a sense in which the calculation itself determines the language the system should invent? The answer depends on whether a distinction can be made one side at a time.

Work at a single site with a finite set $G$ of candidates. Allow a monotone update $F:\Pow(G)\to\Pow(G)$, for instance the predecessor along a loop. Call a family $\mathcal K$ of subsets of $G$ a language of observations if it consists of the saturated sets for some collection of maps as in~\eqref{e:close}. We compare languages by inclusion of their saturated sets. Thus a finer language permits at least as many exact assertions about an ensemble. Given the original language $\mathcal O$, call $\mathcal K$ an exact refinement if
\[
        \mathcal O\subseteq\mathcal K,\qquad
        S\in\mathcal K\ \Longrightarrow\ F(S)\in\mathcal K .
\]
By Theorem~\ref{t:reconstruct} the second condition is precisely the guarantee at every horizon. The identity reading on $G$ always suffices. Form the family of assertions forced on every successful design,
\begin{equation}\label{e:forcedlanguage}
 \mathcal K_*=\bigcap_{\mathcal K\ {\rm exact\ refinement}}\mathcal K .
\end{equation}
This family contains $G$ and is closed under intersections and under $F$. The difficulty lies in realizing it by observations.

\begin{theorem}[The obstruction to a least exact refinement]\label{t:observationbase}
A least exact refinement exists if and only if the complement of every proper meet-irreducible of $\mathcal K_*$ belongs to $\mathcal K_*$. In that event $\mathcal K_*$ is the least refinement and can be realized using only binary readings.
\end{theorem}
\begin{proof}
Let $\mathcal K$ be any intersection-closed family containing $G$. Call $B$ a cut if $B$ and $G\setminus B$ both belong to $\mathcal K$. Suppose that $\mathcal K$ comes from observations $p_i$. Given $S\in\mathcal K$ and $x\notin S$, some $p_i(x)$ lies outside $p_i(S)$. The set $p_i^{-1}p_i(S)$ is a cut containing $S$ and missing $x$. Indeed each side is the inverse image of a set of outcomes of a single reading, hence saturated. Thus every $S$ is the intersection of the cuts containing it. If $S$ is proper meet-irreducible, one of those cuts must equal $S$.

Conversely every $S$ is the intersection of the proper meet-irreducibles above it. For each $x$ outside $S$, maximize a member containing $S$ and omitting $x$. Every strictly larger member contains $x$, which proves irreducibility. This is the separation argument of Part I applied to assertions about an entire population. If each such irreducible is a cut, use its indicator as a reading. Each side belongs to $\mathcal K$, so every set reconstructed from separate ranges belongs to $\mathcal K$. Each member is reconstructed since the indicators exclude every point outside it. The constant reading may be retained throughout, since the original nonempty family of instruments already makes $\blank$ saturated.

Apply the criterion to~\eqref{e:forcedlanguage}. Any least exact refinement must equal the intersection. Once this intersection is realizable, its stability under $F$ makes it exact.
\end{proof}

\begin{proposition}[An assertion without its complement]\label{p:noleast}
Even for a single relational predecessor on four points the exact refinements of a constant observation need not have a least element.
\end{proposition}
\begin{proof}
Write $G=\{a,b,c,d\}$ and $A=\{a,b\}$. Use the relation $A\times G$, so $F(S)=A$ for nonempty $S$ and $F(\blank)=\blank$. Every exact language contains $A=F(G)$. One exact design measures membership in $A$. Its only other proper nonempty saturated set is $A^c$. A second measures membership in $\{c\}$ and in $\{d\}$ separately. The two negative outcomes together define $A$, but $A^c$ has both outcomes for each reading and reconstructs to $G$. This design too is exact. Consequently $\mathcal K_*=\{\blank,A,G\}$. Its proper meet-irreducible $A$ has no complement in the family.
\end{proof}

\reading{The ordering is inclusion of saturated families. Both upper designs reproduce every update. The lower family contains precisely the assertions they must share. A single binary reading for $A$ would also provide its missing complement.}{
\node[box,text width=3.7cm,minimum height=1.0cm](u) at (0,2.5){one reading\\$\{\blank,A,A^c,G\}$};
\node[box,text width=3.7cm,minimum height=1.0cm](v) at (7.8,2.5){two readings\\$\one_{\{c\}},\ \one_{\{d\}}$};
\node[warn,text width=3.7cm,minimum height=1.0cm](w) at (3.9,0){forced assertions\\$\blank\ \subsetneq\ A\ \subsetneq\ G$};
\draw[go](w)--(u);\draw[go](w)--(v);
\node[note,right] at (6.05,0){$A^c\notin\mathcal K_*$};
}

The failure is a consequence of keeping the readings separately. A single reading of the ordered pair of answers in the second design would recognize the union of its two exceptional fibres. The two designs would then have a common coarser exact one. Nor does the failure preclude a minimum number of instruments. In the example one instrument suffices. The distinction is between minimizing a price and exhibiting an object through which every successful construction can be compared.

There is a practical way to challenge an artificial investigator claiming that its proposed new observation is inevitable. Ask which assertion every exact continuation must express. Then ask whether every exact continuation must also express the complement. A correct answer to the first demand can coexist with a counterexample to the second. A research system that stores only the intersection of its successful proposals may have stored a language which no one can use under its own rules of observation.

\subsection{Compulsory assertions}\label{s:forcing}
Can we compute the common assertions without first designing all the languages? Consider a finite population $G$ and a list $\mathcal B$ of subsets which a design must recognize, including $\blank$ and $G$. There is a dynamic interpretation of this specification. Start with the constant reading and require exactness separately for each predecessor along $B\times G$, for $B\in\mathcal B$. The image of $G$ under this predecessor is $B$, and the only other possible image is $\blank$. Thus the admissible languages are precisely those containing $\mathcal B$.

Write $\mathcal H(\mathcal B)$ for the intersection of these languages. Let $\langle\mathcal B\rangle_\cap$ denote the family of intersections of subfamilies, and put
\[
   [a]_{\mathcal B}
   =\{y\in G:\ \forall B\in\mathcal B,\ (a\in B\ \Longleftrightarrow\ y\in B)\}.
\]
There is an asymmetry between recognition of an individual and recognition of a population. Agreement on the former admits an extra source of necessity.

\begin{theorem}[Compulsory assertions]\label{t:forcedformula}
For separate readings, the assertions common to all designs satisfying the specification are exactly
\begin{equation}\label{e:forcedformula}
 \mathcal H(\mathcal B)
 =\langle\mathcal B\rangle_\cap
   \ \cup\ \big\{\{a\}:[a]_{\mathcal B}=\{a\}\big\}.
\end{equation}
\end{theorem}
\begin{proof}
Every design recognizes intersections. If two points give identical readings, they agree on membership in every saturated set. Consequently $[a]_{\mathcal B}=\{a\}$ implies that reconstruction from the separate reports of $\{a\}$ returns $\{a\}$. For the converse concerning singletons, use just the indicators of the members of $\mathcal B$. Reconstruction from a single point returns exactly its class.

Suppose now that $S$ contains distinct points $a,b$ and is not an intersection of prescribed sets. Choose
\[
          x\in\left(\bigcap_{B\in\mathcal B,\ S\subseteq B}B\right)
                            \setminus S .
\]
We shall meet the specification while making it impossible to exclude $x$ from the reconstruction of $S$. Permit every binary test $U$ for which some point of $S$ has the same answer as $x$. This is a separate witness for each test. All these tests taken together still admit $x$ when only their ranges are reported.

Fix $B\in\mathcal B$. If the test of $B$ is permitted, it makes $B$ saturated. Otherwise $x$ lies on one side of $B$ and all of $S$ on the other. Our choice of $x$ excludes $S\subseteq B$ with $x\notin B$. Thus $x\in B$ and $S\cap B=\blank$. Both $B\cup\{a\}$ and $B\cup\{b\}$ are permitted tests. Their intersection is $B$. This proves that every prescribed set is saturated, whereas $S$ is not. The empty set is already prescribed.
\end{proof}

Equation~\eqref{e:forcedformula} provides two different certificates. To justify a compulsory assertion one exhibits an intersection or verifies the uniqueness of a point's membership pattern. To disprove necessity for a population it suffices to give $x$ and two distinct members. Only two replacement tests per failed prescription are needed. The replacement depends on the particular assertion being challenged. Taking all replacements for all challenges at once could make the very assertion under dispute recognizable.

For example let $G=\{a,b,c\}$ and prescribe $\{a\}$ in addition to the trivial sets. The common family consists of the trivial sets and $\{a\}$. Its failure to contain $\{b,c\}$ precludes a least design. For two points, every proper nonempty prescription separates the two membership patterns. Both singletons are then compulsory. Three is therefore the smallest population on which this obstruction occurs. Proposition~\ref{p:noleast} exhibits it with neither side of the disputed cut a singleton.

One can measure how often the obstruction occurs in a small complete census. For each row below we include the two trivial sets, vary the other prescriptions independently and count specifications admitting a least design.
\begin{center}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}rrrr@{}}
\toprule
$|G|$ & Languages & Specifications & With a least design\\
\midrule
1&1&1&1\\
2&2&4&4\\
3&8&64&39\\
4&121&16,384&6,748\\
\bottomrule
\end{tabular*}
\end{center}
A direct enumeration covers subfamilies of the $2^{|G|-1}-1$ nonconstant cuts, retaining both sides of each chosen cut and closing under intersection. It removes duplicate languages. For each specification it intersects the languages containing it, compares the result with~\eqref{e:forcedformula}, and checks realizability both by direct lookup and by separation with complemented sets. These are counts on labelled populations. They carry no presumption about a distribution of requirements in actual science.

For a general update $F$ one can still use~\eqref{e:forcedformula} to produce lower bounds on the assertions forced by exactness. Start with $\mathcal B_0=\mathcal O$ and form
\[
    \mathcal B_{j+1}=\mathcal H(\mathcal B_j)\cup
          \{F(S):S\in\mathcal H(\mathcal B_j)\}.
\]
Every exact refinement contains each stage by induction. The sequence is increasing and stops on a finite population. If the stationary family is realizable it is the least exact refinement, since it contains $\mathcal O$ and is stable under $F$. Failure of this sufficient test alone would give no licence to claim impossibility. The effect of $F$ on optional assertions would still have to be examined.

\section{The price of a distinction}\label{s:memory}
\subsection{Access to the hidden state}
A policy in Theorem~\ref{t:winning} sees the current realization. Giving that information to a mathematician charged with inferring the realization from partial reports would beg the question. We must say how a hidden distinction reaches the place where a choice is made.

Let $H$ be a finite nonempty set of situations. The observer receives $o(h)\in O$, and must choose one of the actions in a nonempty set $K_h\subseteq A$, with $A$ finite. Think of $K_h$ as the possible replies admitting a safe continuation if the current situation were known. A second observer, who can see $h$, may send one of $m$ symbols before the choice. We charge for the size of this alphabet. A protocol consists of maps
\begin{equation}\label{e:protocol}
        e:H\to [m],\qquad d:O\times[m]\to A,\qquad
                    d(o(h),e(h))\in K_h ,
\end{equation}
where $[m]=\{1,\ldots,m\}$. An equivalent interpretation is that a memory register may have been set when $h$ was known and is read after access has been lost. There is no claim that the register can be set from $o(h)$ alone.

For a nonempty fibre $F=o^{-1}(u)$ let $\mathcal E_F$ consist of its inclusion-minimal subsets $B$ with $\bigcap_{h\in B}K_h=\blank$. A proper colouring of the hypergraph $(F,\mathcal E_F)$ assigns colours so that no edge is monochromatic. Its chromatic number is the least number of colours required. An edgeless nonempty hypergraph has chromatic number one.

\begin{theorem}[Three expressions for the cost of an observation]\label{t:mem}
The least $m$ in~\eqref{e:protocol} is the maximum over nonempty fibres $F$ of either of the following equal numbers:
\begin{equation}\label{e:transversal}
  \chi(F,\mathcal E_F)
    =\min\{|D|: D\subseteq A,\ D\cap K_h\ne\blank\ (h\in F)\}.
\end{equation}
If every pairwise intersecting subfamily in each fibre has nonempty total intersection, it suffices to colour the ordinary graph joining $h,h'$ when $K_h\cap K_{h'}=\blank$.
\end{theorem}
\begin{proof}
All states with a given observation and message must have a common action. By finiteness this holds exactly when that class contains no minimal set with empty intersection. The messages therefore give a proper colouring. Conversely choose one action for each colour class and use it in the decoder, filling unused entries arbitrarily. Colours may be reused between fibres because the observation is available to the decoder.

The actions selected for the colours form a set $D$ meeting each $K_h$. Given such a $D$, colour each $h$ by one of the actions in $D\cap K_h$. Every class has that action in common. This gives the equality. Under the last hypothesis every minimal obstruction has size two since singleton sets have a permitted action.
\end{proof}
Intervals on a finite chain have the required property. In a pairwise intersecting family the largest left endpoint belongs to every interval. Connected vertex sets of a finite tree have it as well. Root the tree. Each connected set has a unique vertex nearest the root, since the path between two distinct nearest vertices would pass through a nearer one. Choose the deepest among these nearest vertices, say $v$ for a set $B$. For any other set $D$ and $w\in D\cap B$, the two nearest vertices occur on the path from the root to $w$. The nearest one for $D$ is at or above $v$, so the path inside $D$ to $w$ contains $v$. This proves the common intersection assertion.

\begin{example}[An invisible third demand]\label{x:memory}
Take three situations with one observation and
\[
 K_1=\{a,b\},\qquad K_2=\{b,c\},\qquad K_3=\{a,c\}.
\]
The pair graph has no edges. The hypergraph has the single edge $\{1,2,3\}$. One message fails. Two suffice, using $b$ for the first two situations and $a$ for the third. Asking for three messages would impose distinct colours on every pair in a hyperedge, which has no justification in the protocol.
\end{example}

\reading{Two descriptions of the same communication problem. A column on the left can serve every marked row in that column. On the right the single forbidden monochromatic triple admits the indicated two colours.}{
\foreach \x/\a in {0/a,1/b,2/c}{\node at (\x,3){$\a$};}
\foreach \y/\a in {2/1,1/2,0/3}{\node at (-.8,\y){$\a$};}
\foreach \t in {-.5,.5,1.5,2.5}{\draw[gray!45](\t,-.5)--(\t,2.5);\draw[gray!45](-.5,\t)--(2.5,\t);}
\foreach \x/\y in {0/2,1/2,1/1,2/1,0/0,2/0}{\fill[ink](\x,\y)circle(3pt);}
\draw[lake,thick,rounded corners] (.62,.65) rectangle(1.38,2.35);
\draw[rust,thick,rounded corners] (-.38,-.35) rectangle(.38,.35);
\draw[go](3,1)--(4.25,1);
\draw[ink,dashed,rounded corners=14pt](4.95,-.55) rectangle (9.05,2.95);
\node[test,text width=1cm,minimum height=0.75cm](a) at (5.6,2){$1:b$};\node[test,text width=1cm,minimum height=0.75cm](b) at (8.4,2){$2:b$};
\node[warn,text width=1cm,minimum height=0.75cm](c) at (7,.3){$3:a$};
}

\subsection{The gap can grow without bound}
Take $A$ of size $2k+1$ and let the situations be all $(k+1)$-subsets of $A$, each such subset itself being the allowed action set. Use one observation. Two action sets always intersect. Yet any $k$ actions miss the entire complementary $(k+1)$-set. Any $k+1$ actions meet all sets, since the complement then has size $k$. Hence the graph gives one while the exact answer is $k+1$. In this example each additional obstruction beyond a pair concerns the simultaneous availability of a single answer.

There is also no simplification in assuming that actions have names chosen by the observer. For any finite hypergraph with no empty or singleton edge, take $A$ to be the maximal vertex subsets containing no edge. Permit at $h$ precisely those members of $A$ which contain $h$. A set of situations has a common action exactly when it lies in an edge-free set, equivalently when it contains no edge. The minimal obstructions are precisely the inclusion-minimal edges of the given hypergraph. Thus the compatibility problem already contains every finite instance of this type.

\subsection{A different problem when the observer must learn}
Now there is no helper. A finite nonempty set $S$ carries an observation $o:S\to O$, action sets $K_s$ and a transition relation $T(s,a)\subseteq S$, nonempty whenever $a\in K_s$. A state is chosen adversarially. A controller sees the current observation, chooses an action, and sees the observation of the next state. It loses immediately if the action is forbidden at the actual state. We require safety for every legal evolution. Randomization with an absolute requirement on every possible choice of random bits offers no advantage, since a fixed choice of bits is a special case.

A belief is a nonempty subset $B$ of an observation fibre. It describes all possible states after a visible history. For $a\in K(B)=\bigcap_{s\in B}K_s$ let
\begin{equation}
 B[a,u]=o^{-1}(u)\cap\bigcup_{s\in B}T(s,a).
\end{equation}
Only nonempty updates are possible. Write $\mathcal B$ for all beliefs and put
\begin{equation}\label{e:belief}
 \Psi(\mathcal X)=\{B:\exists a\in K(B)\quad
   \forall u\in O,\ B[a,u]\ne\blank\Rightarrow B[a,u]\in\mathcal X\}.
\end{equation}
Here a common action precedes the next observation. Reversing these quantifiers would allow a guess of an observation which itself depends on the guess.

\begin{theorem}[Sufficiency of current uncertainty]\label{p:belief}
A belief permits safety for $r$ actions exactly when it belongs to $\Psi^r(\mathcal B)$. It permits indefinite safety exactly when it belongs to the stationary value $\mathcal W$ of this iteration. On $\mathcal W$ a deterministic controller storing the belief suffices. If $B\in\mathcal W$, each nonempty subset of $B$ belongs to $\mathcal W$.
\end{theorem}
\begin{proof}
The update is exact. Every actual next state belongs to the displayed union and has the indicated observation. Every member of the intersection is attainable from some possible current state by definition. At horizon zero all beliefs qualify. At the next horizon one action must be legal for every possible state. Conditional on each observation with nonempty update, the remaining strategy must be safe from the entire new belief. Conversely attach the strategies chosen for those observations to the first action. This proves the recursion without assuming that the controller already uses beliefs as memory.

Monotonicity and finiteness imply stationarity. An infinite strategy passes every horizon test. At stationarity choose one witnessing action at each surviving belief, then update the stored set. The resulting rule stays among surviving beliefs. Finally a strategy safe from $B$ is safe from any smaller nonempty set by following the same history rule. This proves the final assertion.
\end{proof}
The number of stored values is at most $\sum_{u\in o(S)}(2^{|o^{-1}u|}-1)$. One can often do better. A controller needs to select \emph{one} safe behaviour. Two beliefs that permit different collections of behaviours may still admit the same selection. For example the action sets $\{a,b\}$ and $\{b,c\}$ at two absorbing states give different legal languages and the same constant safe action $b$. An equivalence that preserves the complete language, of the kind used for prediction in Part II, would separate them unnecessarily.

\subsection{An exact test for a finite register}
Fix an initial belief $B_0$ and a set $M$ of $m$ memory values. The output from memory $i$ and observation $u$ is $a(i,u)$. The next memory is $f(i,u,v)$ if the new observation is $v$. The intermediate action need not be supplied as an argument since it is determined by $i,u$. An initial register value $i_0$ is specified.

\begin{proposition}[A certificate of bounded memory]\label{p:register}
Such a controller wins if and only if there are sets $D_{i,u}\subseteq o^{-1}u$ with $B_0\subseteq D_{i_0,o(B_0)}$, where $o(B_0)$ denotes the common observation, satisfying for every $s\in D_{i,u}$
\begin{align}
      &a(i,u)\in K_s,\\
      &T(s,a(i,u))\cap o^{-1}v\subseteq D_{f(i,u,v),v}
                                             \qquad(v\in O).
\end{align}
Empty sets are allowed. Thus minimizing $m$ can be done by a finite search with the belief bound as an upper limit whenever $B_0$ is winning.
\end{proposition}
\begin{proof}
Take for $D_{i,u}$ all states reachable with that register and observation under the controller. Safety gives the first condition and reachability the second. Conversely induct on the length of a run. The actual state always lies in the indicated $D_{i,u}$, so the next action is legal and the induction continues. The remaining search ranges over maps and subsets of finite sets, using $O=o(S)$.
\end{proof}
The sets attached to different memory values may overlap. A real state can be reached by two histories which the controller remembers differently. Forcing the sets to be a partition of $S$ would exclude such controllers. In contrast to the one-shot computation one must now certify closure of a family of common choices under every observation.

\begin{corollary}[An obstruction to merging]\label{t:distinguish}
Consider histories reachable under one controller with the same observation and memory. The union of their beliefs belongs to $\mathcal W$ if the controller wins. In particular, a collection of such histories with losing union cannot share a memory value in a winning implementation.
\end{corollary}
\begin{proof}
The future controller beginning at the shared memory is legal from every state in the union. Otherwise append a failing continuation to a history realizing its first state. This contradicts safety. Apply Theorem~\ref{p:belief}.
\end{proof}

\subsection{A distinction that has to survive silence}
Let $q\ge2$. From an initial state a compulsory action leads to one of $q$ states $u_i$ displaying distinct symbols $i$. A second compulsory action takes $u_i$ to $v_i$ with common observation $\ast$. There the only legal action is $i$, and it returns to the initial state. The $q$ histories ending at $v_i$ occur regardless of the controller's choices up to that time. Each pair has a losing union. Thus $q$ memory values are necessary. Storing $i$ when it appears and keeping it through the silent transition suffices. If the observation at $u_i$ is also erased, all $v_i$ become possible after one and the same history. No amount of memory now suffices.

\reading{An early observation is needed later. At the last column all visible symbols coincide. Erasing the middle labels removes the information that could have been stored.}{
\node[box,text width=1.8cm,minimum height=0.75cm](s) at (0,1.5){start};
\foreach \y/\i in {3/1,1.5/2,0/q}{
\node[test,text width=1.8cm,minimum height=0.75cm](u\i) at (3,\y){$u_{\i}:\i$};
\node[box,text width=1.8cm,minimum height=0.75cm](v\i) at (6,\y){$v_{\i}:\ast$};
\draw[go](s)--(u\i);\draw[go](u\i)--(v\i);
\draw[go](v\i)--node[note,above]{reply $\i$}(8.7,\y);}
\node[note] at (3,.75){$\vdots$};\node[note] at (6,.75){$\vdots$};
}

This example supplies a useful test of any claim about intelligence made in terms of memory alone. A register can retain a past distinction. It cannot recover a distinction absent from every possible past. The order of epistemic operations matters as much as their capacity. We next ask what survives when the history has no prescribed final length and even the alphabet can grow.

\section{The horizon of an expanding language}\label{s:growth}
\subsection{A choice made at every finite scale}
Let $K_n$ be the set of admissible descriptions at level $n\ge0$. There are maps $\rho_n:K_{n+1}\to K_n$. Write $\rho_{m,n}$ for the composite from level $m$ down to $n$, with $\rho_{n,n}=\id$. A higher description may introduce new sorts of observations. The map must still say what it means for the earlier description. We require neither a common alphabet at all levels nor an extension of every admissible description. We do assume that these comparison maps have been specified.

A point of the inverse limit is a family $k_n\in K_n$ with $\rho_n(k_{n+1})=k_n$. For a fixed $n$, the list of descriptions with a chance of lasting is
\begin{equation}\label{e:survive}
                    K_n^\infty=\bigcap_{m\ge n}\rho_{m,n}(K_m).
\end{equation}
The quantifiers defining this set allow unrelated lifts for every $m$. A single coherent family of lifts would have a stronger meaning.

\begin{theorem}[Realization at all scales]\label{t:compact}
For finite $K_n$, the image at level $n$ of the inverse limit is exactly $K_n^\infty$. The restricted maps $K_{n+1}^\infty\to K_n^\infty$ are surjective. In particular a coherent family exists whenever every level is nonempty.
\end{theorem}
\begin{proof}
For $a\in K_n^\infty$ consider the sets at level $n+1$
\[
      \rho_n^{-1}(a)\cap\rho_{m,n+1}(K_m),\qquad m\ge n+1.
\]
They are nonempty by the definition of $a$ and nested by compatibility of composites. In a finite set their intersection is nonempty. Any member lies in $K_{n+1}^\infty$ and maps to $a$. Recursively choose lifts and complete the earlier levels by restriction. Conversely each point of an inverse limit supplies all the finite lifts in~\eqref{e:survive}. Finally if all levels are nonempty then for fixed $n$ the images in~\eqref{e:survive} are nonempty nested finite sets, so there is an $a$ from which to start.
\end{proof}
For example take two points $a_n,b_n$ at each level and send both to $a_{n-1}$. There is exactly one coherent family. The other point at every level is lost. Requiring surjectivity of the original maps would miss this simplest instance of selection by a future.

\reading{Finite descriptions can be admissible at a level and still have no arbitrarily long continuation. Arrows forget the last distinction. The lower row consists of points with no lift to the next level.}{
\foreach \i in {0,1,2,3}{
\node[test,text width=1.4cm,minimum height=0.75cm](a\i) at (2.8*\i,2.1){$a_{\i}$};
\node[warn,text width=1.4cm,minimum height=0.75cm](b\i) at (2.8*\i,0){$b_{\i}$};}
\foreach \i/\j in {1/0,2/1,3/2}{
\draw[go](a\i)--(a\j);\draw[go](b\i)--(a\j);}
\node at (9.9,2.1){$\cdots$};\node at (9.9,0){$\cdots$};
}

\subsection{The reach of finite tests}
In an expanding investigation a finite fragment may include the same decision at several levels of a proposed language. One must record the compatibility equations as well as the individual experiments. A particularly flexible formulation uses a set $I$ of decision sites with nonempty finite domains $D_i$. A constraint is a subset of $\prod_{i\in F}D_i$ for some finite $F\subseteq I$. We use classical set theory with choice for arbitrary $I$. The countable case with enumerated domains admits the preceding elementary proof.

\begin{theorem}[Compactness with changing instruments]\label{t:finite}
A family of these constraints has a simultaneous assignment if and only if each finite subfamily has one. The conclusion remains valid with a prescribed finite partial assignment if every finite subfamily is satisfiable subject to it.
\end{theorem}
\begin{proof}
Fix a well-ordering of the sites. Maintain finite satisfiability of the original constraints together with singleton constraints recording values already chosen. At the next site $i$, if each possible value destroys finite satisfiability, take one finite witness for each value in $D_i$. The union of these witnesses, omitting the proposed constraint at $i$, is finite. Any solution to it has some value at $i$ and contradicts the witness for that value. Thus a value is available. At a limit step any finite objection uses only finitely many earlier choices and would already have occurred. Transfinite recursion assigns every coordinate. Each original constraint is respected because it can be tested together with the finitely many singleton choices on its support. The reverse direction is restriction. Include a prescribed partial assignment as singleton constraints at the outset.
\end{proof}
If $I$ is countable, exhaust it by increasing finite sets. On each set use all constraints supported there. There are only finitely many distinct constraints with a given finite support, so these level sets are nonempty. Restriction gives Theorem~\ref{t:compact}. This version separates existence from the ability to choose effectively among the surviving points.

\begin{corollary}[Strategies in a language with no last stage]\label{c:infinite}
Suppose that on the tree of histories the possible decisions at each node form a finite nonempty set. All requirements on the decisions, including agreements across histories and levels of a language, are constraints on finite sets of nodes. A strategy satisfying all requirements exists if every finite collection of requirements is jointly attainable. In particular with only edge conditions and a prescribed start, strategies at every finite horizon suffice.
\end{corollary}
\begin{proof}
Assign a decision site to each history. Include the common-past conditions by using one site per prefix, as in Proposition~\ref{p:history}. Apply Theorem~\ref{t:finite}. In the last assertion a finite list of edges has bounded depth and the given horizon strategy covers it.
\end{proof}
Here a finitely specified rule requiring infinitely many decisions to obey a disjunction need not be a constraint on a finite set of sites. For example a rule that there must eventually be a one is consistent with any finite number of requirements that the $j$th bit be zero. It is inconsistent with all of them. The distinction concerns the support of a test, even if the text of the rule is short.

\subsection{When the finite tests run out}
At a single site with domain $\N$ require $m\ge n$ for every $n\in\N$. All finite tests can be met and the entire list cannot. A dynamic form of the same failure is more revealing. Take positions $\N\cup\{\ast\}$ with a single challenge. At $\ast$ any natural number may be chosen. At $m$ one must choose a smaller natural number. At zero the challenge has no response. Then
\[
 X^r=\{\ast\}\cup\{m:m\ge r\},\qquad
 X^\omega=\bigcap_{r<\omega}X^r=\{\ast\},\qquad
 X^{\omega+1}=\Phi(X^\omega)=\blank .
\]
The finite formula follows by induction. A first answer to the challenge at $\ast$ has a finite bound, however large, on the remaining length. Thus $\ast$ survives every finite test and still has no winning continuation.

This construction has no fixed countable bound on the length of its transfinite generalizations. On the ordinals $\beta<\gamma$ permit every smaller ordinal as a successor. At a limit stage intersect earlier iterates. By transfinite induction
\begin{equation}\label{e:ordinal}
                   X^\alpha=\{\beta<\gamma:\alpha\le\beta\}
                        \qquad(\alpha\le\gamma).
\end{equation}
At a successor stage there must be a smaller ordinal at least $\alpha$, equivalent to being at least $\alpha+1$. At a limit the displayed intervals intersect in exactly the asserted interval. Thus every ordinal $\gamma$ occurs as the first stationary stage in a suitable set-sized example. There is no single such graph containing all ordinals as vertices.

\begin{proposition}[The role of finite branching]\label{p:branch}
If every $S_e(g)$ is finite, the operator $\Phi$ preserves intersections of nonempty decreasing sequences of families. Consequently iteration from the top reaches its greatest fixed point by $\omega$, even with infinitely many states and infinitely many challenges from each state.
\end{proposition}
\begin{proof}
The nontrivial inclusion concerns a $g$ with a response to each challenge at every stage. For a fixed edge $e$, the sets $S_e(g)\cap X^r_t$ are nested nonempty subsets of a finite set. A point of their intersection gives a response in the limit family. The argument applies separately to every $e$, proving the inclusion. Apply the result to the finite iterates and use the induction bounding every postfixed family by each iterate.
\end{proof}
The compactness needed here lies on the existential side of the game. An arbitrarily large collection of challenges causes no difficulty for the intersection argument. A single challenge with an unbounded choice of answers can invalidate it.

\subsection{Existence beyond any effective list of proposals}
There is a further boundary even for two readings and decidable finite tests. Fix an effective enumeration $(P_i)_{i\ge0}$ of programs with one natural input and possible outputs $0,1$, allowing nontermination. Finite simulation is effective. By a computable infinite sequence we mean one whose $i$th bit is output by a single such program on every input $i$.

\begin{theorem}[A tree with no computable branch]\label{t:diag}
There is a decidable prefix-closed set of finite bit strings meeting every length and having no computable infinite branch.
\end{theorem}
\begin{proof}
At length $n$ accept $x$ exactly when, for all $i<n$, if $P_i(i)$ has returned a bit $b$ within $n$ steps, then $x_i=1-b$. These are finitely many bounded simulations. Passing at $n$ implies passing at every shorter length because fewer simulations have terminated there. At a given length no two constraints fix the same coordinate to different values. Hence there are strings at every length. Theorem~\ref{t:compact} gives an infinite branch. If a program $P_j$ computed its bits, $P_j(j)$ would return its $j$th bit in finite time. Any sufficiently long prefix would then require the opposite bit.
\end{proof}
This is the classical diagonal construction in the form needed here. It assumes an enumeration of programs, with no decision procedure for totality. Its conclusion is stronger than the assertion that a particular search algorithm has failed. Every computable proposal for a branch fails at some coordinate. Yet a single noncomputable function deciding which diagonal simulations halt would give a branch by reversing the returned bits and using zero otherwise.

What can a future intelligence change in this example? More time for a fixed total program cannot produce a branch. A stronger oracle can. If the same question is posed again with an effective enumeration of programs \emph{relative to that oracle}, the diagonal proof relativizes. One can cross a given boundary and retain a precise reason why that crossing gives no last boundary. A claim that anything beyond a presently available class of descriptions must be incoherent has no support in this argument. Neither does a claim that an oracle of the required kind has a physical realization.

\subsection{No prior inventory of discoveries}
A distinction between two kinds of openness is essential. An indefinitely expanding but specified system has a set of sites and a notion of comparison. Compactness says something exact about it. The invention of a new kind of comparison may require a new such system. A present proof quantifying over all sites of the first system cannot acquire the second quantifier merely by being called universal.

There is still a way to ask a precise question about a discovery for which we have no present design. One can specify what its restriction to known observations must do and what future acts it must make possible. Existence of an object with that interface may be meaningful before a method of constructing one is known. The diagonal example separates these two achievements as sharply as possible. The next two sections examine still stronger requirements on a proposed change, preservation of frequencies and preservation of the cost of expressing a law.

\section{When possibilities have weights}\label{s:prob}
\subsection{The data that survive counting}
An event can be possible and have the wrong probability. The loss of information in passing from frequencies to support is particularly severe when all rows have positive weight. We stay with finite alphabets. Write $\Delta(D)$ for the nonnegative real functions on $D$ summing to one. If $f:D\to E$, write
\[
                 (f_*\mu)(y)=\sum_{x:f(x)=y}\mu(x).
\]
For contexts covering $X$ as in Section~\ref{s:comparison}, suppose $\mu_C\in\Delta(\mathcal A(C))$. Agreement on overlaps now means equality of pushed-forward distributions, a stronger condition than equality of supports. The question is existence of a $\nu\in\Delta(\mathcal A(X))$ with $(\pi_C)_*\nu=\mu_C$ for every $C$. This is the finite marginal problem. Its relation to contextuality and to semiring-valued consistency has been studied in \cite{abr,atk,amm}.

\begin{proposition}[Where support reasoning stops]\label{p:supp}
If such a $\nu$ exists, then the local supports are exactly realizable. Conversely every exactly realizable family of supports on a nonempty family of contexts, with at least one nonempty table, admits some consistent system of positive weights on its allowed rows and zero weights elsewhere.
\end{proposition}
\begin{proof}
The support of a finite sum of nonnegative masses under a map is the image of the support. Take the support of $\nu$ as common realization. Conversely choose a strictly positive mass function on the nonempty join of the tables and normalize. Its marginals have the prescribed supports.
\end{proof}
The converse allows the weights to be chosen. Prescribing the weights before requesting a realization changes the problem. This distinction between two orders of choice has the same form as the one encountered for strategies.

\subsection{Extension across a separator}
Let $U,V$ be sets of variables with common part $S$. Write $x_U,x_V,x_S$ for restrictions of $x$ on their union. Suppose distributions $\alpha,\beta$ on the first two sets have common marginal $\eta$ on $S$. Define
\begin{equation}\label{e:glue}
 \lambda(x)=
 \begin{cases}
 \alpha(x_U)\beta(x_V)/\eta(x_S),&\eta(x_S)>0,\\
 0,&\eta(x_S)=0.
 \end{cases}
\end{equation}
For a given $x_U$ with positive separator mass, summation over $x_{V\setminus S}$ cancels the denominator. For zero separator mass every corresponding $x_U$ has zero mass by nonnegativity. Thus the marginal is $\alpha$ in either case, and likewise $\beta$. In particular the total is one.

\begin{theorem}[A canonical distribution on a join tree]\label{t:weighted}
If the contexts have a finite join tree and adjacent marginals agree, there exists a joint distribution. On assignments whose separator masses are positive it is possible to take
\begin{equation}\label{e:factor}
       \nu_*(x)=
       \frac{\prod_i\mu_i(x_{C_i})}
            {\prod_{ij\in E}\mu_{ij}(x_{C_i\cap C_j})},
\end{equation}
where each edge occurs once and $\mu_{ij}$ denotes the common marginal. Set the value to zero elsewhere. Among joint distributions with the specified marginals, $\nu_*$ uniquely maximizes entropy.
\end{theorem}
\begin{proof}
Remove a leaf $j$ with neighbour $i$. The intersection of the leaf with the entire remaining union is its separator with $i$, by connectedness of occurrences. Induct on the number of contexts and glue by~\eqref{e:glue}, starting with a single distribution. This gives the formula including its convention at zero. It also proves that the construction is independent of the order of leaf removal for the given tree.

For any other joint distribution $\nu$, a point of its support has positive mass in every listed marginal, so it lies in the support of $\nu_*$. Write $H(\nu)=-\sum_x\nu(x)\log\nu(x)$, dropping zero terms. The expectation under $\nu$ of the logarithm of~\eqref{e:factor} depends only on the given marginals, hence equals its expectation under $\nu_*$. Therefore
\begin{equation}
 H(\nu_*)-H(\nu)=
 \sum_{x:\nu(x)>0}\nu(x)\log\frac{\nu(x)}{\nu_*(x)}\ \ge 0 .
\end{equation}
Indeed $-\log u\ge1-u$ for $u>0$, with equality only at $u=1$, as follows by differentiation. Summing gives a lower bound $1-\sum_{\nu(x)>0}\nu_*(x)\ge0$. Equality requires equality of the two distributions on the support of $\nu$, and then everywhere by normalization.
\end{proof}
Substitution gives the entropy identity
\[
                    H(\nu_*)=\sum_i H(\mu_i)-\sum_{ij\in E}H(\mu_{ij}).
\]
The construction is the familiar tree calculation of local probabilistic inference \cite{tree}. The maximization statement answers a question about how to select an extension given a criterion. It supplies no evidence that an actual unknown source maximized that criterion. On two unconnected fair bits it selects independence, although the same marginals can have originated from a pair of identical bits.

\subsection{A sharp correction for a frustrated cycle}
On a cycle of $m\ge3$ binary variables write $x_{m+1}=x_1$. Choose bits $b_i$ with $\sum_i b_i=1$ modulo two. Edge $i$ asks for $x_i+x_{i+1}=b_i$ over $\FP_2$. Every assignment violates an odd number of these demands, since the sum of the left sides vanishes. For a pair distribution write $\epsilon_i$ for the probability of violation. We consider the symmetric pair distributions
\begin{equation}\label{e:noise}
  \mu_i(a,b)=
  \begin{cases}
    (1-\epsilon_i)/2,&a+b=b_i\ \text{in }\FP_2,\\
    \epsilon_i/2,&\text{otherwise}.
  \end{cases}
\end{equation}
The singleton marginals are always uniform. If all $\epsilon_i$ are strictly between zero and one, even the supports of the pairs are unrestricted.

\begin{theorem}[Odd error patterns]\label{t:odd}
The distributions~\eqref{e:noise} have a common extension if and only if the vector $\epsilon$ belongs to the convex hull of the incidence vectors of odd subsets of the $m$ edges. In particular $\sum_i\epsilon_i\ge1$ is necessary and every vector of nonnegative entries with sum one is attainable.
\end{theorem}
\begin{proof}
A joint distribution induces a distribution on the set of violated edges, which has odd size on every assignment. The mean incidence vector is $\epsilon$. Conversely choose an odd subset $F$ with probabilities giving that mean. Change the demands on $F$ by adding one. Their new sum is even, so a choice of $x_1$ determines a solution by propagation and the last edge agrees. Use the two possible initial values equally. The resulting assignments are complements, hence the two outcomes in each required parity class occur equally often conditional on $F$. Averaging gives exactly~\eqref{e:noise}. For total error one use singleton sets with probabilities $\epsilon_i$.
\end{proof}

\begin{corollary}\label{c:uniform}
For a uniform error $\epsilon_i=p$, realizability is equivalent to
\[
             \frac1m\le p\le
               \begin{cases}1,&m\ \text{odd},\\
                       1-1/m,&m\ \text{even}.\end{cases}
\]
\end{corollary}
\begin{proof}
The number of violations is between one and the largest odd integer at most $m$. Divide its expectation by $m$. The uniform distributions on subsets of the smallest and largest possible odd sizes attain both endpoints by symmetry. Mix the distributions to attain the interval.
\end{proof}
For $m=3$ the choice $p=1/4$ gives three strictly positive pair distributions with identical overlap marginals and full support on every context. Every assignment is admissible at the level of possibility. No probability distribution realizes the data. There is no missing local row to find.

\reading{Feasible error rates on a triangle with $\epsilon_1=\epsilon_2=t$ and $\epsilon_3=u$. The lower envelope is $u=|1-2t|$. A uniform error becomes possible at $p=1/3$.}{
\fill[lake!13](0,4)--(2,0)--(4,4)--cycle;
\draw[lake,very thick](0,4)--(2,0)--(4,4)--cycle;
\draw[go](0,0)--(4.55,0) node[right]{$t$};
\draw[go](0,0)--(0,4.6)node[above]{$u$};
\draw[ink,densely dashed](0,0)--(4,4);
\foreach \x/\a in {0/0,2/{1/2},4/1}{\node[note,below] at (\x,-.08){$\a$};}
\node[note,left] at (0,4){$1$};
\fill[rust](1.333,1.333)circle(3pt);
\draw[back](5.6,.9)--(1.45,1.34);
\node[note,anchor=west] at (5.6,.9){$(1/3,1/3)$};
\node[test] at (7,3.2){feasible\\$u\ge |1-2t|$};
}
To see the section in the figure, the four vertices of the odd hull are the three unit vectors and $(1,1,1)$. For $(t,t,u)$ the weights on these four vertices in that order must be
\[
  (1-u)/2,\quad (1-u)/2,\quad (1+u-2t)/2,\quad (2t+u-1)/2 .
\]
Their nonnegativity gives the stated bounds. In particular the single lower bound on the sum does not describe the entire triangle problem for unequal errors.

\subsection{Distance from any common account}
For finite distributions define
\[
 \|\lambda-\mu\|_{\rm TV}=\tfrac12\sum_x|\lambda(x)-\mu(x)|.
\]
This equals the maximum absolute difference on events. Indeed the sum of positive differences equals the negative of the sum of negative differences, and the event on which the difference is positive realizes the maximum. For the uniform error model with $0\le p\le1/m$, put
\begin{equation}
  D(p)=\min_\nu\max_i\|(\pi_i)_*\nu-\mu_i\|_{\rm TV},
\end{equation}
where $\pi_i$ restricts to edge $i$ and $\nu$ ranges over all joint distributions. Then
\begin{equation}\label{e:dist}
                           D(p)=1/m-p .
\end{equation}
In every joint distribution one of the violation events has probability at least $1/m$, giving the lower bound. Take the construction with uniform single violation. The total variation distance between two symmetric pair distributions of the same prescribed parity equals the absolute difference of their error rates, by direct summation. This gives the matching upper bound even though the competitors in the minimum need have no symmetry.

For the four-cycle, let $A_0,A_1,B_0,B_1$ be random signs on a common probability space. Then
\[
 \left|\mathbb E(A_0B_0)+\mathbb E(A_0B_1)+
           \mathbb E(A_1B_0)-\mathbb E(A_1B_1)\right|\le2 .
\]
For each joint assignment exactly one of $B_0+B_1$ and $B_0-B_1$ is zero and the other has absolute value two. Take expectations of $A_0(B_0+B_1)+A_1(B_0-B_1)$. This is the algebraic form of the CHSH bound \cite{bell}. The present argument begins with a joint distribution. A physical application must independently justify which random variables would be jointly defined, how settings are chosen and how the data are obtained.

\subsection{An inequality for every finite failure}
Write $a_x$ for the vector with one entry equal to one in each context, at the row $x|_C$, and zero elsewhere. Assemble the local probabilities into one vector $\mu$. A joint distribution exists exactly when
\[
                        \mu\in K=\operatorname{conv}\{a_x\}.
\]
A useful consequence is a finite linear instrument for criticizing any proposed probabilistic account.

\begin{proposition}[A separating score]\label{p:score}
There is no common distribution if and only if some real local scores $f_C$ satisfy
\begin{equation}\label{e:score}
          \sum_C\sum_u f_C(u)\mu_C(u)>
                    \max_x\sum_C f_C(x|_C).
\end{equation}
When there is a violation, rational scores suffice.
\end{proposition}
\begin{proof}
The left side for a common distribution is an average of the scores on the right. Conversely $K$ is a compact convex set as the continuous image of a finite simplex. If $\mu\notin K$, take a nearest point $z\in K$. The squared distance to $z+t(a_x-z)$ has nonnegative right derivative at zero, hence $\ip{\mu-z,a_x-z}\le0$. The vector $f=\mu-z$ has strictly greater score on $\mu$ than on $z$ and therefore than on every $a_x$. Approximate its coordinates by rationals. The strict gap survives sufficiently small perturbations because the list of $x$ is finite.
\end{proof}
This turns an obstruction into an observable combination of expectations. It also gives a simple robustness statement. If the left side exceeds the right side by $\delta$ and each observed distribution is changed by total variation at most $\eta_C$, the gap stays positive whenever
\[
              \sum_C(\max f_C-\min f_C)\eta_C<\delta.
\]
Subtract the minimum score in each context and bound the positive and negative changes separately. The bound concerns deterministic errors in the marginals. It would take a model of sampling to turn it into a statistical confidence level.

\subsection{Why an unobserved dimension can be powerless}
Let $\Omega$ be any space carrying a probability law and suppose every hidden outcome gives a simultaneous assignment $x(\omega)$, with measurable coordinate maps. Then the image distribution on the finite set of assignments realizes all marginal predictions of this model. Conversely any finite joint law is itself a latent model with $\Omega=\mathcal A(X)$. Thus a violation of~\eqref{e:score} excludes latent spaces of every dimension under the simultaneous assignment requirement. Increasing the size of $\Omega$ cannot affect the proof.

One can instead permit a reading to depend on the context in which it was made. That changes the common-variable assumption. Each context may then use its own independent sample from $\mu_C$. The resulting construction fits every collection of marginals, including ones in gross disagreement on overlaps. Without additional restrictions it predicts no compatibility between them. The next problem is therefore to identify changes of representation which have a positive mathematical cost and a detectable consequence. The first test will be a relation for which an exact higher description is possible, and its required size can be proved.

\section{The gain of a higher description}\label{s:law}
\subsection{The order of a law}
In a fixed set of coordinates the order of a law can be defined without knowing its preferred equations. For a nonempty relation $M\subseteq\prod_{i=1}^n D_i$ let
\[
 \ell(M)=\min\{k:C_k(M)=M\},\qquad
 C_k(M)=\bigcap_{|S|\le k}\pi_S^{-1}\pi_S M .
\]
An unrestricted relation has order zero. The number $\ell(M)$ is exactly the least maximum size of a context in a conjunction of table constraints defining $M$. Indeed the canonical projections furnish such a conjunction if equality holds. Conversely every table on $S$ valid throughout $M$ contains $\pi_S M$, so every point of $C_k(M)$ passes all tests of size at most $k$ that are valid throughout $M$.

Suppose $M$ is a binary linear subspace and write $M^\perp$ for the space of linear functionals vanishing on $M$, identified with vectors by the standard pairing. Write $|u|$ for the number of nonzero coordinates of $u$.
\begin{theorem}[Order from the dual space]\label{t:dual}
For $M\le\FP_2^n$ and $0\le k\le n$,
\begin{equation}\label{e:dual}
 C_k(M)=\big(\operatorname{span}\{u\in M^\perp:|u|\le k\}\big)^\perp .
\end{equation}
Thus $\ell(M)$ is the minimum, over bases of $M^\perp$, of the largest weight of a basis vector, taking the empty maximum to be zero. Translation of $M$ by a fixed vector leaves its order unchanged.
\end{theorem}
\begin{proof}
On a set of coordinates $S$, a point belongs to $\pi_S M$ precisely when it is annihilated by the annihilator of that projected space. To see sufficiency, extend a basis of $\pi_S M$ by a point outside it and assign value one there and zero on the basis. The resulting functional separates the point. Extending functionals by zero outside $S$ identifies this annihilator with the elements of $M^\perp$ supported in $S$. Intersect over all such $S$ to obtain~\eqref{e:dual}. Taking the annihilator twice recovers each finite-dimensional subspace by the same separation argument. Equality with $M$ is therefore equivalent to generation of $M^\perp$ by these short vectors, from which a basis may be selected. Translation commutes with projection and inverse-image reconstruction in the corresponding coordinates.
\end{proof}

\begin{example}
Let $M$ be cut out by $x_1+x_2+x_3=0$ and $x_3+x_4+x_5=0$. Their sum has weight four, yet $\ell(M)=3$. The nonzero dual vectors have weights $3,3,4$. The pair projections impose no restriction. The family of all triple projections recovers $M$. If the third coordinate becomes hidden, the visible law on four bits has order four. Removing a coordinate has increased the order of the law.
\end{example}
This is a useful distinction between the dimension of a relation and the complexity of recognizing membership from small observations. The projected space in the example has dimension three, just as the original one does. The original third coordinate is uniquely recoverable from the other four. Its loss raises the arity of a test even though it removes no independent degree of freedom.

\subsection{A price for preserving the old answers}
Fix $w\ge3$. A representation of $M$ with $r$ auxiliary bits consists of a relation $\widetilde M\subseteq\FP_2^{n+r}$ defined by a conjunction of tables on at most $w$ coordinates each and satisfying
\begin{equation}\label{e:faith}
                 x\in M\quad\Longleftrightarrow\quad
                   \exists z\in\FP_2^r,\ (x,z)\in\widetilde M.
\end{equation}
All $n$ old coordinates remain available with their original meanings. We call the representation affine if all tables are affine spaces, and unique if every $x\in M$ has just one lift. Uniqueness is a property of the witnesses. The new coordinates could carry extra choices even though the old answers are exact.

Let $r_w(M)$ and $r_w^{\mathrm{aff}}(M)$ be the respective minima for unrestricted and affine tables, with value infinity if no representation exists. The number of tables is unrestricted. Replacing any forbidden row on at most $w$ bits by the clause excluding just that row gives an equivalent Boolean formula in conjunctive normal form. Conversely a clause is a table on its variables. Thus the unrestricted problem belongs to the study of encodings with auxiliary variables \cite{cnf,enc}. The distinction between the number of clauses, the width and the number of auxiliary variables is essential. Here we charge only for the last under a fixed bound on the second.

For $n\ge1$ and $b\in\FP_2$ let $E_n^b=\{x:\sum_i x_i=b\}$. It has order $n$. We first calculate the exact cost of its affine representations, allowing equations to have arbitrary overlaps.

\begin{theorem}[The cost of local affine equations]\label{t:width}
For $w\ge3$,
\begin{equation}\label{e:width}
 r_w^{\mathrm{aff}}(E_n^b)=
       \max\left(0,\left\lceil\frac{n-w}{w-2}\right\rceil\right).
\end{equation}
The minimum is attained by a representation in which each visible assignment in the parity class has exactly one lift. For $w=3$ and $n\ge3$ the price is $n-3$ bits.
\end{theorem}

\begin{proof}
An affine table on at most $w$ variables can be replaced by equations on those variables using a basis of its annihilator after translation. A representation of this nonempty relation is consistent. Write its equations as
\[
                a_i x+d_i z=c_i,\qquad |a_i|+|d_i|\le w .
\]
Every combination cancelling the hidden coefficients gives a visible equation valid on $E_n^b$, so its visible coefficient is zero or the all-ones vector $\one$. Some combination must give $\one$. Indeed the functional $(\one,0)$ annihilates the direction space of the full system and is therefore in the span of its rows, by finite-dimensional separation.

Choose a subset $I$ of rows of least size $s$ with $\sum_{i\in I}d_i=0$ and $\sum_{i\in I}a_i=\one$. The $d_i$ on this subset are minimally dependent. If a proper nonempty subcollection summed to zero in hidden coordinates, its visible sum would be either $\one$, contradicting minimality, or zero, in which case removing it would contradict minimality. This argument includes a single equation with no hidden entry. Thus the hidden rows have rank $s-1$ and $s\le r+1$.

At least $s-1$ hidden columns are used, each at least twice since the sum cancels. Every visible column occurs at least once. Counting incidences gives
\begin{equation}\label{e:inc}
                 n+2(s-1)\le ws,\qquad
                 n\le(w-2)s+2\le(w-2)(r+1)+2 .
\end{equation}
This proves the lower bound.

For $n\le w$ use one equation. Otherwise take $r$ equal to the right side of~\eqref{e:width} and arrange $r+1$ equations in a path. Put one distinct hidden bit on each link, occurring at its two endpoints. The first and last equations have room for $w-1$ visible bits each and each other equation for $w-2$. Total capacity is $(w-2)(r+1)+2$. Place each visible bit in exactly one available position. Use right side zero except at the last equation where it is $b$. Adding the equations gives the intended visible law. Starting from the first equation each hidden bit is determined in order and the last equation holds exactly when $x\in E_n^b$. This gives both existence and uniqueness.
\end{proof}

\reading{A global law on six visible bits realized by four ternary equations. Each hidden bit occurs twice. Summing the equations cancels precisely those links.}{
\foreach \x/\i in {0/1,3.2/2,6.4/3,9.6/4}{\node[box](n\i) at (\x,0){$Q_{\i}$};}
\foreach \i/\j in {1/2,2/3,3/4}{\draw[lake,thick](n\i)--node[note,above]{$z_{\i}$}(n\j);}
\foreach \x/\i/\j in {-.55/1/1,.55/2/1,3.2/3/2,6.4/4/3,9.05/5/4,10.15/6/4}{
\node[point](x\i) at (\x,2.0){$x_{\i}$};\draw[ink](x\i)--(n\j);}
\node[note] at (4.8,-.95){$Q_1+Q_2+Q_3+Q_4:\quad x_1+\cdots+x_6=b$};
}

The example has a feature that is easy to miss in philosophical language about additional dimensions. The dimension of the solution space has remained $n-1$. The number of independent coordinates needed to transmit local equations has increased. These are two different prices. By contrast the additional parameters of Theorem~\ref{t:rank} can move an obstruction class. A hidden bit determined by visible readings cannot have that effect on the old equations.

\subsection{Rigidity at full capacity}
The incidence count has a consequence about the architecture of all optimal affine descriptions at the points where there is no spare capacity. We retain the convention that equations come from individual tables without increasing their supports.

\begin{theorem}[A tree forced by equality]\label{t:treewidth}
Suppose $n=(w-2)(r+1)+2$. In any width-$w$ affine representation of $E_n^b$ with $r$ hidden bits there is a subsystem defining the entire lifted relation with the following properties.
\begin{enumerate}
\item There are $r+1$ equations of weight $w$. Each visible bit occurs once and each hidden bit twice.
\item The multigraph on equations, with one edge for each hidden bit between its two occurrences, is a tree.
\item Cutting an edge expresses its bit as the sum of the visible bits on either chosen side plus the sum of the constants on that side. Hence the representation is unique.
\end{enumerate}
\end{theorem}
\begin{proof}
All inequalities in~\eqref{e:inc} must be equalities, including $s\le r+1$ since $w>2$. The counts give the first conclusion and use all $r$ hidden columns. If the multigraph were disconnected, the rows of any one component would form a proper nonempty hidden dependency, contradicting the proof of Theorem~\ref{t:width}. A connected graph with $r+1$ vertices and $r$ edges is a tree. Adding equations on one side of a cut cancels internal hidden bits and leaves exactly the indicated edge. Thus the subsystem gives at most one lift for each visible input. Every input of the parity class has one by the full representation, and no other input satisfies the sum of the subsystem. The subsystem therefore defines the full relation.
\end{proof}
The result requires neither irredundancy of the presented equations nor a tree assumption. A tree is recovered from a minimal proof of the visible law. For $w=3$ every optimal affine description with $n\ge3$ is at full capacity. The intermediate quantities in any such description compute parities of clusters of inputs. Renaming those quantities cannot alter the induced bipartitions of the visible leaves.

\subsection{A bound on departure from a tree}
For arbitrary $n,r$ define the slack $\sigma=(w-2)(r+1)+2-n$. For the least subsystem used above write $h$ for the number of hidden columns used, $v$ for the total visible incidences and $u$ for total hidden incidences. Direct addition gives
\begin{align}
 \sigma={}&(w-2)(r+1-s)+(ws-v-u)+(v-n)\nonumber\\
          &\hspace{6mm}+(u-2h)+2(h-s+1).\label{e:slack}
\end{align}
Each term is nonnegative. In particular $h\ge s-1$ follows from rank. Each visible column has odd multiplicity and each used hidden column even multiplicity. Thus at most $\lfloor\sigma/2\rfloor$ visible columns occur more than once and at most that many hidden columns occur more than twice, even when counted together.

\begin{proposition}[A graph remaining after a bounded omission]\label{p:slack}
In the selected subsystem, discard the hidden columns of multiplicity greater than two. Keep the others of positive multiplicity as graph edges between rows and let $c$ be the number of graph components including isolated vertices. If $a$ columns were discarded then $c\le a+1$. Deleting at most $h-s+1$ more edges leaves a forest with the same components.
\end{proposition}
\begin{proof}
The incidence columns of the remaining graph have rank $s-c$. Indeed the kernel of the transpose consists of assignments constant on each component. Returning $a$ columns raises rank by at most $a$, and the original rank was $s-1$. Hence $c\le a+1$. A spanning forest has $s-c$ edges. The number outside it is $h-a-s+c\le h-s+1$.
\end{proof}
This is a stability statement about a proof selected from a presentation. Arbitrarily many redundant equations can be added to the presentation, so there can be no such bound on its entire incidence structure with the present cost. The distinction between the proof used and the text supplied by a generator matters even in this small linear setting.

\subsection{A nonaffine lower bound by coding}
If tables may be arbitrary, their hidden supports need not cancel in a linear combination. We use the satisfiability coding lemma of Paturi, Pudl\'ak and Zane \cite[Lemma~4]{ppz}, as in the work on parity encodings in \cite{cnf}. We include the isolated-solution argument to make the equality case explicit. We will apply it after fixing the hidden bits, when full projection onto every proper visible subset reduces the width by one.

\begin{lemma}[Isolated solutions]\label{l:isolated}
Let $R\subseteq\{0,1\}^n$ be defined by tables of width at most $k\ge1$. Suppose changing any one coordinate of any member takes it outside $R$. Then $|R|\le 2^{n-n/k}$.
\end{lemma}
\begin{proof}
Fix a permutation of the coordinates. Encode a member $x$ by revealing its entries in this order. Whenever a table whose other entries have all been revealed permits only one value at the current coordinate, omit that bit. Otherwise write the bit. The decoder can perform the same test. On a genuine input the forced values agree. The resulting binary words are prefix-free since the decoder knows when it has reconstructed $n$ positions. If the lengths are $L_x$, then $\sum_{x\in R}2^{-L_x}\le1$, by counting length-$n$ extensions of these words.

For each $x$ and coordinate $i$ choose a table violated by changing that coordinate alone. It contains $i$. In a uniform random order the probability that $i$ is last among the coordinates of this table is at least $1/k$. On this event the bit is forced. By summing probabilities, $\mathbb E L_x\le n-n/k$. Average the prefix inequality over orders. Convexity of $2^{-t}$ gives
\[
              1\ge\sum_{x\in R}\mathbb E\,2^{-L_x}
                        \ge |R|\,2^{-n+n/k}.
\]
This proves the assertion including the empty case.
\end{proof}
\begin{corollary}\label{c:nonlinear}
If $n>w\ge3$, an arbitrary representation of $E_n^b$ requires
\begin{equation}\label{e:nonlinear}
                 r\ge\left\lceil n/(w-1)\right\rceil-1 .
\end{equation}
\end{corollary}
\begin{proof}
A table involving only visible variables is vacuous, since every projection onto at most $w$ of them is full. Fix the hidden bits. Each remaining table now uses at most $w-1$ visible bits. Its conjunction defines a subset of $E_n^b$ with isolated solutions. There are at most $2^r$ choices and their union has size $2^{n-1}$. Apply Lemma~\ref{l:isolated} and compare exponents.
\end{proof}
This bound gives room for nonlinear descriptions which may have fewer coordinates than the path. It does not construct them. We next extract an exact nonlinear result under a restriction on how local observations can be combined.

\subsection{Unrestricted local computations on a tree}
Suppose tables are the vertices of a tree. Each visible bit belongs to exactly one table and each edge carries a single hidden bit read at both ends. There are no other occurrences of hidden bits. Every table has width at most $w$. If $r$ edges are present the visible capacity is at most $w(r+1)-2r$. Thus even arbitrary nonlinear tables on a tree obey the lower bound of Theorem~\ref{t:width}.

\begin{theorem}[What a bit on a cut has to mean]\label{t:cut}
In a tree representation of parity, if an edge has visible inputs on both sides, its bit on all solutions is, up to exchanging zero and one, the parity of the visible inputs on one side. If every edge separates visible inputs, the lift is unique.
\end{theorem}
\begin{proof}
Cut the edge. For a fixed value $j$ of its bit, let $U_j,V_j$ be the two sets of visible strings admitting solutions on the respective sides. The visible relation is the union of the two rectangles $U_j\times V_j$, since choices on the sides share only this bit. Any nonempty rectangle contained in parity must have constant parity on each side. Fix one right string and compare all left strings, then reverse the argument. There are two possible parity classes on the left and both occur. They must therefore be served by different bit values. Every solution determines that bit by its left parity. If this holds at every edge, all hidden bits are determined.
\end{proof}
The proof recovers a meaning for a hidden observation from the obligations it must satisfy across a separation. It is independent of whether the designer introduced the bit as an arithmetic quantity. In a full-capacity tree every component of a cut has visible inputs. Indeed a side with $j$ vertices has $wj-2(j-1)-1=(w-2)j+1$ visible incidences. Thus uniqueness in this regime has an operational explanation valid for arbitrary tables.

The deepest question raised by an auxiliary variable is often what forces it to represent one thing across different uses. A cut offers one answer. The same bit must suffice for every continuation on the other side. In the next section we ask for an analogous guarantee when the division is between two mathematical languages and when their futures, as well as their current observations, may differ.

\section{When a new language answers an old question}\label{s:transfer}
\subsection{A test stronger than conservation of sentences}
There is an ambiguity in the demand that a theory produced by a future intelligence must answer our question. We might insist that all its successful solutions project to valid old solutions. We might also insist that each relevant old possibility retain some representation. Or we might ask that choices made in the old problem still be reproducible after any sequence of interventions, even when their order was unknown at the moment of translation. We now give separate tests for these demands.

Fix the graph of protected challenges in Section~\ref{s:future}. Let $G,R$ be the old system and $H,Q$ a proposed replacement on this graph. At present we have discarded any genuinely new challenges of the replacement. Suppose maps $p_s:H_s\to G_s$ preserve legal steps,
\begin{equation}\label{e:forward}
       Q_e(h,k)\quad\Longrightarrow\quad R_e(p_s h,p_t k).
\end{equation}
This condition is needed for the direct projection of a step. It says nothing about steps that were possible before and have silently disappeared. Use $p^*$ and $p_*$ for inverse and direct image of families of subsets, respectively. Denote the update operators by $\Phi_G,\Phi_H$.

\begin{proposition}[Projection of a solution]\label{p:down}
Under~\eqref{e:forward}, $p_*\Phi_H(Y)\subseteq\Phi_G(p_*Y)$. The image of a stable family is stable, and $p_*W_H\subseteq W_G$ whenever greatest stable families are taken. Every strategy upstairs projects to a strategy downstairs on the protected graph.
\end{proposition}
\begin{proof}
For a given challenge at $p_sh$, project a witness at $h$ and apply~\eqref{e:forward}. This gives the first inclusion. Apply direct image to $Y\subseteq\Phi_H(Y)$ and use greatestness for the second. Composition of the choice at every history with the corresponding $p$ respects all edge constraints.
\end{proof}
In particular an impossibility established for a protected task cannot be overturned by an enlargement with such a projection and a proposed solution starting above the impossible value. This conclusion uses no bound on the size, dimension or comprehensibility of $H$.

For an edge $e:s\to t$ consider the converse requirement on sets of answers,
\begin{equation}\label{e:back}
 R_e(p_s h,g')\quad\Longrightarrow\quad
             \exists k,\ Q_e(h,k)\ \text{and}\ p_t k=g'.
\end{equation}
It asks for a lift from the particular representative $h$, after an arbitrary admissible answer downstairs has been specified. It is stronger than surjectivity of $Q_e\to R_e$.
\begin{theorem}[Exact transfer under an arbitrary downstream test]\label{t:back}
Under~\eqref{e:forward}, the following are equivalent.
\begin{enumerate}
\item The lifting condition~\eqref{e:back} holds at every edge.
\item For each edge and each $B\subseteq G_t$,
\[
   \operatorname{Pre}_{Q_e}(p_t^{-1}B)
                  =p_s^{-1}\operatorname{Pre}_{R_e}(B).
\]
\item Every legal one-step answer downstairs can be reproduced from each of its starting representatives, even if the test on the answer is a singleton.
\end{enumerate}
Under these conditions $\Phi_Hp^*=p^*\Phi_G$ and $W_H=p^*W_G$. If each $p_s$ is onto, $p_*W_H=W_G$ as well.
\end{theorem}
\begin{proof}
Projection gives inclusion from left to right in the predecessor equality. Lift a witness to get the reverse inclusion. Testing singleton $B$ gives exactly~\eqref{e:back}, proving all three statements. Inverse image commutes with intersection over outgoing challenges, yielding the operator identity. The inverse image of $W_G$ is then stable in $H$, giving $p^*W_G\subseteq W_H$. Proposition~\ref{p:down} gives the other inclusion. Take images under surjections for the last assertion.
\end{proof}
The use of a separate test for each edge is important. A source with a permanently unavailable challenge has empty predecessor under the full update for every input. Another edge at that source may have lost answers without affecting the operator. A certificate for a conjunction of tasks can be insensitive to failures within it.

\reading{A square filled after a request. The point $h$ has already been chosen when the lower arrow is supplied. A lift must begin at that particular point. The dashed arrow is the obligation of the new theory.}{
\node[box,text width=2.4cm,minimum height=0.8cm](a) at (0,2.4){$h\in H_s$};\node[test,text width=2.4cm,minimum height=0.8cm](b) at (6.5,2.4){$k\in H_t$};
\node[box,text width=2.4cm,minimum height=0.8cm](c) at (0,0){$p_s h\in G_s$};\node[box,text width=2.4cm,minimum height=0.8cm](d) at (6.5,0){$g'\in G_t$};
\draw[back](a)--node[note,above]{$Q_e$}(b);
\draw[go](a)--node[note,left]{$p_s$}(c);
\draw[go](b)--node[note,right]{$p_t$}(d);
\draw[go](c)--node[note,below]{$R_e$}(d);
}

\subsection{The best representatives}
Exact transfer from every representative may be too expensive. One could retain a subfamily of the new descriptions and require that it be adequate for reproducing every old choice. Define a monotone operator on families $D_s\subseteq H_s$ by
\begin{equation}\label{e:sim}
 \begin{split}
 \Lambda(D)_s=\{h\in H_s:\ &\forall e:s\to t,\ \forall g'\in G_t,\\
   &R_e(p_s h,g')\Rightarrow
      \exists k\in D_t,\ Q_e(h,k),\ p_t k=g'\}.
 \end{split}
\end{equation}
Use $D^\infty$ for the greatest postfixed family. It exists as the union of all postfixed families by monotonicity. Applying $\Lambda$ once to a postfixed family gives another such family, so the greatest one is fixed.

\begin{theorem}[Lifting all old moves]\label{t:sim}
Assume~\eqref{e:forward}. The following conditions are equivalent.
\begin{enumerate}
\item There is a subfamily of $H$ projecting onto $G$ on which the restricted relations satisfy~\eqref{e:back}.
\item $p_*D^\infty=G$.
\item For each old initial value one can choose a representative and subsequently lift every legal old move revealed one at a time, without changing previous lifts.
\end{enumerate}
For finite systems failure in the second condition is certified by a finite collection of trees of challenges consisting of an edge and a specified old successor.
\end{theorem}
\begin{proof}
The first condition gives a postfixed family for $\Lambda$. Under the second, take the greatest one and select a legal lift in it for every revealed move. This gives the third condition. Conversely collect all representatives reached by these lifting rules, including their choices at empty histories. Each representative has a reaching history. Extend that history by any specified legal move. The response is another reached representative. Hence the collected family is postfixed and projects onto $G$. This proves all implications.

For the finite claim iterate from $H$. At removal a witnessing pair $(e,g')$ forces every possible matching successor to have been removed earlier. Recurse on those successors as in Theorem~\ref{t:refute}. If an old value loses every representative, concatenate the list of these proofs, allowing an empty list for an initially empty fibre.
\end{proof}
The distinction from ordinary safety is that here the challenge may name the \emph{particular} old successor it wishes to see. A new system whose choices project to one successful old policy could still fail to translate another one. A mathematical language advertised for general use has a reason to accept the stronger test.

\begin{example}[Surjectivity at two levels]\label{x:surface}
The old graph has one challenge from a singleton to the two terminal values $0,1$. The new source has two representatives $a,b$, both projecting to the old point. The new target is unchanged. Permit only $a\to0$ and $b\to1$. Projection is onto on vertices and on legal edges. Every value in both systems is winning. Yet $D^\infty$ is empty at the source. Each of the two new representatives guesses one of the old moves before it is supplied.
\end{example}

The example can have an arbitrary number $q$ of terminal values, one source representative per value. Suppose a preliminary message is permitted before committing to a representative. Then precisely $q$ messages are necessary and sufficient to reproduce all requested moves. Necessity follows because two moves giving the same message would require the same representative. Sufficiency follows by sending the requested endpoint. A hidden need to know the future can be priced in the units of Section~\ref{s:memory}.

\subsection{Composition and its failure to reflect quality}
Let $K\xto{q}H\xto{p}G$ be two step-preserving projections on the same challenge graph. Conditions~\eqref{e:forward} and~\eqref{e:back} are each closed under composition. For the latter, lift a requested old successor first from $p$ and then from $q$. If each projection has a surjective subfamily of good representatives as in Theorem~\ref{t:sim}, let $D\subseteq H$ and $E\subseteq K$ be those subfamilies. Then
\begin{equation}
                       E\cap q^*D
\end{equation}
projects onto $G$ under $pq$ and is postfixed for the composite lifting test. Indeed the first lift may be chosen inside $D$ and the second inside $E$, giving a point in their indicated intersection.

\begin{proposition}[Cancellation in one direction]\label{p:cancel}
If the composite projection admits a surjective subfamily with the lifting property, then $p$ admits one. In general $q$ need not admit one, even if all the vertex maps of $p$ and $q$ are surjective.
\end{proposition}
\begin{proof}
Project the given subfamily of $K$ by $q$. When a request at one of its members is made, choose a preimage within the given subfamily. Lift the request there and use preservation of steps by $q$. This proves the positive assertion.

For the failure take the old source and target both singletons with one legal edge. The middle system has a single source and two terminal answers, both legal and projected to the old target. Use the two guessing representatives of Example~\ref{x:surface} for the top system. Every top source can answer the only old move. No top source can reproduce both middle answers.
\end{proof}
An audit reading only the earliest questions and the latest answers can certify preservation of the first problem while missing a loss of freedom in an intermediate language. This matters in a long development where a concept introduced as an auxiliary device may later become an object of study in its own right.

\subsection{Unannounced challenges in the new language}
So far the graph was fixed. Now give the lifted system extra edges with relations $Q_f$, possibly targeting states having no earlier name. Retain a designated common graph and call the old edges protected. For simplicity let extra-only states have no protected obligations. For a family $D$ on the whole new graph let $L(D)$ impose~\eqref{e:sim} on common states and no condition elsewhere. Let $N(D)$ require an answer in $D$ to each extra challenge. Define
\[
                        \Theta(D)=L(D)\cap N(D).
\]
Starting from an old request, a response must preserve the old reading. Starting from a new challenge, it need only satisfy the new relation and leave the system able to resume its obligations wherever they apply.

\begin{theorem}[Alternation of old and new tests]\label{t:mix}
There is a family of representatives covering all protected values, supporting arbitrary interleavings of old prescribed moves and new challenges, if and only if the greatest postfixed family of $\Theta$ covers those values. Under step preservation, its restriction to the common states lies in $D^\infty$. The individual greatest postfixed families of $L$ and $N$ may each cover all old values even when the joint one is empty at a protected state.
\end{theorem}
\begin{proof}
Every family supporting the interleavings must allow either kind of next move. The reached points form a postfixed family as in Theorem~\ref{t:sim}. Conversely choose witnesses in the greatest postfixed family for each available request. Restricting a postfixed family to common states leaves the $L$ condition intact since protected edges have common targets. For the last assertion take a single old state with a legal loop and a single old value. The two representatives are $a,b$. The protected loop permits only $a\to a$ and the extra loop only $b\to b$. The two separate greatest families are $\{a\}$ and $\{b\}$. No point passes both first tests.
\end{proof}
Even the intersection of the separate answers may overstate what can survive. Add a third representative $c$ from which the protected loop goes to $a$ and the extra loop to $b$. The separate answers now share $c$. From $c$, either first answer can be defeated by switching the kind of challenge. The common answer disappears at the second step.

\reading{Two individually sustainable modes of questioning can defeat one another under alternation. Solid arrows represent protected moves. Dashed arrows represent new requests. The initial representative $c$ survives either homogeneous test.}{
\node[box,text width=1.6cm,minimum height=0.75cm](c) at (4,2.1){$c$};
\node[test,text width=1.6cm,minimum height=0.75cm](a) at (1,0){$a$};\node[warn,text width=1.6cm,minimum height=0.75cm](b) at (7,0){$b$};
\draw[go](c)--node[note,above left]{old}(a);
\draw[back](c)--node[note,above right]{new}(b);
\draw[go](a) to[loop left,min distance=11mm]node[note,left]{old}(a);
\draw[back](b) to[loop right,min distance=11mm]node[note,right]{new}(b);
}

\subsection{The meaning of a certificate from a foreign logic}
A proof written in an unfamiliar formalism gives a particularly sharp test of the preceding philosophy. Let $T,U$ have sentence sets $S_T,S_U$ and consequence relations on finite lists of premises. A translation $i:S_T\to S_U$ preserves derivability if
\[
               \Gamma\vdash_T\varphi
            \quad\Longrightarrow\quad i\Gamma\vdash_U i\varphi .
\]
Reflection is the converse implication. Preservation transports an old theorem \emph{into} the new system. To infer an old derivability claim from a new proof one needs reflection on that claim, a direct proof transformation, or another argument. The direction is easily obscured by using the symmetric word translation. For a model interpretation one can state a parallel test.

\begin{proposition}[Transfer through enough models]\label{p:models}
Let $p:\Mod(U)\to\Mod(T)$ satisfy
\[
                    B\models_U i\varphi
                    \quad\Longleftrightarrow\quad
                    pB\models_T\varphi
\]
for the protected sentences, including all premises. Then old semantic consequence implies new semantic consequence on their translations. If every old model agrees on all protected sentences with some $pB$, the converse holds. It is enough for the converse that a countermodel to each failed protected sequent can be matched on the premises and conclusion of that sequent.
\end{proposition}
\begin{proof}
Take a new model of the translated premises. Its image is an old model of the premises and hence of the conclusion, so the new model satisfies the translated conclusion. Conversely an old countermodel has a matching new representative on the sentences in question. It gives a new countermodel by the satisfaction condition.
\end{proof}
These are elementary forms of the satisfaction comparison used in the theory of institutions \cite{inst}. A statement about syntactic proofs can be deduced from such an argument only with the requisite soundness and completeness or a separate bridge. In particular an external proof checker accepting a term of a new type is not, by that act, checking a human reader's interpretation of the type.

\subsection{When return of proofs has a price}
For an effectively presented formal calculus with a decidable proof predicate, proofs can be enumerated and checked. Suppose $i$ is computable on sentences and reflection holds for theorems. Given a genuine $U$-proof of $i\varphi$ and the old formula $\varphi$, enumerate $T$-proofs until a proof of $\varphi$ occurs. Reflection proves termination on these inputs. This observation is deliberately inefficient. It establishes existence of a translation procedure without a useful complexity estimate.

There is a uniform bound of a very weak sort if both the old statement and the supplied proof are counted. Fix finite coding alphabets. At length at most $n$ enumerate all pairs $(\varphi,d)$ of combined length at most $n$ for which $d$ is accepted as a $U$-proof of $i\varphi$. There are finitely many. Search for a $T$-proof for each, then take the maximum of the lengths found, or zero for an empty list. The resulting function of $n$ is computable under the stated hypotheses. Counting the supplied proof is crucial to this enumeration. There need be no way of deciding which of the finitely many short statements have any proof at all.

This gives a sense in which a future proof could be translatable in principle and inaccessible to the present practice of verification. The distinction does not compromise the direction of a logical implication. It concerns whether an observer situated at one end of a translation can ever receive the evidence promised at the other end. We now replace unrestricted enumeration by an explicit resource for designing a comparison before its outcome is known.

\section{Designing a test that did not exist}\label{s:experiment}
\subsection{A prediction to protect}
A proposal for a new instrument can have two quite different virtues. It may separate states that no present instrument distinguishes. It may give a shorter procedure for making a distinction that can already be made. Identifying these virtues would obscure an important kind of conceptual economy.

Fix a nonempty finite population $G$, a question $f:G\to A$ and a finite catalogue $\mathcal Q$ of maps $q:G\to O_q$. Each map has positive integer cost $c(q)$. During one interrogation the hidden point $g$ stays fixed. The outcome of a test can be used to choose the next test. Every leaf must output $f(g)$ on all inputs that reach it. For a nonempty remaining set $R\subseteq G$, let $d_f(R)$ be the least worst-case cost of such a tree on $R$, or infinity when none exists. We do not allow an experiment here to alter $g$. When an experiment can do so, the update on possible states needs the transition relation of Section~\ref{s:memory}.

\begin{theorem}[The cost of an answer]\label{t:bellman}
Write $R_{q,u}=R\cap q^{-1}(u)$ and $\mathcal Q(R)=\{q:|q(R)|>1\}$. If $|f(R)|=1$ the cost is zero. Otherwise
\begin{equation}\label{e:bellman}
 d_f(R)=\min_{q\in\mathcal Q(R)}
       \left(c(q)+\max_{u\in q(R)}d_f(R_{q,u})\right)
\end{equation}
with empty minimum infinity. This is a well-founded recursion.
\end{theorem}
\begin{proof}
A leaf is legal exactly for constant $f$ on the remaining set. A test constant there can be suppressed by taking its only reached branch, since the available catalogue is fixed. Thus a successful tree on a nonconstant set can be taken to start with a splitting test. After it, each reached child has a strictly smaller remaining set. Induct on $|R|$. Every successful tree pays the root cost and the cost of its most expensive reached subtree. Conversely whenever the right side is finite, take a minimizing test and attach achieving trees for each reached child. If every splitting test has an impossible child no finite tree succeeds.
\end{proof}

\begin{proposition}[What even unlimited questioning cannot reveal]\label{p:rr}
The value $d_f(G)$ is finite exactly when the joint map $q_{\rm all}:G\to\prod_{q\in\mathcal Q}O_q$ has $f$ constant on each fibre. Equivalently $f$ factors through the image of this map.
\end{proposition}
\begin{proof}
Two points with identical outcomes at every test have identical transcripts in any deterministic adaptive tree, by induction along the common branch. Conversely ask every test once and return the common value of $f$ in the remaining fibre. The common values give the factor map.
\end{proof}
For $G=\{0,1\}^n$ take $f$ to be parity and the available tests to be the single bits at cost one. Every successful branch must examine all $n$ coordinates, since otherwise a flip at one unexamined bit gives the same branch and a different answer. Adding a unit-cost parity instrument reduces the cost to one without separating any new pair for the joint map. The gain is in the cost of a procedure. By contrast, if the last bit was originally unobservable, the same instrument changes impossibility to possibility. The two improvements have different witnesses.

\subsection{A new observation with a prescribed output alphabet}
Suppose there are several sites $j\in J$ with the same hidden population. Site $j$ already sees $o_j(g)$ and has to recover $f_j(g)$. A designer can introduce one public reading $q(g)$ used at all sites. Separate decoders are permitted. Put a graph $D$ on $G$ with an edge $\{g,h\}$ whenever for some $j$
\begin{equation}\label{e:conflict}
                    o_j(g)=o_j(h),\qquad f_j(g)\ne f_j(h).
\end{equation}
The graph records only pairs of alternatives that a single site is required to tell apart.

\begin{theorem}[A shared new observation]\label{t:public}
The minimum size of the image of $q$ permitting all recoveries is $\chi(D)$. Suppose in addition a relation $E$ specifies pairs on which the new instrument must agree. Form the equivalence relation generated by $E$. If a class contains an edge of $D$, recovery is impossible. Otherwise the exact cost is the chromatic number of the quotient graph with an edge between classes containing adjacent points.
\end{theorem}
\begin{proof}
A common colour for adjacent vertices would give identical inputs to the decoder witnessing~\eqref{e:conflict} and different required outputs. Conversely given a colouring, each pair $(o_j(g),q(g))$ attained at site $j$ determines $f_j(g)$ uniquely. Use that value as decoder on the attained pairs. Equality along $E$ forces constant colour along every chain generating its equivalence closure. A colouring constant on these classes is exactly a colouring of the indicated quotient when there are no internal edges.
\end{proof}
The cost of one instrument per site can be much smaller. For $G=\{0,1\}^n$, site $i$ knows nothing and asks for bit $i$. Each site separately needs two readings. A common instrument needs $2^n$ readings since any two different points conflict somewhere. If site $i$ instead knows all the bits except its own, the common parity bit suffices. This example locates a source of conceptual economy. A quantity that on its own reveals very little can complete a different missing comparison at every site.

\reading{One public bit answers three different questions. Each site knows two input bits and combines them with the same broadcast to reconstruct the third.}{
\node[box,text width=2.4cm,minimum height=0.8cm](x) at (0,2){$(x,y,z)$};
\node[test,text width=2.4cm,minimum height=0.8cm](m) at (3.6,2){$p=x+y+z$};
\draw[go](x)--(m);
\foreach \y/\a/\b in {3.8/{y,z}/x,2/{x,z}/y,.2/{x,y}/z}{
\node[box,text width=2.4cm,minimum height=0.8cm](s\b) at (7.8,\y){$\a,\ p\ \mapsto\ \b$};
\draw[go](m)--(s\b);}
}

\subsection{Linear observations and the price of a common language}
Let $G=\FP_2^n$, and suppose each $o_j$ and $f_j$ is linear. Restrict the public instrument to linear maps $q:G\to\FP_2^r$. The decoders remain arbitrary. Define the forbidden differences
\begin{equation}
                  B=\bigcup_{j\in J}(\ker o_j\setminus\ker f_j).
\end{equation}
Then $D$ joins $g,h$ if and only if $g-h\in B$. A single subspace can serve as the kernel of a public observation precisely when it misses these differences.

\begin{proposition}\label{p:linearpublic}
The minimum number of linear output bits equals
\[
           n-\max\{\dim U: U\le G,\ U\cap B=\blank\}.
\]
At this minimum linear decoders suffice. If equality of readings is imposed on every translate of a subspace $L$, restrict the maximum to $U\supseteq L$. Feasibility is then equivalent to $L\cap B=\blank$.
\end{proposition}
\begin{proof}
Two points have equal public output exactly when their difference lies in $\ker q$. Thus $q$ works exactly when $\ker q$ misses $B$. Rank gives the lower bound, and quotient by a maximizing $U$ followed by an identification with a coordinate space attains it. For each $j$ the rule $(o_jg,qg)\mapsto f_jg$ is well defined on a subspace and respects addition and scalar multiplication there. Extend it by a basis. The additional condition means precisely $L\subseteq\ker q$, for which $U=L$ already witnesses feasibility when allowed.
\end{proof}

For example take five bits in a cycle. Receiver $i$ knows its two neighbours and requests its own bit. Transmit $x_1+x_2$, $x_3+x_4$ and $x_5$. This uses three bits. Two bits cannot suffice even for an arbitrary encoding. Indeed in one colour class the word is determined by coordinates $1,3,5$, since they fix $2,4$. If a class had all eight triples, we would have $x_2=a(x_1,x_3)$ and $x_4=b(x_3,x_5)$. For fixed $x_3,x_5$, varying $x_1$ must change $x_2$ because $x_1$ is recovered from $x_2,x_5$. Similarly varying $x_5$ with $x_1,x_3$ fixed must change $x_4$. Consequently for each fixed $x_3$ the pair $(x_2,x_4)$ runs through all four pairs. This forbids recovery of $x_3$ from $(x_2,x_4)$. Every colour class thus has size less than eight. Four classes cannot cover all 32 words.

\subsection{An observation that changes which futures can be lifted}
A static colouring test will miss the following constraint. At a vertex $(s,h)$ of the proposed representation, several old moves may require different choices of representative at a later vertex. The requesting agent knows the move. The agent selecting the new reply may learn it only through a message. We can allow the message encoder to see the entire current pair $(s,h)$ and the old move, with that pair also visible to the decoder.

For each $h\in H_s$ write $M(h)$ for the legal old requests $(e,g')$ from $p_sh$. The decoder sees $e$ for free. For $D\subseteq H$ in the componentwise sense, the permitted replies are
\[
 K_{h,e,g'}(D)=\{k\in D_t:Q_e(h,k),\ p_t k=g'\}.
\]
For different values of $g'$ these sets are disjoint. If exact reproduction is required, the one-shot cost at a viable pair $(h,e)$ is thus just the number of old answers at that edge. The greatest-family calculation is still needed to test that none of the sets is empty. This apparent triviality is informative. To obtain a nontrivial coding problem one must allow several answers to count as the same achievement.

Replace the equality test $p_t k=g'$ by membership in a specified relation $B_e(g',p_t k)$, for example equality after a protected coarser observation. The future old position in this variant is explicitly reset to the projection $p_t k$. Continuing instead from the originally requested $g'$ would require a state consisting of both old and new positions. Call the revised reply sets $K^B_{h,e,g'}(D)$. Let $\kappa(h,e,D)$ be the smallest cardinality of a set of replies meeting each such set for the legal $g'$. Put $\kappa=0$ for no requests and infinity for an empty required set. For $m\ge1$ define
\begin{equation}\label{e:band}
              \Lambda_m(D)_s=\{h:\forall e:s\to t,\
                                       \kappa(h,e,D)\le m\}.
\end{equation}
All sets in this experiment are finite.

\begin{theorem}[Communication under revision]\label{t:band}
The greatest fixed point $D_m$ of $\Lambda_m$ consists exactly of the starting representatives permitting a protocol with at most $m$ messages per request, indefinitely. The encoder and decoder can be chosen as functions of the current position, the disclosed edge and their respective inputs. The $D_m$ increase with $m$. For any fixed starting representative the lowest feasible message bound can be found by testing $1\le m\le\max(1,\max_t |H_t|)$.
\end{theorem}
\begin{proof}
Increasing $D$ only adds possible replies, hence cannot increase $\kappa$. This proves monotonicity. At the greatest fixed point choose, for each pair $h,e$, a list of at most $m$ replies meeting all demands. Given a demand the encoder sends an index witnessing the meeting, and the decoder returns that list entry. All new positions belong to $D_m$. Conversely collect the positions reached under a winning protocol, even one using histories. For each reached position fix a reaching history. The at most $m$ replies obtained at that history for a given edge meet all legal requests and lead into the reached family. It is postfixed and thus lies in $D_m$. Monotonicity in $m$ is immediate, and there are no more possible distinct replies than positions at the target.
\end{proof}
Here the protocol is cooperative, with a common history and no private information from earlier messages required for future legality. With a persistent hidden old position the belief construction becomes relevant again. The cost of a previously successful concept is not a constant independent of what its user can remember.

\subsection{A small distinction with an infinite consequence}
Use one old state with three values $0,1,2$ and a complete loop relation. Give the new system the same values and projection. From $0$ permit only the reply $0$, and from $1$ or $2$ permit all replies. Let a request for $0$ accept replies $0,1$, a request for $1$ accept $0,2$, and a request for $2$ accept $1,2$. From $0$ the last demand is impossible. From $1,2$ all replies initially appear available. After removal of $0$ the three reply lists at either surviving point become $\{1\},\{2\},\{1,2\}$. The two messages naming $1$ and $2$ work forever. One never suffices.

Change just the last acceptance set to $\{0\}$. From $0$ all demands now accept $0$, so one message works everywhere. Greater rigidity in one demand has been accompanied by a change of its content. A genuine tightening to a subset of the original allowed set could only shrink $D_m$, by monotonicity in the relations. The example illustrates why changes to a research problem must be compared by inclusion of actual acceptable answers.

A more severe failure occurs when all current requests have a common economical answer that destroys the future. Let requests be $0,1,2$ as before, and give all three acceptance sets a common value $0$, with remaining choices $\{1\},\{2\},\{1,2\}$ respectively. Make $0$ a position with no successor, retaining all choices from $1,2$. On the first update one message appears sufficient from $1,2$. At the second, only two messages can keep the process alive. The optimal one-shot explanation is precisely the one that cannot be used indefinitely.

\subsection{The design obligation}
An investigator proposing a new instrument can now return more than a good score on the observations already made. It can give an old pair that could not previously be separated, a decoder for the intended family of questions, a lower bound on the alphabet cost and a stable family witnessing that the decoder works after further requests. These are distinct claims. For some investigations a cheaper expression of an already definable distinction will be more valuable than separation of a new pair.

The analysis still presupposes a set of requirements against which the instrument is tested. The difficult case is the one in which a future language can make a requirement intelligible that nobody currently knows how to state. We next develop a way to constrain that future language without enumerating its expressions.

\section{What survives an invention}\label{s:creation}
\subsection{A question with an unknown vocabulary}
Consider a difficulty which has resisted every method available to a community. One possible explanation is that the mathematical operation required to solve it has yet to be invented. There is a difficulty in stating even this hope. To specify the missing operation in detail would already accomplish part of the invention. To specify nothing would leave us unable to recognize a solution. We propose to specify its obligations to earlier inquiries, leaving its internal form undetermined.

Let $O$ be a space of protected reports. For each index $i$ a possible enlargement has an answer space $H_i$ and an interpretation $p_i:H_i\to O$. We know the sets $P_i=p_i(H_i)$ to varying degrees of accuracy. Their members can be outcomes, proofs interpreted as conclusions, or strategies interpreted as old behaviour. There are two different requests for a report $a$:
\begin{equation}\label{e:twohopes}
       a\in\bigcup_i P_i,\qquad a\in\bigcap_i P_i .
\end{equation}
The first expresses the possibility of an invention within the class. The second expresses robustness to the choice of enlargement. Neither requires agreement between the witnesses in different enlargements. The need for agreement becomes visible only when there are maps connecting them.

Suppose each arrow $i\to j$ in a diagram carries a map $u:H_i\to H_j$ with $p_j u=p_i$, respecting identities and composition. A coherent representation of $a$ is a family $h_i$ over $a$ with $u(h_i)=h_j$ on every arrow. Even if all $P_i$ are identical this requirement can fail. Take a single object with a two-element fibre, a constant report and an automorphism interchanging the two representatives. Coherence would require a fixed point. The example draws a distinction between the objectivity of an assertion and the existence of an objective choice of its witness.

\subsection{What a transformation is allowed to remember}
We first treat a finite diagram of reversible changes. Think of a group $K$ acting on a set $X$ of problems and a set $Y$ of answers, with an equivariant surjection $p:Y\to X$. An answer rule $s$ chooses a representative for each problem. An invariant formulation of the rule requires
\[
                  p s=\id_X,\qquad s(kx)=k s(x).
\]
An arbitrary table of correct answers can fail this second requirement. For each $x$, let $K_x=\{k:kx=x\}$. A point of $p^{-1}(x)$ has stabilizer contained in $K_x$.

\begin{theorem}[The cost of a choice without a preferred name]\label{t:symmetry}
An equivariant section exists exactly when, for one $x$ in every orbit, $K_x$ fixes some member of $p^{-1}(x)$. If a nonempty set of at most $m$ answers is allowed instead, the least possible uniform bound is
\begin{equation}\label{e:orbitcost}
          \max_{[x]\in X/K}\ \min_{y\in p^{-1}(x)} |K_x y|.
\end{equation}
Here $K,X,Y$ are finite and $X$ is nonempty. Equivariance of a set of answers uses direct image of the set.
\end{theorem}
\begin{proof}
At a representative $x$ the selected answer must be unchanged by every transformation fixing the problem. Conversely choose a fixed $y$ over $x$ and assign $ky$ over $kx$. If $kx=k'x$, then $(k')^{-1}k$ fixes $x$ and hence $y$, so the assignment is well defined. Repeat over orbits. For a set of answers, the selected subset at $x$ must be a union of stabilizer orbits, and each such choice extends by the same transport. A smallest nonempty choice consists of a shortest orbit. Taking the maximum over problem orbits gives the bound.
\end{proof}

Consider the problem of pointing to one vertex of an unmarked regular polygon with $n$ vertices. Under all rotations there is one orbit on the answers. The smallest invariant list has length $n$. Marking one vertex reduces the bound to one. A deterministic search that secretly uses an ordering of coordinates has done the equivalent of marking a vertex. If a canonical choice was part of the claim, displaying the selected vertex and checking that it is indeed a vertex leaves the principal question untouched.

\reading{A family of correct answers may be invariant even when none of its members is fixed. A distinguished origin removes the rotational ambiguity.}{
\foreach \a in {0,1,2,3,4,5}{
 \draw[ink] ({60*\a}:1.4)--({60*(\a+1)}:1.4);
 \fill[lake]({60*\a}:1.4)circle(3pt);
 \draw[ink] ($(6.4,0)+({60*\a}:1.4)$)--($(6.4,0)+({60*(\a+1)}:1.4)$);
 \fill[ink!40]($(6.4,0)+({60*\a}:1.4)$)circle(2.4pt);}
\draw[go](.66,0) arc (0:275:.66);
\draw[go](1.95,0)--node[note,above]{mark}(4.5,0);
\fill[rust](7.8,0)circle(4pt);
\node[note] at (0,-1.9){one orbit of six};
\node[note] at (6.4,-1.9){a fixed choice};
}

\subsection{Additional internal structure and canonical choice}
Give the designer freedom to introduce a new $K$-set $Z$, with an equivariant decoder $d:Z\to Y$. A proposed method constructs an equivariant section of $pd:Z\to X$. Its composite with $d$ is an equivariant section of $p$. Thus a fixed-point obstruction survives every such change. The same argument for lists says that equivariant decoding cannot lower the bound~\eqref{e:orbitcost} by first choosing a shorter list upstairs. The image of a nonempty list is nonempty and no larger.

There is, however, a precise sense in which one may add just enough information to make the choice possible. At one representative $x$ allow an extra marker with a transitive set $M$ of possible values under $K_x$. Require an equivariant decoder $M\to p^{-1}(x)$. Its image is a single orbit, so $|M|$ is at least the shortest orbit size. Taking that orbit as $M$ attains the bound. If using the answer itself as a marker is considered too costly, a stronger restriction on the source of markers must enter the problem. This is the same difficulty encountered when an experiment is allowed to ask directly for the target.

\begin{proposition}[What remains after a partial choice]\label{p:marker}
For a specified transitive marker set $M$ and a chosen $z\in M$, an equivariant decoder exists if and only if the stabilizer $(K_x)_z$ fixes an answer over $x$. For two markers supplied together, the stabilizer at the pair is the intersection of their individual stabilizers.
\end{proposition}
\begin{proof}
A decoder sends $z$ to a point fixed by its stabilizer. Given such a point $y$, send $kz$ to $ky$. The independence-of-representative proof is that of Theorem~\ref{t:symmetry}. An element fixes an ordered pair precisely when it fixes both entries.
\end{proof}
In particular one can study the value of an experiment before knowing the result. Its possible outcomes have stabilizers. The question is whether every stabilizer that could remain fixes a usable answer. An experiment may be informative on average and still fail this test at one exceptional outcome.

\subsection{Changing the witness while protecting the assertion}
Take a finite group $K$ and the orbit of a solution $y$. The assertion that a solution exists is invariant under the group. A proof by listing the entire orbit can also be invariant as a set. Yet the assertion that there is a solution definable without a choice of origin may be false. These distinctions constrain the meaning of mathematical existence in an autonomous investigation. An actor who can name one answer is using more information than an actor who can establish that some answer exists, whenever that name breaks a symmetry absent from the data.

The difference persists in a diagram with noninvertible maps. Consider a span $X\leftarrow Z\to Y$ of answer spaces with fixed public reports. A compatible pair of answers must lie in the image $R\subseteq X\times Y$ of $Z$. Surjectivity on each leg gives all rows and columns of $R$ some support. It says nothing about whether a particular combination is supported. When the test is repeated across a diagram, compatibility is the join problem of Section~\ref{s:exact}. The formal object chosen to represent an answer decides which of these compatibility demands is even expressible.

\subsection{The right to call an observation new}
One can impose a stronger criterion than novelty of notation. Let $X$ be an unknown mathematical object with a family of admissible probes. In a locally small category $\mathcal A$ let $\mathcal D$ be a small full subcategory of probes. Associate to $X$ the presheaf
\begin{equation}
                 N X(D)=\Hom_{\mathcal A}(D,X),\qquad D\in\mathcal D .
\end{equation}
A map $a:E\to D$ acts by precomposition. A report changing $X$ into $Y$ at the level of all probes is a natural transformation $NX\to NY$. Every actual arrow $X\to Y$ has such an action by postcomposition. Must every consistent change of reports be a change of the object? This asks for fullness. Do two different arrows always have different actions? This asks for faithfulness.

The elementary density criterion below is a form of the classical language of representability \cite{cat}. A diagram for $X$ has objects $(D,u)$ with $u:D\to X$ and arrows $a:(E,v)\to(D,u)$ when $u a=v$. Its underlying diagram in $\mathcal A$ forgets $u$ and keeps $D$. The maps $u$ form a cocone to $X$. To say this cocone is a colimit means that every family of arrows $b_{D,u}:D\to Y$ with $b_{E,v}=b_{D,u}a$ factors uniquely as $b_{D,u}=fu$.

\begin{theorem}[Recovering maps from probes]\label{t:density}
The functor $N$ is fully faithful if and only if for every $X$ the indicated cocone exhibits $X$ as a colimit of its probes.
\end{theorem}
\begin{proof}
A natural transformation $\eta:NX\to NY$ gives a cocone by $b_{D,u}=\eta_D(u)$. Its naturality asserts exactly $\eta_E(ua)=\eta_D(u)a$. Conversely this equation for a cocone defines a natural transformation, and the two assignments are inverse. Under the correspondence postcomposition by $f$ gives the cocone with components $fu$. Bijectivity on each hom-set is thus precisely the universal property in the statement.
\end{proof}

In sets one singleton probe suffices. In groups a free group on one generator sees all elements but the available substitutions on that probe impose only compatibility with integer powers. For example on a group $G$ the inversion map respects integer powers and thus defines a transformation on this single probe. If $G$ is noncommutative, inversion cannot be a homomorphism, since $(ab)^{-1}=b^{-1}a^{-1}$. This failure of fullness occurs despite complete access to the underlying set. An observer may know every mathematical point and have a wrong account of the transformations between the objects.

\begin{proposition}[A second probe recovers the group law]\label{p:group}
For the category of groups, the full subcategory on free groups of ranks one and two yields a fully faithful $N$.
\end{proposition}
\begin{proof}
The component at rank one gives a function $f:G\to H$. The two substitutions selecting the two generators of the rank-two group force the component there to send $(a,b)$ to $(f(a),f(b))$. The substitution sending the single generator to the product of the two generators then forces $f(ab)=f(a)f(b)$. A multiplicative map of groups preserves the identity by cancellation and inverses by multiplication, so it is a homomorphism. The two components are already its postcomposition maps. The first determines it uniquely.
\end{proof}

\reading{Three substitutions from the one-generator probe. Agreement with the first two identifies the output pair. Agreement with the third makes that pair respect multiplication.}{
\node[box,text width=3.0cm,minimum height=0.8cm](a) at (0,2.1){$F_1=\langle x\rangle$};
\node[test,text width=3.0cm,minimum height=0.8cm](b) at (5.6,2.1){$F_2=\langle a,b\rangle$};
\draw[go](a)to[bend left=32]node[note,above]{$x\mapsto a$}(b);
\draw[go](a)--node[note,above]{$x\mapsto b$}(b);
\draw[go](a)to[bend right=32]node[note,below]{$x\mapsto ab$}(b);
\node[box,text width=3.0cm,minimum height=0.8cm](c) at (5.6,-.5){$G$};\draw[go](b)--node[note,right]{evaluate}(c);
}

\subsection{An invariant of what remains to be invented}
Fix two objects $X,Y$ and a proposed action on the probes $D\in\mathcal D$. Suppose the category of probes is enlarged to $\mathcal E$ with $\mathcal D\subseteq\mathcal E$. The transformations in the image of
\begin{equation}\label{e:restrictnat}
 \operatorname{Nat}(N_{\mathcal E}X,N_{\mathcal E}Y)
              \longrightarrow \operatorname{Nat}(N_{\mathcal D}X,N_{\mathcal D}Y)
\end{equation}
are exactly those admitting an extension to the new probes. All actual arrows belong to the image. Thus the failure of an old transformation to extend is a certificate that it never came from an actual arrow. A single failed naturality square gives such a certificate only when the other components in that square are forced or all their possible values have been excluded.

For a sequence of enlargements indexed by the natural numbers, the images in the original transformation set descend. If the original transformation set has size $m$, there are at most $m$ strict drops. The first strict drop can occur arbitrarily late by delaying the introduction of a necessary probe. If each level has only finitely many transformations extending a given one and at every level some extension exists, Theorem~\ref{t:compact} supplies coherent extensions. They define one transformation on the union of the full subcategories, since any arrow in the union occurs at a level containing both its endpoints. Without the finiteness condition, separate existence at all levels needs another argument.

We have arrived at a possible specification of an instrument whose internal realization is unknown. It must reject a specified spurious transformation while allowing the action of every genuine arrow. In the group example a single multiplication probe does this for inversion. We now ask how many inputs must be available simultaneously if a whole class of spurious transformations is to be removed.

\section{A boundary that can be crossed again}\label{s:limit}
\subsection{An exact threshold for algebraic languages}
Let $\Sigma$ be a set of finitary operation symbols, possibly with equations imposed. In a variety of $\Sigma$-algebras write $F_n$ for the free algebra on $n$ named elements. Use nonempty algebras and positive ranks, and fix $k\ge1$. The probes of rank at most $k$ see tuples of length at most $k$. A map of reports consists of functions on those tuples compatible with every substitution in the full probe category. For an algebra $A$ denote the subalgebra generated by a tuple $\bm a$ by $\langle\bm a\rangle$.

\begin{theorem}[What finite probes enforce]\label{t:probe}
Maps of reports from $A$ to $B$ on the free probes $F_1,\ldots,F_k$ are in bijection with functions $f:A\to B$ whose restriction to every subalgebra generated by at most $k$ elements is a homomorphism to $B$. In particular if every basic operation has arity at most $k$, each map of reports comes from a unique homomorphism.
\end{theorem}
\begin{proof}
Compatibility with the substitutions selecting one generator forces the map on each $j$-tuple to act coordinatewise by the function at rank one. Every term $t$ in $j$ variables defines a substitution $F_1\to F_j$. Naturality gives
\begin{equation}\label{e:termtest}
                f(t^A(\bm a))=t^B(f\bm a),\qquad j\le k.
\end{equation}
Conversely an arbitrary substitution is a tuple of terms and hence its compatibility follows component by component. For a subalgebra generated by $\bm a$, each of its elements is a term in $\bm a$. Apply~\eqref{e:termtest} to any basic operation on a list of such terms and then to each term. This gives the homomorphism property on that subalgebra. Conversely such a homomorphism respects term evaluation by induction. A subalgebra generated by no elements, when present, is contained in every one-generated subalgebra. Finally an operation of arity at most $k$ can be checked on the subalgebra generated by its arguments. Constants are covered by constant terms in one variable.
\end{proof}
The result gives an upper bound. Equations can reduce the necessary arity by expressing a basic operation through lower-arity terms, and the objects under comparison can impose further accidental identities. To see a sharp lower bound we need operations whose restrictions agree throughout every smaller generated subalgebra.

\begin{theorem}[Every finite boundary can be strict]\label{t:strictprobe}
For every $k\ge1$ there are two finite algebras on the same $k+1$ elements, in a signature with one $(k+1)$-ary operation, with identical substitutions on every probe of rank at most $k$. The identity on their underlying sets fails the substitution test at rank $k+1$.
\end{theorem}
\begin{proof}
Use the variety of all algebras with the indicated operation, with no equations. In $A$ return the first argument. In $B$ return the first argument if any two entries coincide, and the second if they are all distinct. Each operation returns one of its arguments. Hence a set of at most $k$ elements is closed under the operations and they agree there. Theorem~\ref{t:probe} applies to the identity in both directions. A tuple containing every element once now gives different first and second entries, violating~\eqref{e:termtest}.
\end{proof}
For $k=2$ the two ternary laws on three symbols agree on every two-generated subalgebra including every composite expression in two variables. Trying longer expressions on the same variables can never reveal the discrepancy. A third independently chosen argument can reveal it in one operation.

\subsection{Beyond any fixed finite number of independent inputs}
In a signature with operations $m_j$ of all positive finite arities, unbounded arity by itself presents no obstacle to recognition by the union of all finite ranks. A particular failure of a homomorphism is witnessed by a particular operation evaluated at some tuple. That tuple has finite length. Hence every function commuting with all the finite probes is a homomorphism. Nevertheless there need be no finite rank bound even for a single pair of algebras.

A single failed homomorphism cannot supply this example. Its failure has a least finite witnessing arity. We need a fixed pair of algebras on which different functions first fail at arbitrarily high ranks.

\begin{proposition}\label{p:onepair}
There is a single pair of countable finitary algebras $A,B$ for which every finite rank admits a map of reports that does not come from a homomorphism. Every map compatible with all finite ranks comes from a homomorphism.
\end{proposition}
\begin{proof}
Let $A=\N$ with all $m_j$ returning the first argument. For $B$ use the disjoint union of sets $B_j$ of size $j$ for $j\ge2$. In $B$, operation $m_j$ returns the second argument precisely when the arguments list all of $B_j$ without repetition, and the first otherwise. Set $m_1$ equal to the identity. For each $k$, choose a surjection $f_k:A\to B_{k+1}\subset B$. On any $k$-element subset of $A$ all outputs of the operations in $A$ stay in that subset. On its image in $B$ no exceptional list is possible. Thus $f_k$ gives a map of reports through rank $k$. It fails at rank $k+1$ on representatives of the entire block. The assertion at all finite ranks follows by testing each operation separately.
\end{proof}
The distinction here is between completeness of a union and a uniform bound for reaching it. Each false proposal is eventually exposed by some finite test. There is no common finite rank exposing all false proposals. A claim that a research system has passed every test so far has to be read with both quantifiers in view.

\subsection{What changes with an infinitary operation}
On $\N$ introduce a single operation of countably infinite arity. In $A$ let it return the first entry of a sequence. In $B$ let it return the first entry if the range is finite and the second if the range is infinite. A subset is closed under each operation. The identity agrees with the operations on every finitely generated subalgebra and fails on the sequence $0,1,2,\ldots$. Thus the all-finite-ranks test from Proposition~\ref{p:onepair} depended on a property of the language itself. For any infinite cardinal $\kappa$, take both underlying sets to have cardinality $\kappa$ and use $\kappa$-tuples. Distinguish ranges of cardinality less than $\kappa$ from ranges of cardinality $\kappa$. Choose two specified positions for the two possible outputs. The exceptional tuple can be chosen injective.

There is a useful topological qualification. Give $A^\N$ the product topology and a codomain $B$ a Hausdorff topology. The sequences of finite range are dense because a nonempty basic open set restricts only finitely many positions, and one can fill the others by a common value. If two functions $A^\N\to B$ are continuous and agree on finite-range sequences, they agree everywhere. Otherwise disjoint neighbourhoods of their distinct values would pull back to a nonempty open set missing every finite-range sequence. In the example the exceptional operation on a discrete infinite alphabet is discontinuous. Continuity can replace the lost bound on arity for this particular comparison.

\reading{Three different quantifiers on a test of compatibility. In the middle every failed map has a finite witness, but there is no common rank bound. The last example loses finite detection.}{
\node[box,text width=4.6cm,minimum height=0.8cm](a) at (0,3.1){bounded arity};
\node[box,text width=4.6cm,minimum height=0.8cm](b) at (0,1.55){finitary signature};
\node[box,text width=4.6cm,minimum height=0.8cm](c) at (0,0){infinitary operation};
\node[test,text width=4.6cm,minimum height=0.8cm](x) at (6.2,3.1){one rank tests every map};
\node[test,text width=4.6cm,minimum height=0.8cm](y) at (6.2,1.55){each failure has a finite test};
\node[warn,text width=4.6cm,minimum height=0.8cm](z) at (6.2,0){all finite tests may agree};
\draw[go](a)--(x);\draw[go](b)--(y);\draw[go](c)--(z);
}

\subsection{When information becomes a new operation}
Let $\mathcal D$ be the current family of probes and suppose some $u:N_{\mathcal D}X\to N_{\mathcal D}Y$ fails to extend once a new probe $Z$ is introduced. Every actual arrow still extends. The new probe has excluded a spurious change of reports. Could it itself have been assembled from the old ones without making any additional comparison?

Call $Z$ a retract of a probe $D$ if there are $i:Z\to D$ and $r:D\to Z$ with $ri=\id_Z$. Include all arrows in the enlarged probe subcategory. For $v:Z\to X$ any extension must have
\begin{equation}\label{e:retract}
                        u_Z(v)=u_D(vr)i.
\end{equation}
In fact this formula always works. More generally the following test applies to an arbitrary collection of such probes.
\begin{proposition}[No new test by splitting a retract]\label{p:splitprobe}
Adding retracts of current probes induces a bijection on sets of transformations in~\eqref{e:restrictnat}.
\end{proposition}
\begin{proof}
For each new $Z$ choose $i_Z,r_Z$ as above with ambient probe $D_Z$, taking identities on old probes. Naturality with respect to $i_Z$ forces~\eqref{e:retract}. For $a:Z\to Z'$ and $v:Z'\to X$ use the old arrow $i_{Z'}a r_Z:D_Z\to D_{Z'}$. Then
\begin{align*}
 u_{D_Z}(va r_Z)i_Z
 &=u_{D_Z}(vr_{Z'}i_{Z'}a r_Z)i_Z\\
 &=u_{D_{Z'}}(vr_{Z'})i_{Z'}a r_Zi_Z\\
 &=u_{Z'}(v)a.
\end{align*}
This is the required naturality including arrows between new probes. Uniqueness also proves independence of the chosen retractions.
\end{proof}
For example adding any number of old experiments with an idempotent preprocessing step, represented by splitting that idempotent within the ambient category, cannot exclude the false inversion transformation of Section~\ref{s:creation}. A probe capable of doing so must lie beyond this closure. This gives a necessary condition on what has yet to be imagined. The condition is meaningful without the ability to list all the new probes.

\subsection{A precise question about the converse}
If $\mathcal D$ already detects every arrow between objects of interest, every additional probe is ineffective for those pairs, including probes that are not retracts. In sets the singleton suffices for full faithfulness, but no two-element set is a retract of a singleton. Thus an unconditional converse fails. The result changes if the range of possible objects is also enlarged.

Let $\mathcal A$ be small, fix its full subcategory $\mathcal D$ and allow as possible worlds \emph{all} presheaves $F:\mathcal A^{\rm op}\to\mathbf{Set}$. Restriction to $\mathcal D$ forgets components. An observation at $Z$ returns $F(Z)$ together with the restriction maps to and from the other observed components. Ask whether agreement of two transformations on $\mathcal D$ forces agreement at $Z$ in every pair of presheaves. This has an exact answer.

\begin{theorem}[A universal obstruction to a redundant observation]\label{t:retract}
For $Z\in\mathcal A$ the following conditions are equivalent.
\begin{enumerate}
\item $Z$ is a retract of some $D\in\mathcal D$.
\item For all presheaves $F,G$ on $\mathcal A$, two transformations $F\to G$ agreeing on $\mathcal D$ agree at $Z$.
\item The assertion in (2) holds when $F$ is the representable $\Hom(-,Z)$.
\end{enumerate}
\end{theorem}
\begin{proof}
Given a retraction, any $x\in F(Z)$ equals $F(i)F(r)x$. Naturality expresses its image under a transformation $\eta$ as $G(i)\eta_D F(r)x$. This gives (2), hence (3). For the converse write $F(T)=\Hom(T,Z)$ and let $S(T)$ consist of arrows factoring through some member of $\mathcal D$. Precomposing such an arrow preserves this property. Define $G(T)$ using two copies of $F(T)$, identifying the copies of each $a\in S(T)$ and making no other identifications. Precomposition is well defined on the quotient and gives a presheaf. The two inclusions $\eta,\theta:F\to G$ are natural. They agree at every $D\in\mathcal D$ since a map out of $D$ factors through $D$. By (3) they agree on $\id_Z$. Thus $\id_Z$ factors through an old probe, giving (1).
\end{proof}

The construction exhibits two mathematically possible actions indistinguishable to every old probe and distinguished by one new probe. The counterexample uses a world built for this very purpose. Restricting the allowed worlds can destroy it. This is why both the observer and the population of possible objects belong in a theory of what can be known. Their separate descriptions do not determine the boundary without a specified relation of observation.

\subsection{An example with no remaining ambiguity of interpretation}
Take a category with two objects $D,Z$, identities and a single arrow $a:D\to Z$. There is no arrow back. Observe $D$ alone. The representable $F$ of the proof has one element at each object. The doubled presheaf $G$ has two elements at $Z$, one at $D$ and the unique map from two elements to one along $a$. Each transformation $F\to G$ chooses a point at $Z$ and the forced element at $D$. Both are perfectly natural. Every current observation agrees. The new observation recovers exactly one bit, the choice of copy of the identity.

There is no appeal here to an invisible entity known to have a particular value in the actual universe. A possibility of distinction has been constructed in a declared class of models. Its practical relevance depends on whether that class can describe the inquiry at hand. Section~\ref{app:cases} makes the choice of admissible explanations part of a concrete conjecture. Section~\ref{s:conclusion} takes up the philosophical consequences of that choice.

\section{Conjectures about the cost of a new language}\label{app:cases}
\subsection{A conjecture that survives the known lower bound}
The argument in Section~\ref{s:law} places the cost of arbitrary local descriptions of parity between two linear functions. At width three it gives
\begin{equation}\label{e:gap}
         \lceil n/2\rceil-1\le r_3(E_n^0)\le n-3
                                     \qquad(n\ge4).
\end{equation}
There is no conjectural status to the linear growth in this inequality. A question remains about its slope and about the forced meaning of the hidden bits when no linearity is imposed. We formulate the following as a conjecture of this investigation, without a claim of priority over the literature on Boolean encodings \cite{cnf,enc}.

\begin{conjecture}[Local representations of a parity law]\label{conj:faith}
For every $n\ge3$ one has $r_3(E_n^0)=n-3$. Here the tables are arbitrary Boolean relations, auxiliary assignments can be nonunique, and the only requirement on answers is~\eqref{e:faith}.
\end{conjecture}

A counterexample consists of a finite table system with fewer than $n-3$ hidden bits. To verify it, project all satisfying assignments and compare with the parity class. It suffices to enumerate a single Boolean value of $b$ since flipping one visible bit exchanges the two parity classes and preserves width. The tree proof gives exactness under an incidence restriction and Theorem~\ref{t:width} gives it under an algebraic restriction. Neither restriction follows from the definition of $r_3$.

\begin{proposition}[Amplification of a single saving]\label{p:amplify}
Let $a,b\ge3$ and write $r(n)=r_3(E_n^0)$. Then
\begin{equation}\label{e:composewidth}
                       r(a+b-2)\le r(a)+r(b)+1.
\end{equation}
Consequently the limit
\begin{equation}\label{e:slope}
 \lim_{n\to\infty}\frac{r(n)+1}{n-2}
       =\inf_{n\ge3}\frac{r(n)+1}{n-2}
\end{equation}
exists and lies in $[1/2,1]$. Conjecture~\ref{conj:faith} holds exactly when this limit is one.
\end{proposition}
\begin{proof}
Use disjoint sets of internal variables in the two representations. Identify one visible bit from each with a common new hidden bit $z$. The remaining inputs have even total parity exactly when the two exclusive blocks have equal parity. In that event their common parity is the unique required value of $z$, and the witnesses for the two systems can be chosen independently. This proves~\eqref{e:composewidth}.

Set $b_j=r(j+2)+1$ for $j\ge1$ and $b_0=0$. The sequence is subadditive. Fix $t\ge1$ and write $j=qt+s$ with $0\le s<t$. Then $b_j\le q b_t+\max_{s<t}b_s$, so the upper limit of $b_j/j$ is at most $b_t/t$. Take the infimum over $t$. The lower limit is bounded below by that same infimum. Inequality~\eqref{e:gap} gives the interval. Since each ratio is at most one, their infimum is one precisely when each is one.
\end{proof}

The dichotomy is useful for discovery. A single exceptional device with $n_0$ inputs saving one bit would give an asymptotic coefficient at most $1-1/(n_0-2)$. It would matter at arbitrarily large scales even if obtained by exhaustive search on a small instance. Conversely a lower bound $r(n)\ge n-o(n)$ would prove the exact finite identity without a separate argument about boundary cases. A statement about the approach to a limit has become a statement about every finite object.

\subsection{A finite search with no bound on the number of tables}
There is a reduction that eliminates the size of the proposed formula. Let $X=\{0,1\}^n$, $Z=\{0,1\}^r$, let $M\subseteq X$ and choose a function $f:M\to Z$. Set
\[
               \Gamma_f=\{(x,f(x)):x\in M\}.
\]
Take the canonical reconstruction $C_w$ on the entire $n+r$ coordinates. The following test allows arbitrary ambiguity in the representation being searched for.
\begin{theorem}[It suffices to search for individual witnesses]\label{t:selector}
A width-$w$ representation with $r$ auxiliary bits exists if and only if there is an $f$ with
\begin{equation}\label{e:selector}
                        \pi_X C_w(\Gamma_f)=M .
\end{equation}
A representation with the same parameters and exactly one lift per visible solution exists exactly when some $\Gamma_f$ is itself fixed by $C_w$.
\end{theorem}
\begin{proof}
From a representation $\widetilde M$ choose one witness per old member. Its graph is contained in $\widetilde M$. Since $\widetilde M$ is defined by width-$w$ tables,
\[
           \Gamma_f\subseteq C_w(\Gamma_f)
                \subseteq C_w(\widetilde M)=\widetilde M .
\]
Both outside sets have the same visible projection. Conversely use $C_w(\Gamma_f)$ as the representation. A representation with one lift per visible solution is already the graph of its witness function and is fixed. A fixed graph gives that representation directly.
\end{proof}
The intermediate closure may restore additional witnesses. Discarding a witness is harmless before the projection test only if the effect of restoring all small-context combinations is taken into account. The space to search is finite, with $(2^r)^{|M|}$ candidate functions. A bad candidate is excluded by a single wrong visible assignment with a proposed hidden string such that every small subtuple is supported somewhere in $\Gamma_f$. This is an explicit counterpart of the observation defect in Section~\ref{s:local}.

\begin{corollary}\label{c:tiny}
Conjecture~\ref{conj:faith} holds for $3\le n\le5$. For $n=6$ the bounds in~\eqref{e:gap} alone allow either two or three auxiliary bits.
\end{corollary}
\begin{proof}
Use a single equation for $n=3$. At four and five the lower and upper bounds in~\eqref{e:gap} coincide. At six they give two and three.
\end{proof}
We now exclude the smaller value by studying the structure forced by equality in the coding bound.

\subsection{Equality in the coding argument at width two}
A binary relation given by tables of width at most two can express nonlinear exclusions. Assume its solutions are isolated in the sense of Lemma~\ref{l:isolated}. For an even number $n=2m$ of bits, the lemma gives at most $2^m$ solutions.

\begin{lemma}[Extremal isolated tables]\label{l:matching}
If equality holds, the solution set is obtained by partitioning the $2m$ coordinates into pairs and fixing one parity on each pair.
\end{lemma}
\begin{proof}
Use the deterministic decoder of Lemma~\ref{l:isolated}, testing all tables whose other coordinates have been revealed. At equality both the expected-length bound and strict convexity force $L_x=m$ for every solution and every order. Indeed for each $x$ the lower bound on $\mathbb E(2^{-L_x})$ is $2^{-m}$, and these lower bounds sum to one. Thus each bound is tight and the lengths have zero variance. All permutations have positive probability.

Fix a solution $x$. A unary table forcing a bit would give forcing probability one at that bit, while each other bit has probability at least $1/2$, contradicting equality. For each bit $i$ there is therefore a second coordinate $j$ which, when revealed with its value in $x$, forces $i$ by a binary table. There cannot be two distinct such coordinates. The probability at least one of the two occurs before $i$ would then be $2/3$. Denote the unique forcing partner by $j(i)$. A bit is omitted precisely when its partner occurs earlier, since the decoder uses the original tables and does not add inferred ones.

The number of forward partner incidences is the same for every permutation. Swap two adjacent entries $a,b$. Only the comparisons between those two can change. Constancy implies that $j(a)=b$ if and only if $j(b)=a$. The partners form a matching at this solution.

For a fixed order the $2^m$ codewords all have length $m$ and are distinct. Thus all binary strings of length $m$ occur. In particular every coordinate is balanced over the solution set, by putting it first in the order. If a single binary table imposes a unary restriction, putting that coordinate last would still force it. More directly such a restriction is now excluded by balance. For a matched pair at $x$, the event that coordinate $j$ has its specified value in $x$ implies the corresponding value at $i$. These two events have equal size by balance. They coincide, so the two coordinates have a fixed parity across the entire relation. The $m$ fixed pair parities have $2^m$ joint solutions, proving equality with the given set.
\end{proof}

\subsection{The constraint imposed by an odd number of coordinates}
For odd $n=2m+1$, the coding estimate $2^{m+1/2}$ leaves a gap. We can close it by examining the geometry of a fibre. Let $R$ be a nonempty set of isolated solutions of a conjunction of binary and unary Boolean tables, and call a coordinate flexible if it takes both values on $R$. Two flexible coordinates are equivalent when their sum modulo two is constant on $R$.

Each equivalence class contains at least two coordinates. To see this, first observe that $R$ is closed under coordinatewise majority. On each of the at most two coordinates in a table, at least two of the three input rows agree with the majority. Some input row therefore agrees on the whole table. Now fix a flexible coordinate $i$ and take $x,y\in R$ differing at $i$ with the least possible Hamming distance. For any $v\in R$ their coordinatewise majority $u$ satisfies
\[
 u_j=\begin{cases}
 x_j,&x_j=y_j,\\
 v_j,&x_j\ne y_j.
 \end{cases}
\]
If $v_i=x_i$, then $u$ differs from $y$ at $i$ and differs from $y$ only where $x$ does. Minimality forces $u=x$. If $v_i=y_i$, the same argument gives $u=y$. Thus every coordinate where $x,y$ differ has fixed parity with $i$ throughout $R$. Isolation supplies a second such coordinate.

Consequently $|R|\le 2^m$ for $n=2m+1$, since one reading in each flexible class determines the whole solution. At equality there are $m$ classes and their representative readings vary independently. If $R$ lies in one parity class, every flexible class has even size. Indeed one may reverse its reading while holding all others fixed. Hence at equality there are $m$ disjoint pairs with prescribed parities and one constant coordinate. We will need to allow the location of that constant to depend on the hidden word.

\begin{theorem}[A strict bound for ternary encodings]\label{t:improve}
For every $n\ge6$ one has $r_3(E_n^0)\ge\lceil n/2\rceil$. In particular $r_3(E_6^0)=3$ and $r_3(E_7^0)=4$.
\end{theorem}
\begin{proof}
Write $n=2m+\delta$ with $\delta\in\{0,1\}$. Fixing a hidden word $z$ leaves a visible fibre $R_z$ defined by tables of width at most two, as in Corollary~\ref{c:nonlinear}. Every fibre lies in the even class, so all its solutions are isolated. By Lemma~\ref{l:isolated} for even $n$ and the preceding argument for odd $n$, its size is at most $2^m$. Covering the $2^{n-1}$ even strings requires $r\ge m+\delta-1$. Suppose equality holds. The fibres must be disjoint and each must have exactly $2^m$ members. They therefore have the pair structure of Lemma~\ref{l:matching} or its odd counterpart. Each even string has one hidden word.

Fix $z$ and a matched pair $i,j$ in $R_z$. Either of the two forbidden rows on this pair can be obtained by changing one bit of an allowed row. Extend the allowed row to a member of $R_z$ and change that bit. Some table rejects the result. After substitution it must involve both $i$ and $j$, since the changed coordinate is free in combination with each individual coordinate outside the pair. A table on visible variables alone would be vacuous. Thus each forbidden row is excluded by a table on $i,j$ and a single hidden bit.

Whenever the value of one hidden bit $z_a$ forces a given pair parity, that bit records the parity globally, up to complementation. Indeed half the even strings have the specified pair parity, by flipping one bit within the pair and one outside. Half are assigned the given value of $z_a$, by equality of the fibre sizes. Inclusion gives equality of these two events.

For even $n$, any single forbidden row on $i,j$ forces their parity at every word with the same value of the hidden bit in its table. In each such fibre the two coordinates would otherwise vary independently or have the opposite parity, in either case admitting that row. Thus each of the $m$ pairs at $z$ identifies one of $m-1$ hidden bits. Two pairs would identify the same bit. Their parities cannot agree up to complementation on the entire even class, since we may flip one entry in the first pair and one in a third pair, leaving the second untouched.

For odd $n$ a single forbidden row could be explained by a constant coordinate. Instead compare $z$ with the word $z'$ obtained by changing just hidden bit $a$. Suppose every pair at $z$ retains at least one forbidden row by a table using a hidden bit other than $a$. At $z'$ every such pair disjoint from the new constant coordinate must still be a pair of the same parity. If the constant coordinate stays in place, all pair parities agree and the common total parity forces the same constant value. The two fibres then coincide.

If the constant moves, at least $m-1$ pairs persist with unchanged parities. On the three remaining positions each fibre fixes a different coordinate and requires one prescribed total parity on the triple. That parity is the same in both fibres, since the other pairs agree. Fix the two specified coordinates and choose the third by parity. The fibres intersect, again a contradiction.

Thus for each $a$ some pair at $z$ has both its forbidden rows excluded by tables using $a$ alone among the hidden bits. The value $z_a$ forces that pair parity, so the bit records it globally. Distinct hidden bits must correspond to distinct pairs, since all hidden words occur. There are $m$ of each. Relabel and complement hidden bits so that each is its own pair's parity. Write $x_*$ for the remaining visible bit. The full lifted relation now consists precisely of the pair equations and
\[
                         x_*=\sum_{a=1}^m z_a\quad\text{in }\FP_2.
\]
Necessity follows from even parity. Sufficiency follows since every even input has a witness and the pair equations determine it.

Take a solution and reverse $x_*$ alone. A table detecting this change must mention $x_*$, leaving room for at most two other coordinates. Since $m\ge3$, some block consisting of one pair and its hidden bit is disjoint from that table. Reverse that hidden bit and one member of its pair. The result is a solution agreeing with the rejected row, which is impossible. This proves the strict bound. The affine path attains it at six and seven inputs.
\end{proof}

\reading{Why a constant coordinate cannot account for a change of hidden word. On the three remaining positions the two fibres fix different coordinates. The displayed assignment belongs to both, with $p$ the common parity of the triple. All additions are in $\FP_2$.}{
\node[box,text width=3.9cm,minimum height=1.0cm](u) at (0,2.4){first fibre\\$x=a,\quad y+z=p+a$};
\node[box,text width=3.9cm,minimum height=1.0cm](v) at (8.2,2.4){second fibre\\$y=b,\quad x+z=p+b$};
\node[test,text width=3.9cm,minimum height=1.0cm](mid) at (4.1,0){common assignment\\$(a,b,p+a+b)$};
\draw[go](u)--(mid);\draw[go](v)--(mid);
}

At equality in the counting argument the semantics of the hidden bits can be inferred from the conditions of use. The odd case illustrates why the inference needs several contexts. A prohibition that appears to couple two variables in one fibre may simply record the value of a constant in another. The incompatibility of the two explanations becomes visible only after comparing neighbouring fibres. The first remaining test is $n=8$. Four hidden bits would have to cover $128$ visible words by $16$ fibres of size at most $16$ each. The path uses five bits. The question is whether unequal sizes or overlapping fibres can allow one bit to be saved. Even a partition into sixteen equal parts would no longer force an individual fibre to attain its upper bound.

\begin{conjecture}[Uniqueness without an additional bit]\label{conj:unique}
For each $n\ge3$ there is an optimal width-three representation of $E_n^0$ whose projection to the visible inputs is one-to-one.
\end{conjecture}
The first conjecture implies the second by the affine path. The second permits an improved nonlinear representation with a uniquely determined witness and thus asks a weaker question. A finite refutation would require both an upper certificate for a general representation and exclusion of all fixed graphs at the same or lower cost by Theorem~\ref{t:selector}. The two questions separate the utility of nonlinearity from that of an ambiguity in the explanation.

\subsection{Conjectures that carry a boundary forward}
A constructive aspiration can survive a negative theorem in more than one form. In the parity problem the original width-three formulation on visible bits alone is impossible as soon as $n>3$. A representation in extended coordinates has now been exhibited. The conjectural part concerns the least price and whether multiple incompatible private explanations can help. In a forced common assignment with inconsistent protected equations the situation is different. The impossibility persists through every exact projection. One may still look for the smallest change in the comparison that restores consistency and predicts new observations. These are two mathematically distinct ways of going beyond a limit.

The challenge for an artificial investigator is to propose the stronger question after a first answer has been checked. In this example a lower estimate produced an equality case, the equality case forced a matching, and the matching forced a contradiction across fibres. None of these steps follows by adding more examples to a list of successful constructions. Each changes which intermediate object the investigator must understand.

\subsection{A bounded check of the equality argument}
A direct enumeration covers a smaller problem than the full auxiliary-variable search. If equality holds in the coding estimate at $n=6$, each fixed witness gives an eight-element subset of the 32 even strings defined by tables of width two. Translate that subset by one of its members. This preserves even parity, the number of elements and definability by pair tables, and makes zero a member. It suffices to examine $\binom{31}{7}=2{,}629{,}575$ subsets. For each subset the program forms the actual pair projections and checks every outside string against them. Exactly 15 sets survive. All have three disjoint constant-parity pairs. This agrees with the $5\cdot3\cdot1$ perfect matchings on six labelled positions, since after translation each pair parity is zero. The normalization is used only to classify individual fibres. It would be unsound to translate each fibre separately and infer that a common hidden encoding still exists.

As a check of the other principal comparison, the same program takes a single loop on a square of bits with both coordinate reports. Among its $2^{16}$ binary relations, 2,908 preserve saturation for every saturated input, 51,586 give exact final families from the top, and 63,426 give exact final reports. These counts include empty successor lists. All comparisons are evaluated on explicit sets. The differences between the counts illustrate the change of quantifier in Theorem~\ref{t:reconstruct}. The program also checks the delay example through length 32, the ternary path through ten visible bits and the odd-error pattern description through cycle length nine. These tests do not establish any statement beyond their stated domains.

\section{The future as a condition of mathematical identity}\label{s:conclusion}
\subsection{The strongest form of the question}
Could there be a mode of mathematical understanding outside the joint horizon of human beings and every artificial investigator we can currently design? An affirmative answer is easy to imagine and difficult to make precise. Specifying an unfamiliar representation in our present language already brings one of its aspects inside our horizon. Declaring it absolutely unrelatable to anything we know removes our grounds for identifying it as an understanding of the same subject. The difficulty resides in the word \emph{same}.

A problem has a history of changes that its users have been willing to accept as preserving its identity. A particular proof may use none of those changes. A revolution in method can force a decision about a new one. What matters at that moment is whether an agreement made in the old language can still constrain what is done with the new one. A historical name alone cannot carry the constraint.

The theory developed here suggests an answer in terms of obligations distributed over time. A proposed future mathematics may remain opaque in its internal objects and still be open to criticism on a family of shared consequences. We can specify a problem it must answer, a substitution with which its answers must commute, an experiment whose possible results it must distinguish or a continuation that it cannot anticipate. Such obligations leave room for an invention whose means are unknown. Their fulfilment permits only the conclusions actually supported by the comparison.

\subsection{The object and its possible appearances}
To a situated observer, the distinction between two mathematical objects is mediated by operations. This statement does not imply that the objects are created by the act of observing them. It describes the conditions under which a difference can enter a particular argument. In Section~\ref{s:creation} two groups can be compared through arbitrary tuples, but an observer restricted to a single generator can mistake an operation on elements for a map of groups. The missing comparison has a content independent of the observer's wishes. Multiplication either is or is not respected.

An unrestricted identification of an object with its presently available reports is therefore unsafe. The collection of reports can have transformations for which the object has no counterpart. Conversely the representability calculation in Theorem~\ref{t:density} specifies when a class of probes determines all maps. Under full faithfulness an isomorphism of reports lifts to a unique isomorphism of objects. Indeed lift the two inverse transformations by fullness. Their composites are identities by faithfulness. This is a positive criterion for recovering identity from appearances. Its force comes from a theorem about the probes.

What, then, is the status of the object before the criterion is met? There can be several inequivalent candidates for what the reports concern. Retaining the candidates and their possible comparisons is more informative than choosing one and interpreting the others as errors. The missing information may concern which future operation could tell them apart. A useful object of study at such a moment is the collection of competing continuations, including the continuations on which the candidates cease to be comparable.

The elementary example of parity makes this point sharply. Every proper projection of the even and odd classes agrees. If all future experiments remain proper projections of \emph{sets of possibilities}, the two laws are indistinguishable. If an investigator can follow the same individual through several coordinate measurements, the recorded tuple distinguishes them. If the individual is replaced after each measurement, the tuple may no longer refer to a single individual. The identity of the subject across observations is itself an experimental resource.

\subsection{A claim concerning the universe}
The word universe will denote a domain containing both the objects under study and the practices by which they are compared. This use makes a demand on any proposed theory of such a domain. The acts of comparison included in the theory must have the consequences that the theory relies on when it is used. An internal representation of the observer that loses the observer's ability to distinguish two claims on which the argument depends is inadequate for that argument.

There is a familiar temptation to take the outside perspective of a mathematical model as evidence that an observer inside the model could know the same things. In the safety game an external description can contain the hidden state, the branching graph and all outcomes at once. An internal observer may receive only one symbol and have no winning action. The model can accurately describe both the correct answer at each state and the impossibility of choosing it from within. It would be a mistake to read either level of description as a proof that the other one is illusory.

A physical universe imposes additional obligations. A proposed common variable must be tied to a procedure for comparing readings. A distribution must be tied to sampling and calibration. A claim about causal order must say which signals could be available before the choice. The violated score in Section~\ref{s:prob} excludes a specified simultaneous assignment model. It does not specify which physical interpretation should replace the model. The hidden-coordinate construction of Section~\ref{s:law} provides an exact mathematical change of description. It supplies no measurement of an extra spatial dimension. These limitations give a practical way of keeping a philosophical question about the universe open to evidence.

There is also a mathematical asymmetry between the universe imagined as an object and the universe of available comparisons. One can enlarge the first by adjoining objects and ask how old probes act on them. One can enlarge the second by introducing probes and ask which old actions cease to be admissible. The construction with two copies of a representable in Theorem~\ref{t:retract} varies both in a controlled way. It supplies a possible world in which an observation outside the retracts makes a difference. The assertion that it makes a difference in \emph{this} world has a further premise. The possible world constructed by the proof must belong to the population the claim is about.

\subsection{The observer who revises its own criteria}
Suppose a research system proposes a new language, translates all its previous tests into the language, and reports complete agreement. If it chose the translation after seeing the results, what has been learned? There may be so many possible translations that any results could have been fitted. A more demanding trial fixes some obligations before the translation is chosen and reserves others for subsequent challenge.

For example suppose the system is given cycle discrepancies $b_1,\ldots,b_j$ and proposes a common parameter $z$ in~\eqref{e:repair}. It is required to commit to $B$, the class of protected edges and the value of $z$ before a further instance is presented. The assertion that the same mechanism with that value works on $b_{j+1}$ predicts
\[
                        q b_{j+1}=q Bz .
\]
The class of a new discrepancy can be tested without recovering its vertex coordinates. Failure defeats the shared-parameter proposal. Allowing a new value of $z$ for every instance would replace the equality by membership in $\im(qB)$. When $qB$ is surjective, that weaker test has lost its power to reject anything.

In the architecture proposed in Part II the agent which introduces a distinction may also criticize its own criterion of success. This creates a problem of logical dependence. A proof of adequacy of the new criterion that uses the disputed criterion as its only warrant has left the original obligation unresolved. A requirement that the old criterion approve every future step would, on the other hand, give every accidental limitation of the starting practice permanent authority. A third possibility is to identify a fragment on which the two practices can be compared, prove the transfer there, and preserve the unresolved comparisons as explicit questions.

\reading{A proposal is made before a further challenge is disclosed. A failure can concern either the new mathematics or the proposed interpretation. The two returns have different destinations.}{
\node[box,text width=3.2cm,minimum height=0.85cm](o) at (0,3.2){protected test};
\node[box,text width=3.2cm,minimum height=0.85cm](n) at (7.2,3.2){new construction};
\node[test,text width=3.2cm,minimum height=0.85cm](t) at (0,1.1){fresh instance};
\node[test,text width=3.2cm,minimum height=0.85cm](b) at (7.2,1.1){interpreted answer};
\node[warn,text width=3.2cm,minimum height=0.85cm](m) at (3.6,-1){comparison};
\draw[go](o)--node[note,above]{commit}(n);
\draw[go](o)--(t);\draw[go](n)--(b);
\draw[go](t)--(m);\draw[go](b)--(m);
\draw[back](m.west)--++(-3.7,0)|-(o.west);
\draw[back](m.east)--++(3.7,0)|-(n.east);
}

When two successive systems of proof disagree, the word verified is particularly vulnerable to this difficulty. A proof term is checked against a type in a specific environment. A proposed interpretation says why that type concerns the question we intended to ask. A use of the result in a further construction requires that the output of the proof be available in the form that construction requires. An existence proof and a procedure producing a representative can have very different uses. The critical task for a future artificial mathematician may be to discover which bridge is missing after the formal proof has succeeded.

\subsection{The limits of common commitments}
The four points of Proposition~\ref{p:noleast} allow a more precise answer than a general appeal to the plurality of perspectives. Suppose every investigator agrees on the population, every transition and the criterion of exactness. Suppose also that each can build a language meeting that criterion. One might expect their common commitments to be enough to reconstruct an adequate language. In the example those commitments require recognition of $A$ and leave recognition of $A^c$ unsettled. Any single test of membership in $A$ would settle both. The two exclusions defining $A$ can be certified separately. Recognizing $A^c$ may require knowing which outcomes occurred together.

Theorem~\ref{t:forcedformula} locates a further limit. To force the recognition of an individual, it suffices to distinguish that individual from each rival, possibly by a different assertion and with either answer. To force recognition of a population of two or more, the direction of each distinction matters. For each outsider there must be a prescribed assertion true of the entire population and false of that outsider. For instance, on $\{a,b,c\}$ prescribe just $\{a\}$ and $\{b\}$ in addition to the trivial sets. The membership patterns distinguish the three points. Yet the two separate indicators give the same ranges on $\{a,b\}$ as on $\{a,b,c\}$. A single reading of the ordered pair distinguishes these populations.

This is a limit on a particular conception of objectivity. We can require a conclusion to survive every successful change of method. We cannot infer that the totality of such conclusions supports a method of its own. A future investigator may need to choose among ways of knowing even after every disputed assertion about the present problem has been settled. The choice can have consequences for a question no participant has yet asked.

\subsection{Obligations towards an unknown intelligence}
There is a difficulty in prescribing a test for a form of thought whose resources we cannot specify. If we determine in advance every distinction that will count, we may exclude the very discovery we hope to recognize. If we specify none, we have no grounds for saying that the later inquiry bears on ours. The distinction between a question and the means of asking it provides a way to make a limited commitment.

Recall the three observers. They can leave to a successor the three local tables, the disputed identifications of their coordinates and the proof that no simultaneous triple realizes the tables. They can also leave a demand on any proposed replacement. It should recover the local readings, identify which comparison it changes, and predict the result of a further joint measurement. They need not specify whether the successor will reason in terms of a hidden variable, a change of context or an operation for which they have no name. The price of that freedom is that the demand may be met in several inequivalent ways.

There is a corresponding limit on our right to withhold recognition. A successor might explain why the proposed joint measurement itself presupposes a false identification. That explanation would be open to scrutiny if it exhibited two realizations of all the protected data in which the proposed measurement had incompatible meanings, and supplied an alternative comparison on which the realizations could be tested. The object handed down would then include the grounds on which one of our own tests could be withdrawn. This is one precise sense in which mathematical inquiry can anticipate a correction it cannot yet formulate.

\subsection{The conjecture of further intelligibility}
We can now give a disciplined form to the hope that an obstruction that cannot be removed today could become the beginning of a higher mathematics. We state the hope as a philosophical conjecture. Unlike Conjectures~\ref{conj:faith} and~\ref{conj:unique}, it addresses the historical possibility of changing the class of admissible explanations. It has no fixed effective enumeration of future languages and carries no mathematical truth value by virtue of a machine check.

\begin{quote}
\emph{When an inquiry has reached a genuine limit of its present means of understanding, there may remain a form of understanding in which the reason for that limit and a way of continuing the inquiry are consequences of a single construction. Its first intelligible feature to us may be a law governing how its answers return to questions we can already ask.}
\end{quote}

The stronger conviction that such a construction will ultimately be found for every significant limit is a wager about the future of inquiry. Its attraction is the possibility that a single invention could explain both the success of the old methods and their precise boundary. We cannot infer it from the solvable examples. The absence of a final inventory of probes also gives no proof that a desired probe exists. For a particular mathematical problem the next act is to propose a class of constructions, a protected comparison and a prediction that might fail.

The proof of Theorem~\ref{t:diag} puts pressure on the strongest reading of this wager. No total computable procedure chooses a branch in the specified tree. A new language implemented entirely by such a procedure cannot change that result. A stronger oracle could choose a branch. The relativized argument then produces a new tree. The possibility of crossing one boundary is compatible with the persistent existence of a boundary. Indeed the same mathematical idea explains both statements. The further question of whether every significant limit has this character remains a philosophical one.

\subsection{How to inherit an impossibility}
There are at least three ways to inherit an impossibility result. One can prove that its conclusion survives an unexpectedly broad change of language. One can identify the smallest intervention that invalidates a hypothesis and test the consequences of that intervention. One can discover that the very question which led to the contradiction combined two demands that can now be formulated separately. All three can lead to new mathematics.

Return to the three observers in the first paragraph. Their three equations cannot hold for simultaneous bits. If the third comparison can depend on an extra bit $u$, the modified equation $z+x+u=1$ together with $x=y=z$ forces $u=1$. If instead the first comparison becomes $x+y+u=0$ while $y=z$ and $z+x=1$ remain, the solutions $(x,y,z,u)$ are $0111$ and $1001$. The two modifications agree about the presence of a discrepancy and differ about which simultaneous assignments are permitted. A new experiment comparing the first two readings on a single identified system distinguishes them. In either account the contradiction in the original equations remains proved.

Now suppose the observers have solved the comparison problem and must select a common response to an unknown future question. Their difficulty is no longer a cycle of equations. If an enlargement preserves the old legal steps and projects its policy to a policy on every protected history, the old impossibility persists by Proposition~\ref{p:down}. A successful revision might transmit one bit of advance information, relax the demand for a common past or retain a family of possible pasts until a later decision. These proposals all change the experiment in ways that can be named. None depends on a claim that contradiction itself has become true.

\subsection{Criteria for a revolution in method}
The significance of a new language cannot be established by a competition in the number of statements it can express. A language can encode a separate symbol for every old answer. It can attain perfect retrospective fit by surrendering the possibility of a wrong prediction. The harder achievement is a language in which previously independent constraints become consequences of the same construction, and in which that construction exposes a question the earlier language could not distinguish.

In this part a bit on a cut acquired a meaning because it had to serve every completion on both sides. A proposed transformation of groups acquired the obligation to preserve multiplication because two independent inputs could finally be examined together. A possible new observation was distinguished from a disguised old one by the action of two transformations on a doubled representable. These are small instances of a more general demand on a mathematical concept. Its identity should be recoverable, at least in part, from the work it is required to do across contexts its inventor did not select one at a time.

That demand changes how one might judge an artificial mathematician. One can ask it to discover a condition under which its own previous proof is inadequate, to construct an experiment that exposes the difference, and to explain why a proposed revision preserves the part of the proof worth keeping. One can then change the conditions of comparison again. This is a more exacting test than asking for another proof in the same language. It gives the investigator an opportunity to transform the question, together with an obligation to tell us what became of the original one.

A shared mathematical world need never be available as a completed list of all possible objects. It can be approached through agreements strong enough to survive inquiries their makers did not foresee. The freedom to invent another means of understanding belongs together with the possibility that an old question will defeat it. That possibility is one way in which a question asked by us today could still have authority for an intelligence whose way of thinking we cannot yet imagine.

\appendix
\section{Archive of computational files}\label{a:archive}
File names appear only in this table; the activities they record are described in the text.
\begin{center}
\begin{tabularx}{\textwidth}{lX}
\toprule
file & content\\
\midrule
\texttt{pilot/worlds.cjs} & fibres at width two and the remaining bounded checks\\
\texttt{pilot/worlds.json} & the recorded counts\\
\texttt{pilot/forced.cjs} & enumeration of compulsory-assertion families\\
\texttt{pilot/forced.json} & the recorded census\\
\texttt{pilot/odd-fibres.cjs} & fibres with an odd number of coordinates\\
\texttt{pilot/odd-fibres.json} & the recorded counts\\
\texttt{pilot/ResearchIII.lean} & formal declarations of Part~III (Lean 4.35.0)\\
\bottomrule
\end{tabularx}
\end{center}

\section{Terms and abbreviations}\label{a:terms}
Table~\ref{tab:termsIII} collects the terms introduced in this part and fixes the meaning each has in the text.
{\small
\begin{xltabular}{\textwidth}{@{}lX@{}}
\caption{Terms introduced in this part and their meaning.}\label{tab:termsIII}\\
\toprule
Term & Meaning\\
\midrule
\endfirsthead
\toprule
Term & Meaning\\
\midrule
\endhead
\bottomrule
\endlastfoot
Challenge & An edge $e:s\to t$ together with a binary relation $R_e\subseteq G_s\times G_t$ of admissible continuations; it is chosen after the current assignment is fixed.\\
Operator $\Phi$ & The map $\Phi(X)_s=\{g\in G_s:\forall e:s\to t\ \exists g'\in X_t,\ (g,g')\in R_e\}$ on families of possible assignments.\\
Reconstruction operator $C$ & The componentwise closure $C_sX_s=\bigcap_i p_{si}^{-1}(p_{si}(X_s))$, which replaces the separate ranges of the observations at $s$ by the assignments realizing them.\\
Saturated family & A family $Z$ with $CZ=Z$, that is, closed under reconstruction from the componentwise ranges of its observations.\\
Exact iteration & Agreement of the two recursions $X^j_Z=\Phi^j(Z)$ and $Y^{j}_Z=C\Phi(Y^{j-1}_Z)$ at every step from every saturated input; for all saturated inputs this holds exactly when $C\Phi C=\Phi C$.\\
Exact refinement & A language of observations $\mathcal K$ containing the original language $\mathcal O$ with $F(S)\in\mathcal K$ whenever $S\in\mathcal K$; the intersection of all exact refinements is denoted $\mathcal K_*$.\\
Compulsory assertions $\mathcal H(\mathcal B)$ & The assertions common to every design satisfying the specification $\mathcal B$: the intersections of members of $\mathcal B$ together with the singletons $\{a\}$ for which $[a]_{\mathcal B}=\{a\}$.\\
Auxiliary bits $r_w(M)$ & The least $r$ for which $M$ is the projection of a relation on $\mathbb F_2^{n+r}$ defined by a conjunction of tables on at most $w$ coordinates; $r_w^{\mathrm{aff}}(M)$ is the same minimum over affine tables.\\
Parity relation $E_n^0$ & The even-weight class $\{x\in\mathbb F_2^n:\sum_i x_i=0\}$ of order $n$; $r_3(E_n^0)$ is the least number of auxiliary bits in a width-three representation of it.\\
Retract of a probe & $Z$ is a retract of a probe $D$ if there are maps $i:Z\to D$ and $r:D\to Z$ with $ri=\id_Z$.\\
Failure rank $\tau(s,g)$ & The least $r$ with $g\notin X^r_s$, where $X^r_s$ is the set of assignments at $s$ admitting a strategy of horizon $r$; it is infinite when no such $r$ exists.\\
Private row & A row $u|_C$ of a global section $u\in G(L)$ that no other global section has.\\
Join tree & A tree on the indexed contexts such that, for every coordinate $x$, the contexts containing $x$ form a connected subtree.\\
\end{xltabular}
}

\section*{Declarations}
\subsubsection*{Authorship and the use of AI}
WiseMotif.ai is an AI-native company, and the research reported here was carried out throughout with AI assistance,
including the GAI-MUA engine for reasoning and the discovery of mathematical structure, for search and for formal
verification. The ideas, the framework and the theory originate with the author, who is
responsible for the work; it is protected by copyright.

\subsubsection*{Licence}
Readers may reuse the text under the Creative Commons Attribution 4.0 International licence (CC BY 4.0); the Lean
code of the formal companion is released under the Apache License~2.0.

\subsubsection*{Data and code}
Formal companion, code and output of the computations accompany the work; the appendices describe the files and what
they check.

\subsubsection*{Competing interests}
The author declares no competing interests.
\references
\end{document}